\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\HouseTableSize}{\small}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\newcommand{\PaperTitle}{A census of binary cyclic Legendre pairs\texorpdfstring{\\}{ }through length 81 and reconstruction from correlations}
\newcommand{\ShortPaperTitle}{Binary cyclic Legendre pairs through length 81}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.25825097}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  \ifx\PaperDOI\PaperEmpty\else DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{31 December 2026}
\newcommand{\PaperKeywords}{Legendre pairs, periodic autocorrelation, homometric sets, relative trace, binary digit sums, phase retrieval, bispectrum}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}

\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb E}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Version \ReleaseVersion, \PaperDate, DOI \PaperDOI},
  pdfkeywords={\PaperKeywords},pdflang={en}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\ifx\PaperDate\PaperEmpty\date{}\else\date{\PaperDate}\fi
\begin{document}

\begin{abstract}
We present a complete census of binary cyclic Legendre pairs at odd
lengths 3 through 81. The accompanying files include the source code
for the searches, coverage records, an offline verifier and a separate
reconstruction through length 47 from single rows.

The two periodic autocorrelations determine all but 1\,318 of the
958\,107 equivalence classes. For each centered representative we
record both autocorrelations and the cross-correlation in one array.
Two classes can share an array, but no two in the census have the
same \emph{Gram set}, the set of all such arrays.

To test this conclusion at larger lengths $n$, we iterate quadratic
field traces from a pair of length 15. A computer-assisted descent
shows that no outside class shares a Gram set with this family.
As $n$ grows,
almost every class we obtain is determined by its Gram set, yet
$n^{1/2-o(1)}$ classes can share one.

For each pair in the family, $n$ weighted triple counts determine
both rows up to common translation, whatever their relative shift.
Our polynomial-time reconstruction works for more than half the
relative shifts of any binary cyclic Legendre pair.
\end{abstract}

\maketitle

\section{How much of the pair survives?}\label{sec:intro}

Suppose we know, for every displacement around a circle, how often
each of two binary rows agrees with its translate. Can we recover
the pair? At length 77 these counts determine each of the
121\,117 classes in the supplied census. At length 75
even a row whose partner is given in full can have three
inequivalent realizations. Write the row in five lines of fifteen
signs, marking the negative positions. The three choices differ
only in which of three columns is empty. We shall see why this
particular ambiguity first appears at 75
(Theorem~\ref{thm:triple}).

For odd $n\ge3$ write $C_n=\Z/n\Z$ and $U_n=(\Z/n\Z)^\times$.
A \emph{binary cyclic Legendre pair} consists of sign rows $a,b$ on
$C_n$, normalized to sum one each, with
\begin{equation}\label{eq:legendre}
 P_a(s)=\sum_{i\in C_n}a_i a_{i+s},\qquad
 P_a(s)+P_b(s)=-2\quad(s\ne0).
\end{equation}
Here $P_a(s)$ is twice the number of agreements minus $n$.
A \emph{pair class} allows independent translations and reversals,
a common multiplication of indices by a unit, and row exchange.
We use the convention of \cite[(1.2), (1.4) and (1.5)]{BBY}.
In \cite[Definition~2]{BD} one can also negate a row. Requiring both
sums to be one removes that choice.

A \emph{profile} is the class of the ordered arrays $(P_a,P_b)$
under common multiplication of lags by a unit and exchange.
The lag labels matter. Sorting the values would discard them, and
using different multipliers on the two arrays could destroy
\eqref{eq:legendre}. A profile's \emph{fibre} consists of the pair
classes giving it. We call a profile ambiguous if the fibre contains
at least two classes.

At 75, two inequivalent pairs with the same profile suffice to
exhibit an ambiguity. At 77, checking that the listed classes
give distinct profiles still leaves open the possibility that
a missing class has one of those profiles. We reconstruct the
lists through 47 from single rows. Above 47 completeness rests
on one search program (\S\ref{sec:fibres}).

Of 957\,428 profiles in the census through 81, only 639 are
ambiguous. In most, a row can be replaced by one with the same
autocorrelation outside its affine orbit. In three the row orbits
are determined and only their relative alignment is lost.
Here alignment concerns which multiplier to apply to one row
relative to the other. Translations have already been factored out.
The distinction matters when comparing earlier counts. A pair of row
orbits can contribute several pair classes even when the order
of the rows is immaterial.

\subsection{Adding a cross-correlation}
Write $A,B$ for the indicators of the positive supports. View a row $V$ as $\sum_i V_i X^i$ modulo $X^n-1$. Put
$S_j V=V(X^j)$, $V^*=S_{-1}V$ and $J_n=\sum_{i\in C_n}X^i$.
Then the coefficient at $s$ of $AB^*$ counts differences $i-j=s$
with $A_i=B_j=1$. With $h=(n+1)/2$ we have
\begin{equation}\label{eq:norm}
 A(1)=B(1)=h,\qquad AA^*+BB^*=h(1+J_n).
\end{equation}
Indeed $P_a(s)=4(AA^*)_s-4h+n$, and likewise for $b$.
Thus at each nonprincipal character the two squared Fourier
magnitudes sum to $h$. We evaluate a word at the character value of
$X$, without a normalizing factor.

A cross-correlation changes under independent translations. We
\emph{center} a row by requiring the sum of its positive positions
to vanish in $C_n$. Translation by $t$ adds $ht$ to that sum.
Since $2h\equiv1\pmod n$, each row has exactly one centered translate.
The negative positions then sum to zero too. This centering,
Medianik's basic polygon normalization \cite[Lemmas~1 and~2]{Med12},
commutes with multiplication of indices by units.

For an ordered centered pair, keep all labels in its \emph{Gram data}
\begin{equation}\label{eq:gram}
             (AA^*,BB^*,AB^*).
\end{equation}
One class can give several such arrays. For instance, reversing
the second row replaces $AB^*$ by $AB$. The set of arrays from
\emph{all} centered representatives of a class is its \emph{Gram
set}. Through 81 just 51 individual arrays are shared by distinct
classes. No two listed classes have the same Gram set
(Theorem~\ref{thm:gram}).

At any odd length, suppose that both rows are nonzero at every
character. For a class chosen uniformly from the entire profile,
the mean number of classes with its Gram set is
$n^{o(1)}$ as $n\to\infty$ (Theorem~\ref{thm:profile-mean}).
The estimate holds also under uniform sampling of normalized
ordered pairs. The largest Gram set fibre can still grow
as a power of $n$.

\subsection{When even the Gram set is ambiguous}
At larger lengths even the Gram set can leave many choices.
Fix a relative degree $\ell\ge2$. From one pair at 15,
$s$ iterations of the relative trace give
$N^{1+2/(\ell-1)-o(1)}$ pair classes at $N=2^{4\ell^s}-1$,
all with the same profile. Both autocorrelations vary away
from zero. Choose a class uniformly from this family.

First reveal one Gram array, keeping the orientation of the seed
fixed. Within the construction the number of classes realizing
that array has unique median $2^s$, mean asymptotic to a positive
constant times $3^s$ and maximum $N^{1/(\ell-1)-o(1)}$
(Theorem~\ref{thm:distribution}).

Now reveal the whole Gram set and allow \emph{any} pair class
at this length as a competitor. The probability that another class
gives the same set is $N^{-1-1/\ell+o(1)}$. Even so, the largest
such fibre has $N^{1/\ell-o(1)}$ classes. Every fixed positive
moment of the fibre size below order $\ell^2/(\ell-1)$ tends
to one. At and above this order the moments diverge
(Theorems~\ref{thm:setlaw} and~\ref{thm:ambient}).
The change of scope is part of the result. We prove that every
competitor for the whole set must come from the construction.
Equality of Gram sets forces equality of Gram sets one level
down (Theorem~\ref{thm:descent}). At length 15 the seed is
determined by its set.

The frequency of ambiguity and the size of the fourth moment
can move in opposite directions even at one length with both
autocorrelations fixed. After a common sequence of quadratic
steps, append degrees three and two, or two and three. Discard
the classes common to both families. In the first remaining family,
ambiguity is rarer but the fourth moment diverges. In the second
it tends to one. To see what this means, draw five classes uniformly
with replacement from either family, keeping the draws only if all
five Gram sets agree. In the first family the five classes are then
usually all different, in the second usually all the same. Both
probabilities tend to one. Corollary~\ref{cor:exchange-steps} holds
with any fixed degree greater than two in place of three.

The proof uses the two cross terms differently. Matching one
counts trace products. Matching both forces a quotient to be a
square at every character. Its valuations at two lead to a
question about the parity of binary digit sums after cyclic
multiplication. Theorem~\ref{thm:parity} treats that question
for up to $\lfloor e/32\rfloor$ unit multipliers modulo $2^e-1$
when $e\ge128$, provided they are distinct up to sign and doubling.
For the smaller exponents needed here we reduce to a finite
list of congruence tests on a few prime powers at a time.

\subsection{Counting triples instead}
There is a way to retain enough information in just $n$ counts.
At a relative shift $r$ set $F=A+2X^rB$. Record the weighted numbers
of triples at each displacement from a midpoint, with repetitions
allowed and the displacement doubled to stay in integer coordinates.
\begin{equation}\label{eq:cubic}
 D(F)_s=\sum_{i+j-2k=s}F_iF_jF_k,\qquad D(F)=F^2 S_{-2}F .
\end{equation}
For every pair, strictly more than half the shifts make this list
determine $F$ up to translation among all integer words.
The shift itself need never be sent. The binary digits recover the
two rows in one of their allowed relative positions.
Theorems~\ref{thm:majority} and~\ref{thm:decoder} test shifts and give a
deterministic polynomial-time inverse even for negative entries.
The difficulty is to reconcile translations at different character orders.
A shift passing the test is admissible. The Legendre identity limits
rejections. The lexicographically least admissible list over the class
is a complete invariant. For the trace profile above
\emph{every} shift works (Corollary~\ref{cor:trace-shifts}).

We first count the fibres. For the largest listed fibre, at 37,
Theorem~\ref{thm:eight} certifies its size independently of the census.
The concentration at 75 leads to a different explanation by
whole columns, with a consequence for distance multisets on a
cycle (Corollary~\ref{cor:cycle}). Section~\ref{sec:earlier}
compares the counts and intermediate objects in two earlier
enumerations. Section~\ref{sec:gram} completes the Gram census
and gives a mean bound at arbitrary lengths, proved in
Appendix~\ref{sec:profile-mean}. Sections~\ref{sec:products}--\ref{sec:ambient}
compare arrays and sets in the trace family. The digit sum
argument in \S\ref{sec:four} and Appendix~\ref{sec:digits}
can be read separately. For recovery from triples one can go
directly from \eqref{eq:cubic} to Sections~\ref{sec:cubic}
and~\ref{sec:shifts}. Only the application to the trace profile
uses the construction.

\section{Row choice and relative alignment}\label{sec:fibres}

Fix ordered lag arrays $(P,Q)$ representing a profile. Write
$\mathcal X,\mathcal Y$ for the sets of all centered sign rows of
sum one realizing $P,Q$, respectively. The equation for the pair is
already satisfied, so every row in $\mathcal X$ can be paired with
every row in $\mathcal Y$. Two sets with identical difference counts
are called \emph{homometric} \cite[\S1]{JJ}. We need to know both
how many affine types occur among the homometric supports and how
these types fit together.

Write $ux$ for the row obtained by sending each position $i$ to
$ui$, and use the same notation on lag arrays. Put
\[
 H=\{u\in U_n:uP=P\},\qquad T=\{u\in U_n:uP=Q\}.
\]
Since $P$ determines $Q$ and conversely, $H$ also stabilizes $Q$,
and every member of $T$ interchanges $P,Q$. Reversal belongs to
$H$ since $P(-s)=P(s)$. Thus $T$ is empty or
one coset of $H$ closed under inversion. This includes $P=Q$,
when $T=H$. On either side a \emph{type} is an $H$-orbit. These
are exactly the intersections of affine row classes with that side,
by uniqueness of centering. For a representative $x$ put
\[
 S_x=\{u\in H:ux=x\ \text{or}\ ux=(-1)x\},
\]
where $-1$ reverses indices.

\begin{theorem}[Fibre formula]\label{thm:fibre}
If $T$ is empty, choose a type on each side. Otherwise choose an
unordered pair of types with repetition on the first side.
For representatives $x,y$ put $K=S_xS_y$. Each choice contributes
$|H:K|$ pair classes, except that a repeated type with $T\ne\varnothing$
contributes
\[
             \frac{|H|+|\{r\in T:r^2\in K\}|}{2|K|}.
\]
The ordered mass of the profile, counting all ordered normalized
pairs before any identifications, is
\[
          \frac{2n^2|U_n|}{|H|+|T|}\,|\mathcal X|\,|\mathcal Y|.
\]
\end{theorem}

\begin{proof}
Identify centered rows with their reversals and take $y=x$ for a
repeated type. For $T$ empty write the pair as $(hx,h'y)$ with
$h,h'\in H$. Otherwise write $(hx,th'y)$ with $x,y\in\mathcal X$,
since $t\mathcal X=\mathcal Y$ for $t\in T$. Changing $t$ to $t'\in T$
preserves the type of $y$ since $t'^{-1}t\in H$.
Applying $h^{-1}$ gives $(x,ry)$ with $r$ in $H$ or $T$,
respectively. Before exchange, the freedom left on $r$ is
multiplication on the left by $S_x$ and on the right by $S_y$.
As $U_n$ is abelian, the double cosets are the cosets of $K$ in
$H$ or in $T$.

Exchange can return us to the same ordered lag arrays precisely
when $T$ is nonempty. Exchanging and applying $r^{-1}$ gives
$(y,r^{-1}x)$. For distinct types this lets us fix their order.
For the same type it identifies a coset with its inverse. The
fixed cosets are exactly those with $r^2\in K$, giving the formula.

There are $2|U_n|/(|H|+|T|)$ ordered lag pairs in the profile by
orbit and stabilizer, each with $|\mathcal X|\,|\mathcal Y|$ centered
realizations. The independent translations supply a factor $n^2$.
For the mass of one class use just its centered realizations over
$(P,Q)$ in place of the whole Cartesian product.
\end{proof}

At 13 take $P$ on lags 1 to 6 to be $(-3,1,-3,-3,1,1)$.
Then $H=\{1,3,4,9,10,12\}$ and $T$ consists of the other six units.
The two first-side types have negative indicators
\[
               0010111000101,\qquad 0101100001101
\]
starting at position zero. To check the list, keep the six-element
subsets of $C_{13}$ of sum zero. Of the $\binom{13}{6}/13=132$
subsets, the six lag tests retain these two and the reversal of the
first. Both stabilizers up to reversal are $H$. Thus the three
choices with repetition give one class each. Over $(P,Q)$ there
are respectively $4,4,1$ ordered centered realizations for the
first type twice, the two types together and the second type twice.
Their masses are $1\,352$, $1\,352$ and $338$.

\subsection{Counting the fibres through 81}

The input is the unrestricted binary census in the companion
archive~\cite{Census}. We include the forty lists of representatives and orbit sizes.
Section~\ref{sec:earlier} reconstructs the lists through 47 from
single rows. Above 47 completeness of the $943\,073$ classes
rests on one search program.

At 51, 57, 69, 75 and 81 the program sums each row down columns
of three and tests binary lifts of compatible compressed rows.
At the other twelve lengths it groups centered rows by
$\{1\le j\le(n-1)/2:a_j=a_{-j}\}$ up to units. It screens by
power bounds and matches complementary autocorrelations.

A separate verifier recounts ordered pairs through 31 and checks
sealed work units from 33 through 81. It derives lift counts from
compressed lists or recounts index sets up to symmetry. It checks
each pair, its least form and its orbit size. If matching drops both
complementary arrays, match and orbit totals may still agree.
At 13 the class of mass 338 alone realizes every combination
of the surviving row types. The source audits do not name every
executable used. See ``Limits'' and ``Correction to four audits''
in the data archive's README.

\begin{theorem}[Census calculation]\label{thm:counts}
At the forty odd lengths from 3 through 81 the supplied 958\,107
classes of ordered mass $1\,067\,776\,362\,707$ give 957\,428
profiles. Of these, 956\,789 determine one class. The remaining
639 contain 1\,318 classes of ordered mass $620\,502\,834$.
Of the 679 classes in excess of one per profile, 670 arise from
the choice of types and nine from relative alignment.
\end{theorem}

\begin{proof}
For each row count overlaps $c(s)$ of its negative support of
size $k=(n-1)/2$. The sign autocorrelation is $1-2k+4c(s)$.
Check that the two counts add to $k-1$ at every nonzero lag.
Symmetry recovers the array from lags 1 through $k$. Take the
lexicographically least such half-array over both choices of first
row and all common units. Equality of these words is equivalent
to equality of profiles because the first array forces the second.

Move both rows together to that order and orientation, and center
them. Expand each by the operations preserving the ordered arrays,
namely common $H$, exchange with a member of $T$, and independent
reversals. Check that these sets are disjoint for different input
classes, give their recorded masses by Theorem~\ref{thm:fibre},
and together fill the Cartesian product of the two row lists
observed over these ordered arrays.
For each nonsingleton fibre, group the classes by their choice of
types and verify each contribution in Theorem~\ref{thm:fibre}.
If $f$ classes use $b$ choices of types, count $b-1$ towards row
choice and $f-b$ towards alignment. Table~\ref{tab:counts} gives
the results.
\end{proof}

\begin{table}[tbp]
\caption{Pair classes $C$, ordered mass $W$, profiles $P$ and
counts $f_j$ of profiles of size $j$. The two excesses $R,L$
are from row choice and alignment. The last column counts literal
Gram arrays shared by distinct classes (\S\ref{sec:gram}).
A dot denotes zero.}\label{tab:counts}
\centering
\HouseTableSize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrrrrrrrrr@{}}
\toprule
$n$ & $C$ & $W$ & $P$ & $f_1$ & $f_2$ & $f_3$ & $f_4$ & $f_7$ & $f_8$ & $R$ & $L$ & $G$ \\
\midrule
3 & 1 & 9 & 1 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
5 & 1 & 50 & 1 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
7 & 1 & 196 & 1 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
9 & 1 & 972 & 1 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
11 & 2 & 2\,904 & 2 & 2 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
13 & 4 & 7\,098 & 2 & 1 & $\cdot$ & 1 & $\cdot$ & $\cdot$ & $\cdot$ & 2 & $\cdot$ & $\cdot$ \\
15 & 8 & 38\,700 & 7 & 6 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 1 & $\cdot$ & $\cdot$ \\
17 & 7 & 93\,058 & 7 & 7 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
19 & 9 & 161\,728 & 7 & 5 & 2 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 2 & $\cdot$ & $\cdot$ \\
21 & 22 & 433\,944 & 15 & 11 & 2 & 1 & 1 & $\cdot$ & $\cdot$ & 7 & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
23 & 28 & 1\,235\,744 & 25 & 22 & 3 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 3 & $\cdot$ & $\cdot$ \\
25 & 46 & 2\,075\,000 & 41 & 38 & 2 & $\cdot$ & 1 & $\cdot$ & $\cdot$ & 5 & $\cdot$ & $\cdot$ \\
27 & 102 & 5\,353\,776 & 83 & 69 & 11 & 1 & 2 & $\cdot$ & $\cdot$ & 19 & $\cdot$ & $\cdot$ \\
29 & 139 & 12\,401\,386 & 126 & 115 & 9 & 2 & $\cdot$ & $\cdot$ & $\cdot$ & 13 & $\cdot$ & $\cdot$ \\
31 & 201 & 22\,472\,024 & 184 & 171 & 11 & $\cdot$ & 2 & $\cdot$ & $\cdot$ & 16 & 1 & 7 \\
33 & 287 & 24\,959\,880 & 265 & 245 & 19 & $\cdot$ & 1 & $\cdot$ & $\cdot$ & 19 & 3 & $\cdot$ \\
35 & 829 & 97\,024\,900 & 805 & 781 & 24 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 24 & $\cdot$ & $\cdot$ \\
37 & 680 & 128\,842\,066 & 660 & 646 & 13 & $\cdot$ & $\cdot$ & $\cdot$ & 1 & 20 & $\cdot$ & $\cdot$ \\
39 & 2\,318 & 338\,002\,704 & 2\,263 & 2\,208 & 55 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 55 & $\cdot$ & $\cdot$ \\
41 & 1\,463 & 388\,623\,666 & 1\,455 & 1\,447 & 8 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 8 & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
43 & 2\,014 & 622\,831\,952 & 1\,999 & 1\,986 & 12 & $\cdot$ & 1 & $\cdot$ & $\cdot$ & 14 & 1 & 7 \\
45 & 3\,059 & 594\,378\,000 & 3\,013 & 2\,969 & 43 & $\cdot$ & 1 & $\cdot$ & $\cdot$ & 46 & $\cdot$ & $\cdot$ \\
47 & 3\,812 & 1\,549\,012\,652 & 3\,808 & 3\,804 & 4 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 4 & $\cdot$ & $\cdot$ \\
49 & 5\,554 & 2\,235\,196\,544 & 5\,539 & 5\,525 & 13 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & 15 & $\cdot$ & $\cdot$ \\
51 & 13\,466 & 4\,482\,043\,200 & 13\,422 & 13\,378 & 44 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 44 & $\cdot$ & $\cdot$ \\
53 & 8\,942 & 5\,192\,183\,690 & 8\,938 & 8\,935 & 2 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & 4 & $\cdot$ & $\cdot$ \\
55 & 18\,046 & 8\,734\,022\,000 & 18\,012 & 17\,978 & 34 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 34 & $\cdot$ & $\cdot$ \\
57 & 15\,663 & 7\,325\,923\,176 & 15\,651 & 15\,639 & 12 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 12 & $\cdot$ & $\cdot$ \\
59 & 18\,096 & 14\,613\,391\,164 & 18\,096 & 18\,096 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
61 & 22\,687 & 20\,154\,789\,058 & 22\,682 & 22\,677 & 5 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 5 & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
63 & 80\,496 & 45\,991\,406\,664 & 80\,407 & 80\,326 & 77 & 3 & $\cdot$ & 1 & $\cdot$ & 85 & 4 & 37 \\
65 & 56\,415 & 45\,516\,837\,600 & 56\,372 & 56\,329 & 43 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 43 & $\cdot$ & $\cdot$ \\
67 & 39\,642 & 46\,948\,386\,060 & 39\,639 & 39\,636 & 3 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 3 & $\cdot$ & $\cdot$ \\
69 & 66\,339 & 55\,587\,417\,336 & 66\,331 & 66\,323 & 8 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 8 & $\cdot$ & $\cdot$ \\
71 & 53\,400 & 75\,370\,511\,500 & 53\,400 & 53\,400 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
73 & 61\,958 & 94\,844\,955\,810 & 61\,957 & 61\,956 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 1 & $\cdot$ & $\cdot$ \\
75 & 180\,187 & 162\,167\,850\,000 & 180\,033 & 179\,880 & 152 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & 154 & $\cdot$ & $\cdot$ \\
77 & 121\,117 & 172\,343\,934\,840 & 121\,117 & 121\,117 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
79 & 86\,649 & 168\,676\,181\,028 & 86\,648 & 86\,647 & 1 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 1 & $\cdot$ & $\cdot$ \\
81 & 94\,416 & 133\,803\,380\,628 & 94\,413 & 94\,410 & 3 & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & 3 & $\cdot$ & $\cdot$ \\
\midrule
$\Sigma$ & 958\,107 & 1\,067\,776\,362\,707 & 957\,428 & 956\,789 & 617 & 11 & 9 & 1 & 1 & 670 & 9 & 51 \\
\bottomrule
\end{tabular}

\end{table}

The counts give three answers to the question of how often an
ambiguity occurs. Sampling uniformly from all lengths pooled,
the proportions for a profile, a class and an ordered pair are
respectively
\[
  \frac{639}{957\,428},\qquad
  \frac{1\,318}{958\,107},\qquad
  \frac{620\,502\,834}{1\,067\,776\,362\,707}.
\]
The distinction also explains why retaining just the number of
classes above each profile conceals some of the structure.

In 633 ambiguous profiles every choice of types gives one class.
Three at 33 have a single choice and two alignments, with $|H|=4$,
$T$ empty and $|K|=2$. The remaining three have both effects.
They are the profiles constant at $-1$ off zero at 31, 43 and 63.
Each has two types. In the order repeated, mixed, repeated, their
contributions are $2,1,1$ at 31 and 43 and $2,3,2$ at 63.
Indeed at 63 both type stabilizers coincide and have order 12 in
a group of order 36. The three cosets survive for the mixed choice.
For each repeated type inversion identifies two of them. This
accounts for the unique fibre of size seven.

\section{An eight-class fibre at 37}\label{sec:eight}

The size eight at 37 admits a short certificate independent of
census completeness. Put $L=\{1,10,26\}$ in $U_{37}$ and
$C_j=2^jL$ for $0\le j<12$. These are the twelve cosets since two
has order 36. Define the lag arrays off zero by
\[
 P(s)+1=
 \begin{cases}
    -6 & s\in C_0\cup C_6,\\
    -2 & s\in C_3\cup C_9,\\
     2 & \text{otherwise},
 \end{cases}
 \qquad Q(s)+1=-(P(s)+1).
\]
Set $P(0)=Q(0)=37$.

\begin{theorem}\label{thm:eight}
This profile has exactly eight pair classes.
\end{theorem}

\begin{proof}
We will force a short list of binary choices for each row. On the
first side every choice occurs. On the second a single change to
a known choice would force an integer word to have too large a
sum of squares.

\begin{table}[tbp]
\caption{Negative supports at 37, specified by the cosets $C_j$ of \S\ref{sec:eight}
they contain, and the tests defining their bits. Factor coefficients
start with the constant term. Read the tests from top to bottom on
each side.}\label{tab:factor}
\centering
\HouseTableSize
\begin{tabular}[t]{@{}clr@{}}
\toprule
Side & Coset indices & Bits\\
\midrule
$P$ & $1,3,4,6,8,9$ & 000\\
$P$ & $1,2,5,6,7,8$ & 010\\
$P$ & $1,2,3,6,7,11$ & 100\\
$P$ & $0,3,6,8,9,11$ & 001\\
$Q$ & $2,3,7,8,9,10$ & 0000\\
$Q$ & $2,5,6,9,10,11$ & 1110\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}[t]{@{}crl@{}}
\toprule
Side & Prime $p$ & Factor of $\Phi_{37}\bmod p$\\
\midrule
$P$ & 47 & $-1,38,41,1$\\
$P$ & 47 & $-1,34,44,1$\\
$P$ & 137 & $-1,1,60,1$\\
$Q$ & 223 & $104,1$\\
$Q$ & 223 & $189,1$\\
$Q$ & 223 & $216,1$\\
$Q$ & 1231 & $-1,873,163,1$\\
\bottomrule
\end{tabular}
\end{table}

\proofstep{The choices determine an ideal}
For a negative support polynomial $V$ let $z$ be a primitive
37th root of unity and $R=\Z[z]$. Its side fixes
$V(z)\overline{V(z)}$. Each factor $f$ in Table~\ref{tab:factor}
gives a maximal ideal $(p,f(z))$ of index $p^{\deg f}$. A zero
bit means membership of $V(z)$ in this ideal, a one bit membership
in its complex conjugate. The table can be checked as follows.
Count the differences on each union of cosets to obtain the indicated
side. All are centered since each coset sums to zero. Divide
$\Phi_{37}$ by the listed monic factors modulo $p$. Their degrees
equal the orders of $p$ modulo 37, proving irreducibility, and the
factors and their monic reciprocals are distinct at each prime.
Division of each $V$ by the appropriate factors gives the bits.

Any other realization on that side must pass at least one of the two
tests at each bit, since the product with its conjugate is fixed.
Choose one ideal at each bit and let $I$ be their intersection.
Then $(V(z))\subseteq I$. The Chinese remainder theorem gives
$[R:I]=47^6\,137^3$ on the first side and $223^3\,1231^3$
on the second. Multiplication by $V(z)$ has determinant the product
of its conjugates. By Parseval and the arithmetic-geometric mean,
\[
 [R:(V(z))]=\prod_{j=1}^{36}|V(z^j)|
      \le \left(\frac{37\cdot18-18^2}{36}\right)^{18}
      =(19/2)^{18}<37[R:I].
\]
The index is finite since a word of weight 18 cannot vanish at $z$.
Every nonzero finite $R$-module has at least 37 elements. A simple
quotient is a field in which $z$ either has order 37 or equals one,
in which case $\Phi_{37}(1)=37$ gives characteristic 37. Hence
$(V(z))=I$. By comaximality it lies in no further listed ideal or
conjugate, so each bit is unique.

\proofstep{Equal choices give translates}
For realizations $V,W$ on one side take the rational cyclic word $t$
with $t(1)=1$ and $t(z)=W(z)/V(z)$. Since $X^{37}-1=(X-\nobreak1)\Phi_{37}(X)$,
these values determine $t$ and give $tt^*=1$.
If $b\,t(z)\in R$ for an integer $b$, then $bt$ has integral
coefficients. Indeed $t(z)$ reduces to $18/18=1$ modulo $1-z$,
so an integral polynomial representing $b\,t(z)$ has sum congruent
to $b$ modulo 37. Add a multiple of $\Phi_{37}$ to give it sum $b$.
For equal choices take $b=1$ by equality of ideals. The coefficients
of $t$ have sum and sum of squares one, so $t=X^j$ and $W=X^jV$.
Reversal complements every bit. On side $P$ the four rows in
the table therefore exhaust all possibilities up to translation
and reversal.

\proofstep{One change is impossible on the second side}
Fix the last bit on side $Q$ to zero by reversal. A missing choice
would differ from $0000$ or $1110$ at precisely one bit over 223.
Use the corresponding witness for $V$ and the putative row for $W$.
Then $223W(z)\in(V(z))$, so $223t$ is integral. Its reduction modulo
223 is nonzero, since otherwise $t$ would be integral and the two
choices would agree.

Write $(223,z-a)$ for the ideal selected by $V$ at the changed bit.
Then $(z-a)W(z)\in(V(z))$ as well. Consequently $(z-a)223t(z)$
vanishes modulo $223R$. Since $223t(1)=223$, the reduced word
vanishes at all 37th roots in $\F_{223}$ except $a$.
By Fourier inversion the entries of $u=223t$ satisfy
$u_i\equiv c a^{-i}\pmod{223}$ with $c\ne0$. None is zero and
their absolute values are distinct, since $a$ has odd order 37.
Also $2^{37}\equiv1\pmod{223}$, so there is a nonzero step $d$
with $a^{-d}=2$. The integers $w_i=(2u_i-u_{i+d})/223$ satisfy
\[
    \sum_i w_i^2=5-\frac4{223^2}\sum_i u_i u_{i+d}=5
\]
by $uu^*=223^2$.

Around the cycle of step $d$ there are at most five edges where
the entries fail to double exactly. There must be at least one.
Cutting these edges leaves paths of at most eight vertices each,
as $0<|u_i|\le223$. An eight-vertex path must start with absolute
value one. At most one path can do so. This accounts for at most
$8+4\cdot7=36$ vertices, a contradiction. Thus side $Q$ has
exactly two choices up to reversal.

Finally $H=\pm L$ and $T$ is empty, by the array values. Every
listed support is fixed by $L$, so every $S_x=H$. Theorem~\ref{thm:fibre}
gives $4\cdot2=8$.
\end{proof}

\section{Three choices for an empty column}\label{sec:cosets}

The numbers of ambiguous profiles at the successive odd lengths
from 67 through 81 are
\[
                   3,\quad 8,\quad 0,\quad 1,\quad
                   153,\quad 0,\quad 1,\quad 3 .
\]
One mechanism accounts for every comparison of distinct row types
at 75 and is impossible at~77.

As throughout, the length is odd. For $n=md$, arrange a row in $m$ lines of $d$ entries in order,
starting at zero. A column is a coset of the subgroup of order $m$.
Its sum is one entry of the \emph{fold} onto $C_d$. A difference
of two sign rows has period $d$ exactly when the two rows differ
by reversing the signs of whole constant columns. For such a change,
two autocorrelations agree if and only if those of the folds agree.
At characters nontrivial on the subgroup the change vanishes.
All other evaluations are evaluations of the fold.

\begin{figure}[tbp]
\centering
\HouseTableSize
\setlength{\unitlength}{1pt}
\begin{picture}(397,89)
\put(0,80){\makebox(186,8){First row}}
\put(11,66){\makebox(11,9){$0$}}
\put(11,49){\makebox(11,11){$\circ$}}
\put(11,38){\makebox(11,11){$\circ$}}
\put(11,27){\makebox(11,11){$\bullet$}}
\put(11,16){\makebox(11,11){$\bullet$}}
\put(11,5){\makebox(11,11){$\circ$}}
\put(22,66){\makebox(11,9){$1$}}
\put(22,49){\makebox(11,11){$\circ$}}
\put(22,38){\makebox(11,11){$\circ$}}
\put(22,27){\makebox(11,11){$\bullet$}}
\put(22,16){\makebox(11,11){$\circ$}}
\put(22,5){\makebox(11,11){$\bullet$}}
\put(33,66){\makebox(11,9){$2$}}
\put(33,49){\makebox(11,11){$\bullet$}}
\put(33,38){\makebox(11,11){$\circ$}}
\put(33,27){\makebox(11,11){$\bullet$}}
\put(33,16){\makebox(11,11){$\bullet$}}
\put(33,5){\makebox(11,11){$\bullet$}}
\put(44,66){\makebox(11,9){$3$}}
\put(44,49){\makebox(11,11){$\bullet$}}
\put(44,38){\makebox(11,11){$\circ$}}
\put(44,27){\makebox(11,11){$\circ$}}
\put(44,16){\makebox(11,11){$\circ$}}
\put(44,5){\makebox(11,11){$\bullet$}}
\put(55,66){\makebox(11,9){$4$}}
\put(55,49){\makebox(11,11){$\circ$}}
\put(55,38){\makebox(11,11){$\bullet$}}
\put(55,27){\makebox(11,11){$\circ$}}
\put(55,16){\makebox(11,11){$\bullet$}}
\put(55,5){\makebox(11,11){$\bullet$}}
\put(66,66){\makebox(11,9){$5$}}
\put(66,49){\makebox(11,11){$\circ$}}
\put(66,38){\makebox(11,11){$\bullet$}}
\put(66,27){\makebox(11,11){$\circ$}}
\put(66,16){\makebox(11,11){$\bullet$}}
\put(66,5){\makebox(11,11){$\circ$}}
\put(77,66){\makebox(11,9){$6$}}
\put(77,49){\makebox(11,11){$\bullet$}}
\put(77,38){\makebox(11,11){$\circ$}}
\put(77,27){\makebox(11,11){$\bullet$}}
\put(77,16){\makebox(11,11){$\circ$}}
\put(77,5){\makebox(11,11){$\circ$}}
\put(88,66){\makebox(11,9){$7$}}
\put(88,49){\makebox(11,11){$\circ$}}
\put(88,38){\makebox(11,11){$\circ$}}
\put(88,27){\makebox(11,11){$\circ$}}
\put(88,16){\makebox(11,11){$\circ$}}
\put(88,5){\makebox(11,11){$\bullet$}}
\put(99,66){\makebox(11,9){$8$}}
\put(99,49){\makebox(11,11){$\circ$}}
\put(99,38){\makebox(11,11){$\circ$}}
\put(99,27){\makebox(11,11){$\bullet$}}
\put(99,16){\makebox(11,11){$\bullet$}}
\put(99,5){\makebox(11,11){$\circ$}}
\put(110,66){\makebox(11,9){$9$}}
\put(110,49){\makebox(11,11){$\bullet$}}
\put(110,38){\makebox(11,11){$\bullet$}}
\put(110,27){\makebox(11,11){$\circ$}}
\put(110,16){\makebox(11,11){$\circ$}}
\put(110,5){\makebox(11,11){$\bullet$}}
\put(121,66){\makebox(11,9){$10$}}
\put(121,49){\makebox(11,11){$\bullet$}}
\put(121,38){\makebox(11,11){$\circ$}}
\put(121,27){\makebox(11,11){$\bullet$}}
\put(121,16){\makebox(11,11){$\circ$}}
\put(121,5){\makebox(11,11){$\circ$}}
\put(132,66){\makebox(11,9){$11$}}
\put(132,49){\makebox(11,11){$\bullet$}}
\put(132,38){\makebox(11,11){$\circ$}}
\put(132,27){\makebox(11,11){$\circ$}}
\put(132,16){\makebox(11,11){$\bullet$}}
\put(132,5){\makebox(11,11){$\circ$}}
\put(143,66){\makebox(11,9){$12$}}
\put(143,49){\makebox(11,11){$\bullet$}}
\put(143,38){\makebox(11,11){$\bullet$}}
\put(143,27){\makebox(11,11){$\bullet$}}
\put(143,16){\makebox(11,11){$\bullet$}}
\put(143,5){\makebox(11,11){$\bullet$}}
\put(154,66){\makebox(11,9){$13$}}
\put(154,49){\makebox(11,11){$\circ$}}
\put(154,38){\makebox(11,11){$\circ$}}
\put(154,27){\makebox(11,11){$\bullet$}}
\put(154,16){\makebox(11,11){$\circ$}}
\put(154,5){\makebox(11,11){$\bullet$}}
\put(165,66){\makebox(11,9){$14$}}
\put(165,49){\makebox(11,11){$\bullet$}}
\put(165,38){\makebox(11,11){$\bullet$}}
\put(165,27){\makebox(11,11){$\circ$}}
\put(165,16){\makebox(11,11){$\bullet$}}
\put(165,5){\makebox(11,11){$\circ$}}
\put(211,80){\makebox(186,8){Second row}}
\put(222,66){\makebox(11,9){$0$}}
\put(222,49){\makebox(11,11){$\circ$}}
\put(222,38){\makebox(11,11){$\bullet$}}
\put(222,27){\makebox(11,11){$\bullet$}}
\put(222,16){\makebox(11,11){$\circ$}}
\put(222,5){\makebox(11,11){$\circ$}}
\put(233,66){\makebox(11,9){$1$}}
\put(233,49){\makebox(11,11){$\circ$}}
\put(233,38){\makebox(11,11){$\bullet$}}
\put(233,27){\makebox(11,11){$\bullet$}}
\put(233,16){\makebox(11,11){$\circ$}}
\put(233,5){\makebox(11,11){$\circ$}}
\put(244,66){\makebox(11,9){$2$}}
\put(244,49){\makebox(11,11){$\bullet$}}
\put(244,38){\makebox(11,11){$\circ$}}
\put(244,27){\makebox(11,11){$\bullet$}}
\put(244,16){\makebox(11,11){$\circ$}}
\put(244,5){\makebox(11,11){$\circ$}}
\put(255,66){\makebox(11,9){$3$}}
\put(255,49){\makebox(11,11){$\bullet$}}
\put(255,38){\makebox(11,11){$\bullet$}}
\put(255,27){\makebox(11,11){$\circ$}}
\put(255,16){\makebox(11,11){$\circ$}}
\put(255,5){\makebox(11,11){$\bullet$}}
\put(266,66){\makebox(11,9){$4$}}
\put(266,49){\makebox(11,11){$\bullet$}}
\put(266,38){\makebox(11,11){$\bullet$}}
\put(266,27){\makebox(11,11){$\bullet$}}
\put(266,16){\makebox(11,11){$\bullet$}}
\put(266,5){\makebox(11,11){$\bullet$}}
\put(266,5){\framebox(11,55){}}
\put(277,66){\makebox(11,9){$5$}}
\put(277,49){\makebox(11,11){$\circ$}}
\put(277,38){\makebox(11,11){$\circ$}}
\put(277,27){\makebox(11,11){$\circ$}}
\put(277,16){\makebox(11,11){$\bullet$}}
\put(277,5){\makebox(11,11){$\bullet$}}
\put(288,66){\makebox(11,9){$6$}}
\put(288,49){\makebox(11,11){$\circ$}}
\put(288,38){\makebox(11,11){$\bullet$}}
\put(288,27){\makebox(11,11){$\circ$}}
\put(288,16){\makebox(11,11){$\circ$}}
\put(288,5){\makebox(11,11){$\bullet$}}
\put(299,66){\makebox(11,9){$7$}}
\put(299,49){\makebox(11,11){$\circ$}}
\put(299,38){\makebox(11,11){$\bullet$}}
\put(299,27){\makebox(11,11){$\circ$}}
\put(299,16){\makebox(11,11){$\circ$}}
\put(299,5){\makebox(11,11){$\bullet$}}
\put(310,66){\makebox(11,9){$8$}}
\put(310,49){\makebox(11,11){$\bullet$}}
\put(310,38){\makebox(11,11){$\bullet$}}
\put(310,27){\makebox(11,11){$\circ$}}
\put(310,16){\makebox(11,11){$\circ$}}
\put(310,5){\makebox(11,11){$\bullet$}}
\put(321,66){\makebox(11,9){$9$}}
\put(321,49){\makebox(11,11){$\circ$}}
\put(321,38){\makebox(11,11){$\circ$}}
\put(321,27){\makebox(11,11){$\circ$}}
\put(321,16){\makebox(11,11){$\circ$}}
\put(321,5){\makebox(11,11){$\circ$}}
\put(321,5){\framebox(11,55){}}
\put(332,66){\makebox(11,9){$10$}}
\put(332,49){\makebox(11,11){$\circ$}}
\put(332,38){\makebox(11,11){$\bullet$}}
\put(332,27){\makebox(11,11){$\bullet$}}
\put(332,16){\makebox(11,11){$\circ$}}
\put(332,5){\makebox(11,11){$\circ$}}
\put(343,66){\makebox(11,9){$11$}}
\put(343,49){\makebox(11,11){$\bullet$}}
\put(343,38){\makebox(11,11){$\circ$}}
\put(343,27){\makebox(11,11){$\circ$}}
\put(343,16){\makebox(11,11){$\circ$}}
\put(343,5){\makebox(11,11){$\bullet$}}
\put(354,66){\makebox(11,9){$12$}}
\put(354,49){\makebox(11,11){$\circ$}}
\put(354,38){\makebox(11,11){$\bullet$}}
\put(354,27){\makebox(11,11){$\bullet$}}
\put(354,16){\makebox(11,11){$\circ$}}
\put(354,5){\makebox(11,11){$\circ$}}
\put(365,66){\makebox(11,9){$13$}}
\put(365,49){\makebox(11,11){$\circ$}}
\put(365,38){\makebox(11,11){$\bullet$}}
\put(365,27){\makebox(11,11){$\bullet$}}
\put(365,16){\makebox(11,11){$\circ$}}
\put(365,5){\makebox(11,11){$\bullet$}}
\put(376,66){\makebox(11,9){$14$}}
\put(376,49){\makebox(11,11){$\bullet$}}
\put(376,38){\makebox(11,11){$\bullet$}}
\put(376,27){\makebox(11,11){$\bullet$}}
\put(376,16){\makebox(11,11){$\bullet$}}
\put(376,5){\makebox(11,11){$\bullet$}}
\put(376,5){\framebox(11,55){}}
\end{picture}
\caption{A pair at 75. Read each array from left to right, top
to bottom. A filled circle denotes a negative sign. The second
row has an empty column at 9. Fill it and empty either of the
other two boxed columns to obtain the other classes.}\label{fig:columns}
\end{figure}

In each fibre compare distinct types on each side in pairs, using
just the first side when $T\ne\varnothing$. Fix one row and try
every multiplier in $H$ and every translation on the other.
A common affine change preserves periodicity, so this tests all
alignments. Of 665 comparisons, 421 admit a difference of proper
period. At 75 all 155 do. For each comparison there, all successful
alignments give the same height and number of exchanges when we
take the least period of the difference. In 149 comparisons the
change exchanges one pair of columns of height
five. One comparison exchanges a pair of height three and five
exchange two pairs of height three. At 69 all eight comparisons and at 81 all
three also admit periodic differences.

\subsection{A restriction on the number of columns}

If $U,V$ are the two sign folds, projecting \eqref{eq:legendre}
gives the usual compression identity \cite[Theorem~3]{DK}
\begin{equation}\label{eq:fold}
       UU^*+VV^*=2(md+1)-2mJ_d.
\end{equation}
The $2d$ entries are odd. Each constant column costs an extra
$m^2-1$ above the minimum square of one. For $m>1$ the two rows
together therefore have at most
\begin{equation}\label{eq:columns}
                         2(d-1)/(m+1)
\end{equation}
constant columns.

\begin{proposition}\label{prop:prime}
If $m>1$ and $d<2m$ is prime, a row of a Legendre pair admits no
distinct row with the same autocorrelation and a $d$-periodic
difference.
\end{proposition}

\begin{proof}
Equal autocorrelations fix the square of the sign sum, by summing
over all lags. An exchange of whole columns changes the sum by a
multiple of $2m$, so the new sum is also one. Thus changed columns
occur in opposite pairs. By \eqref{eq:columns} there must be
exactly two and $d\ge m+2$.

Let $U,U'$ be the old and new folds, with $V$ the other fold.
Then $U-U'=2m([a]-[b])$ at two distinct positions $a,b$.
Write $\|z\|^2$ for the sum of squares of the entries of a real
word on $C_d$. Taking the constant coefficient after multiplying
\eqref{eq:fold} by $zz^*$ gives
\[
 \|Uz\|^2+\|Vz\|^2=2(md+1)\|z\|^2-2m\Big(\sum_i z_i\Big)^2.
\]
The same identity holds for $U'$. Since the square norm of a
difference is at most twice the sum of the two square norms,
\[
 m^2\|([a]-[b])z\|^2\le 2(md+1)\|z\|^2 .
\]
The step $b-a$ runs through the cycle, since $d$ is prime.
In that order take the entries of $z$ to be
$0,1,-2,2,\ldots,-2,2,-1$, with $d-3$ entries of magnitude two.
Here $d\ge5$. Then $\|z\|^2=4d-10$ and
$\|([a]+[b])z\|^2=4$ from the four changes of magnitude.
Consequently $\|([a]-[b])z\|^2=4(4d-10)-4$.
Substitution gives
\[
                   [m(2m-d)-1](2d-5)\le m^2 .
\]
But the left side is at least $(m-1)(2m-1)>m^2$ since $m\ge3$.
\end{proof}

Both nontrivial proper divisors of 77 meet the restriction in
Proposition~\ref{prop:prime}.
A constant difference is zero by the fixed mass. This excludes
the mechanism seen at 75. The exclusion of all other sources of
ambiguity at 77 uses the census.

\subsection{A single deletion on a cycle}

In Figure~\ref{fig:columns} one can move the empty column to either
of two other places. The number three tells us something about the
array before a column is emptied. Write $[j]=X^j$ for the point
mass at $j$ and $\omega(D)$ for the number of distinct primes
dividing $D$, with $\omega(1)=0$.

\begin{theorem}[Single deletion]\label{thm:deletion}
Let $F$ be a real array on $C_d$, $d\ge1$, and $c\ne0$ real.
Let $S$ consist of the positions $j$ for which $F-c[j]$ has the
same periodic autocorrelation as $F-c[0]$ at every lag.
If $H_0$ is the subgroup of periods of $F$ and $D=d/|H_0|$, then
\[
                   |S|=|H_0|\,2^b,\qquad 0\le b\le\omega(D).
\]
Modulo periods these are independent binary choices on disjoint
groups of prime-power coordinates. The set $S$ is independent of
$c$. For odd $D$ the upper bound is attainable.
\end{theorem}

\begin{proof}
Each nonzero Fourier coefficient allows at most two values of the
corresponding character at the deletion. Indeed, put
$z=\sum_iF_i\chi(i)$ and $w=\chi(j)$. The equation
$|z-cw|=|z-c|$ reduces to
\[
                    (w-1)(\overline z w-z)=0.
\]
The characters with $z\ne0$ give all the constraints by Fourier
inversion. Their common kernel is $H_0$ and the least common multiple
of their orders is $D$. Thus $S$ is a union of period cosets.

Work modulo $D$. For each $p^a\Vert D$ some such character has
order divisible by $p^a$, so its value determines $j\bmod p^a$.
Each coordinate is fixed at zero or takes two values $0,u_p$ on
$S$. Attach a bit to each varying coordinate, set to one at $u_p$.
A constraining character of order $r$ depends on $j\bmod r$.
It reads the bits with $u_p\not\equiv0\bmod p^{v_p(r)}$
directly. The other bits do not enter this residue. The bits it
reads show the all-zero pattern and at most one other pattern.
Since each takes the value one somewhere on $S$, the second
pattern, when present, consists entirely of ones.

Group the varying coordinates by equality of their bits as functions
on $S$. Each character reads bits from at most one block. Conversely,
assigning a common bit arbitrarily on each block gives every
constraining character a pattern already attained. Fourier inversion
therefore gives all the stated choices.

For odd $D>1$ sum the indicators of $\{0,1\}$ on the separate
prime-power coordinates, each pulled back to the product. All
mixed Fourier coefficients vanish, and a primitive character on
each single axis has nonzero coefficient. Thus there is no period
on $C_D$ other than zero. On a single axis the coefficient is a
real multiple of $1+\chi(1)$, allowing both 0 and 1 there. Pullback
to $C_d$ scales the nonzero coefficients by $|H_0|$ and preserves
these choices. For $D=1$ take a constant array.
\end{proof}

\subsection{The first triple}

An \emph{exchange} interchanges two constant columns of opposite
signs. We require the same column height throughout.

\begin{theorem}\label{thm:triple}
The least odd length at which one row of a binary cyclic Legendre
pair has three distinct realizations with a fixed mate, each two
related by one exchange of height $m>1$, is 75. Through 81 the
only possibility is $m=5$, $d=15$. Before emptying one column
the common negative support has counts $(2,2,2,3,5)$ repeated
three times up to an affine change. Exactly the three full columns
can be emptied. The three choices can give inequivalent pairs.
\end{theorem}

\begin{proof}
Three equal-size sets differing pairwise by one exchange have
either a common intersection one smaller or a common union one
larger. Indeed, after replacing $x$ by $y$, another exchange from
the original set must remove $x$ or insert $y$ to be adjacent to
the first replacement. Apply this to the constant columns of one
sign. By choosing which sign to count, we can start from one support
and empty one of three full columns. The three resulting supports
have weight $(md+\epsilon)/2$ with the same $\epsilon=\pm1$.
Their autocorrelations agree because the mate is fixed.

Let $F$ be the column counts before emptying. Apply
Theorem~\ref{thm:deletion} with $c=m$, putting one of the three
columns at zero. Equality at lag zero for the two folds forces
$F_j=m$ at every allowed position. Thus each position counted is
a genuine deletion. At any nonprincipal character the squared
modulus after deletion is at most $h=(md+1)/2$ by \eqref{eq:norm},
which gives the same bound on either sign support.

\proofstep{A period forces the shape at 75}
Suppose $F$ has a period of prime order $\ell$. Then
$\ell\mid 2m+\epsilon$ since its mass is divisible by $\ell$.
A full column belongs to a whole orbit of full columns. All of
these remain constant after deletion, so
$\ell\le2(d-1)/(m+1)$ by \eqref{eq:columns}.
For $m\ge5$ the odd integer $d/\ell$ exceeds $(m+1)/2$ and is
at least five. Through 81 only $m=5,\ell=3,d=15$ remains.
The number of choices is a multiple of three and the column bound
is less than five. There are exactly three.

Here $3\mid10+\epsilon$ forces the negative support. Each period
block of length five has mass $(37+5)/3=14$. In the fold of the
sign pair onto $C_5$ after deletion, the residue of the deleted
position gives $15-2(15-5)=-5$. The other four entries are $15-6F_j$.
If one has absolute value at least nine, the two folds together
have squared sum at least $25+81+3\cdot9+5=138$, exceeding
$152-30=122$. The remaining counts therefore lie in $\{2,3\}$
and sum to nine. An affine change modulo five places the three
and five as stated and lifts to an affine change modulo fifteen.

For $m=3$ we have $\ell=5$ or 7. Fold the sign rows further to
$r=d/\ell$ positions. One entry on the changed side has absolute
value $m(\ell-2)$ and the rest are odd multiples of $\ell$.
The other side has odd entries. Comparing the squared sum with
$2(md+1)-2m\ell$ yields
\[
 m^2(\ell-2)^2-1\le(r-1)(2m\ell-\ell^2-1).
\]
At seven the right side is nonpositive. At five we need $r\ge21$.

\proofstep{Without a period the powers are too large}
Suppose $md\le81$ and $F$ has trivial period. By
Theorem~\ref{thm:deletion} at least two distinct primes divide $d$,
and $d\le27$. Thus $d=3q$ with $(m,q)=(3,5),(3,7)$ or $(5,5)$.
All primitive Fourier coefficients vanish since a faithful character
takes distinct values at the three deletions. On $C_3\times C_q$
only the two axes remain, so $F$ is a sum of a row and a column
function. Both coordinates vary over two values on the deletion
set. Since $F$ attains its maximum $m$ there, write
\[
 F(i,j)=m-u_i-v_j,\qquad u=(0,0,a),\qquad v_j\ge0
\]
after ordering the three indices. These deficits from the separate
maxima are integers by taking differences. At least two $v_j$ vanish
and $a\ge1$ by aperiodicity. Put $B'=\sum_jv_j$. Mass and the
power at order three give
\[
 qa+3B'=(3qm-\epsilon)/2-m,\qquad q^2a^2-qam+m^2\le h.
\]
Indeed the two deficits $qa$ and $m$ are at different positions
on the three-cycle. The inequality excludes $(3,7)$ and forces
$a=1$ for $q=5$. The mass equation leaves $(m,B')=(3,5),(5,9)$.
On the $q$-axis the nonprincipal powers are those of $3v+m[j_0]$
with $v_{j_0}=0$ at a deletion. Parseval and Cauchy give
\[
\begin{aligned}
 (q-1)h &\ge 9\left(q\sum_j v_j^2-(B')^2\right)-6mB'+(q-1)m^2\\
        &\ge 18(B')^2/(q-2)-6mB'+(q-1)m^2 .
\end{aligned}
\]
This would require $92\ge96$ and $152\ge316$, respectively.

\proofstep{The three choices can be inequivalent}
In Figure~\ref{fig:columns} each negative support has weight 37.
The first has overlaps on lags 1 to 37
\[
\begin{aligned}
 &15,17,17,17,19,17,17,19,18,18,19,17,18,19,15,19,20,20,\\
 &17,19,19,20,17,17,18,19,18,18,17,19,18,19,20,16,18,17,19 .
\end{aligned}
\]
The second has their termwise complements to 36. Filling column
nine gives the three identical blocks above, so emptying any of
the three boxed columns preserves the autocorrelation.
The first list has maximum 20 and the second maximum 21, ruling
out exchange. The first minimum occurs only at 1 and 15 up to
sign, so its preserving units are $\pm1$. For deletions at
9, 14 and 4 before centering, the centered second rows start with
$001,100,101$ and their reversals with $011,110,111$. All six
differ, proving inequivalence.
\end{proof}

\subsection{Distance multisets on a cycle}

The independent choices in Theorem~\ref{thm:deletion} also answer
the first question in \cite[Section~6]{Estrada} for nonempty proper
sets. For the binary connection between equal distance counts and
deletion see \cite[Section~2]{OTT}.

\begin{corollary}\label{cor:cycle}
Let $S$ be a nonempty proper set of vertices of the cycle on $C_n$,
$n\ge4$. Partition its complement by the multiset of distances to
$S$. The possible minimum class sizes $k$ are precisely the divisors
of $2n$ less than $n$. For each such $k$ the least size of $S$ is
\[
   \begin{cases}
       k/2 & k\nmid n,\\
       k   & k\mid n,\ n\text{ even},\\
       2k  & k\mid n,\ n\text{ odd}.
   \end{cases}
\]
\end{corollary}

\begin{proof}
Let $F$ indicate the complement. At $x$ in the complement,
$F(x+t)+F(x-t)$ for all $t$ gives exactly the distance information,
counting a coincident position twice. Expanding the autocorrelation
of $F-[x]$ gives the same test. If the period subgroup has size
$h$, pass to the quotient of order $m=n/h$. All class sizes and
$|S|$ are multiplied by $h$ on lifting.

Suppose every class in the quotient complement has size greater
than two. Apply Theorem~\ref{thm:deletion} with each possible
origin in that complement. Each class has at least two independent
bits. Each character at which the quotient indicator $P$ has
nonzero transform sees at most one of them. Thus if $P$ is nonzero
at a primitive $t$th root for $t\mid m$, each class projects with
even multiplicities modulo $t$, so $X^t-1$ divides $P$ modulo
two. If $P$ vanishes at the primitive root, $\Phi_t$ divides
$P$ over $\Z$. Both cases give $\Phi_t\mid P$ modulo two.

Write $m=2^a v$ with $v$ odd. Take $t=2^a u$ for $u\mid v$.
When $a=0$ the product of these coprime factors is $X^m-1$,
impossible since $P\ne0$ has degree below $m$. When $a>0$ they
reduce to $\Phi_u^{2^{a-1}}$ with distinct coprime bases since
$X^v-1$ is squarefree. Their product is $X^{m/2}-1$. Thus the two
halves of $P$ coincide, contradicting aperiodicity.

Consequently $k=h$ or $2h$. A singleton on the quotient gives
minimum one for even $m$ and two for odd $m$. For $m\ge3$ two
adjacent vertices give the opposite result. Indeed the ordered
distances to $0,1$ distinguish all vertices, since otherwise the
sum of two distinct positions would be both zero and two modulo
$m$. Forgetting order identifies exactly reflections $x\mapsto1-x$.

If $k\nmid n$, take $h=k/2$ and lift a singleton. If $n$ is odd
and $k\mid n$, we need $h=k$ and a singleton fails, so lift two
adjacent vertices. Finally, for even $n$ and $k\mid n$, a size
below $k$ would force $h=k/2$ and a singleton on an even quotient.
For even $n/k$ lift a singleton with $h=k$. For odd $n/k$ lift
two adjacent vertices with $h=k/2$, possible since $k$ is even.
\end{proof}

\section{Five comparisons with earlier counts}\label{sec:earlier}

The distinction between a row choice and its alignment gives two
checks on an enumeration. We can reconstruct the intermediate
row counts, and we can ask which pair totals are consistent with
the rows already in hand. For the second check make a graph with
one vertex per participating affine row class and one edge per
unordered compatible pair of vertices, allowing loops. By
Theorem~\ref{thm:fibre} each component is complete bipartite or
a clique with all loops. At $17,37,45,47,55$ each witnessed
edge gives just one pair class. We reconstruct the counts
through 47 (Proposition~\ref{prop:replay}). At 47 the graph alone
already constrains the possible totals (Proposition~\ref{prop:fortyseven}).
At 55 it is useful to ask the same question after compression
(Proposition~\ref{prop:parents}).

\subsection{Reconstruction through 47}

Fletcher, Gysin and Seberry \cite[Sections~5.3--5.4 and
Table~3]{FGS} tabulate the following counts. We specify the
actions used to reconstruct them. $N_D$ counts affine row
classes, $N_P$ those with squared Fourier magnitude at most
$h$ at every nonprincipal character of the indicator, and $N_C$
those with a mate, possibly in the same class. For participating rows,
$N_r$ counts bracelets (up to shift and reversal) and $N_s$
necklaces (up to shift). We compare $N_{GL}$ with our pair
classes. Including shifts in $N_D$ matters. At 17 units alone
give $1\,525$, whereas the printed entry is 95. Indeed the
nonidentity units of orders two, four and eight fix respectively
70, six and two negative eight-subsets each. Those of order
16 fix none. The average is $(24\,310+70+2\cdot6+4\cdot2)/16$.
Including translations gives $(24\,310+17\cdot90)/(17\cdot16)$
since a nonidentity translation fixes none and every other
nonidentity affine map has a unique fixed point.
Turner et al.~\cite[Table~5 and \S8]{TBBG} already checked the
$N_D$ column through 47. Their calculation counts single rows,
so it gives no comparison of pair totals.

\begin{proposition}[Reconstruction]\label{prop:replay}
At the 23 odd lengths from 3 through 47, all five row columns
agree with Table~3 of \cite{FGS}. The pair counts agree at 19
lengths. Table~\ref{tab:earlier} gives the other four.
\end{proposition}

\begin{table}[tbp]
\caption{The five common row counts and the two pair counts.
The penultimate column is from the journal version
of \cite{FGS}.}\label{tab:earlier}
\centering\HouseTableSize
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $N_D$ & $N_P$ & $N_C$ & $N_r$ & $N_s$ &
$N_{GL}$ & Here \\
\midrule
17 & 95 & 11 & 10 & 74 & 146 & 8 & 7 \\
37 & 13\,269\,146 & 77\,403 & 1\,298 & 23\,236 & 46\,470 & 679 & 680 \\
45 & 3\,811\,895\,344 & 6\,095\,209 & 6\,071 & 72\,810 & 145\,620 & 3\,058 & 3\,059 \\
47 & 7\,457\,847\,082 & 9\,364\,413 & 7\,619 & 175\,215 & 350\,430 & 3\,817 & 3\,812 \\
\bottomrule
\end{tabular}

\end{table}

\begin{proof}
We start again with single rows, without using the census lists.
Work on the negative support $S$ of size $k=h-1$. Complementing
the support preserves the nonprincipal Fourier magnitudes and
all the orbit counts.

\proofstep{Generate the affine classes}
Center $S$ and minimize under units. As a first key read the
bits on the subgroup of units that are squares modulo the least
prime divisor of $n$, in increasing position order. A unit takes
this subgroup either to itself or to the other coset. Thus one
can enumerate restrictions on the two cosets separately, dividing
the nonunits between them. Join by weight and first moment,
reject a key beaten on either half, and break ties by the whole
binary integer. Check that $n$ times the sum of the centered
orbit sizes is $\binom nk$. Check the number of minima by averaging
$[z^k]\prod_C(1+z^{|C|})$ over affine maps, where $C$ runs over
the cycles of a map. This is Burnside's count of the orbits.

\proofstep{Test the bound including equality}
Put $a_i=|S\cap(S+i)|$. For $1\le j\le k$ the excess over the
bound from \eqref{eq:norm} is
\[
    |S(\zeta_n^j)|^2-h=-1+\sum_{i=1}^k a_i\,2\cos(2\pi ij/n).
\]
To enclose the cosines, define the polynomials by $V_0=1$, $V_1=X+1$
and $V_{i+1}=XV_i-V_{i-1}$. Then
$V_k(2\cos u)=\sin(nu/2)/\sin(u/2)$. Integer evaluations certify
sign changes on $k$ disjoint intervals of radius $8\cdot2^{-49}$
around the proposed roots. These locate every root in order.
Use 2 exactly at multiples of $n$. Since $\sum_i a_i\le253$,
the sums scaled by $2^{49}$ fit in signed 64-bit integers.

For an undecided sign at order $d$, fold $SS^*-h$ to $C_d$
and multiply by $\prod_{p\mid d}(1-X^{d/p})$ over prime divisors.
This kills precisely the nonprimitive characters. Since the
coefficients are rational, vanishing at one primitive root is
equivalent to vanishing at all its conjugates. Thus a zero product
is equivalent to equality. Otherwise bisect the intervals until the sign
is decided.

Of $12\,110\,972\,870$ affine classes, $17\,829\,367$ pass.
The only equalities among survivors occur at 45, for 410 classes
at order 15. None can have a mate. Such a mate $S'$ would vanish
at $\zeta_{15}$. Since $\Phi_{15}\equiv\Phi_3^4\bmod 5$, this
would make $S'(\zeta_3)$ divisible by five in $\Z[\zeta_3]$.
Its squared magnitude would be zero or at least 25. The first
requires $3\mid22$, and the second exceeds the bound 23.

\proofstep{Pair the survivors}
The required overlaps at nonzero lags are $k-1-a_i$. Group
by the common unit orbit of the overlaps and their complement,
discarding rows without a mate. Count the centered unit images
with and without identifying reversal. For each actual lag word
chosen to represent a component, form the Cartesian product of
bracelets over it and its complement. Take minima under common
units and exchange. This gives $15\,034$ classes of total ordered
mass $3\,787\,952\,409$. Comparing only now with the input lists
gives agreement on every representative and mass. The supplement
gives all columns in the order of the original table.
\end{proof}

The Wollongong typescript \cite[Table~3]{FGSweb} stops at 45.
It gives seven at 17. Its values $200,284,2\,013$ at $31,33,43$
agree with our edge counts, while the journal's $201,287,2\,014$
agree with our counts after including relative alignments. These
agreements do not identify the historical algorithms.

\subsection{What the witnesses alone force}

There is another check before taking any quotient. The solutions
of the Hadamard ideal in \cite[Definition~1 and (4)]{KKS} are
precisely the ordered pairs counted here. The two linear equations
fix both sums to one. Their (3) tests one lag from each opposite pair.
Our ordered counts agree at all twelve lengths through 25.
After division by $n^2$ the counts of centered pairs increase
throughout that range. Their first decrease in our lists is from
$23\,384$ at 31 to $22\,920$ at 33, even though the ordered
mass increases.

At 17 a direct scan of all $24\,310$ normalized rows recovers the
$93\,058$ ordered pairs of \cite[(4)]{KKS}. The masses of the
seven classes are $578$, twice $9\,248$ and four times $18\,496$. Here is a loop where the
exchange correction matters. The centered negative support
$\{4,5,9,11,12,13,15,16\}$ gives
\[
      K=\{1,16\},\quad H=\{1,4,13,16\},\quad T=\{2,8,9,15\}.
\]
The cosets of $K$ in $T$ are interchanged by inversion, since
$2^{-1}=9$ modulo 17. They give one class.

Medianik \cite[Table~3 and p.~79]{Med01} also reports eight
solutions at his parameter nine, corresponding to length 17.
His two row counts there are 95 and 11, agreeing with $N_D$
and $N_P$. We have not identified the source of the difference
in the pair count.

At 37 and 45 the witnessed edges already exceed the printed pair
counts. Every loop lies on a vertex by itself, with 39 such
components at 37 and none at 45. In each graph just one bipartite
component has both parts of size at least two. It is the $2$ by $4$ component of
Section~\ref{sec:eight} at 37 and a $2$ by $2$ component at 45.
Only within that component could one drop a single edge without
losing a vertex.

\begin{proposition}\label{prop:fortyseven}
At length 47 the witnessed classes imply that a count of $3\,817$
pair classes would require at least $7\,622$ participating affine
row classes. This implication does not assume completeness of
the list.
\end{proposition}

\begin{proof}
The quotient $U_{47}/\{\pm1\}$ has prime order 23. A nonconstant
off-zero lag word has trivial stabilizer in this quotient and
cannot be carried to its distinct complement, since such a unit
would have order two. Thus every nonflat component is bipartite
and each edge contributes once.

In the flat case the negative support has size 23 and overlaps
11. We give the short multiplier argument for this case of
Hall's theorem \cite[pp.~386--387]{Turyn}. Put
$\alpha=S(\zeta_{47})$, so $\alpha\bar\alpha=12$.
The automorphism $\sigma_2$ sending $\zeta_{47}$ to its square
fixes each prime above two or three. Indeed it is Frobenius
above two and a power of Frobenius above three since
$3^{17}\equiv2\bmod47$. Thus $\sigma_2(\alpha)/\alpha$ is a unit
of magnitude one at every embedding. It is a root of unity by
Kronecker's theorem, hence $\pm\zeta_{47}^t$. Reduction modulo
$1-\zeta_{47}$ rules out the minus sign. Equality at $\zeta_{47}$
and at one now gives $2S=S+t$. Centering forces $t=0$.
The two nonzero orbits of doubling have size 23 and are exchanged
by reversal, giving only the witnessed loop.

The other components on the witnessed vertices are $3\,803$
single edges and four stars with two edges. A new vertex in
one of these components meets at most two old vertices. Two
new vertices add at most four edges, even when put on opposite
sides of the same star, where the bound is $2+1+1$. A new
component on two vertices contributes at most one edge.
Five further classes therefore need at least three vertices in
addition to the $7\,619$ already present.
\end{proof}

\subsection{A parent without a lift at 55}

Turner, Kotsireas, Bulutoglu and Geyer \cite[Section~5.1]{TKBG}
report $18\,042$ inequivalent pairs on $36\,050$ decimation
classes. Their decimation classes of single rows include shifts.
The list here gives $18\,046$ pair classes on $36\,058$ affine
row classes. In fact the witnesses already give $18\,046$ distinct
unordered edges, comprising $17\,978$ single edges and 34 stars
with two edges. We can compare an earlier stage of the calculation
where binary liftability is still undecided.

For $d=5,11$ set $m=55/d$. Compress $A,B$ by adding entries
in each residue class modulo $d$. Call a compressed pair a
\emph{parent} if each row has entries in $\{0,\ldots,m\}$ and
sum 28, and
\[
                 \bar A\bar A^*+\bar B\bar B^*=28(1+mJ_d).
\]
This is \eqref{eq:norm} projected to $C_d$, equivalently the
power condition in \cite[(5)]{TKBG} with these masses.
Use the same pair action at width $d$. A lift is a binary cyclic
Legendre pair whose compression represents the given parent class.

\begin{proposition}\label{prop:parents}
All 17 parent classes at width five have binary lifts at length
55. At width eleven exactly $1\,520$ of $1\,521$ have lifts.
The remaining parent has the same two labelled autocorrelations
as a parent with 14 classes of lifts.
\end{proposition}

\begin{proof}
Center by the first moment, using that 28 is prime to $d$.
Enumerate the first $d-2$ entries. The mass fixes the sum of
the last two and the moment fixes the last one modulo $d$.
Try every value in range. The squared norm must leave room in
$28(m+1)$ for at least the most even distribution of the other
row's mass. Group by complementary overlaps as before. Checking
every unit alignment gives one pair class per edge. The counts
are 17 and $1\,521$. Projecting the binary witnesses gives all
17 and all but one of the $1\,521$.

Here are the two parents in question, $(X,Y)$ and $(Z,Y)$,
indexed from zero.
\[
\begin{aligned}
 X&=(2,4,3,3,1,3,3,3,2,1,3),\\
 Z&=(2,1,3,3,3,1,3,2,4,3,3),\\
 Y&=(3,3,1,1,3,3,0,4,3,3,4).
\end{aligned}
\]
For both $X$ and $Z$ the overlaps at lags zero through five
are $(80,70,71,66,72,73)$. They are inequivalent. In $X$ the
4 is midway between the two 1s, in $Z$ it is not.

We can decide both lift counts without assuming completeness at 55.
Fix the first singleton column in each row by putting its one
in the least position of that residue. Translation by multiples
of eleven does this uniquely. Choose subsets of five sites with
the specified sizes in the remaining columns. This gives
$125\,000\,000$ lifts of $Y$ and $2\,500\,000\,000$ of each
of $X,Z$.

For a lift $W$ of $Y$, the required overlaps of its mate are
28 on the diagonal and $28-(WW^*)_t$ at nonzero lags $t$.
The corresponding circulant must be positive semidefinite,
being a Gram matrix of translates. Reject only on a negative
quadratic form, using 27 fixed integer probes in the supplement.
This leaves $921\,620$ choices of $W$. Index by the first ten
required overlaps. For each lift of $X$ or $Z$, compare all lags
at every match. The counts are 56 and zero. The 56 come four
each from 14 binary classes, by expanding the allowed actions and
fixing the singletons again. Every unit modulo eleven lifts to
a unit modulo 55, and all other parent actions lift as well.
Thus the zero applies to the whole class of $(Z,Y)$.
\end{proof}

The difference between zero and 14 persists even when the second
row $Y$ is given. A test supplied with $Y$ and both complete
autocorrelation arrays has identical inputs for the two parents.
If it keeps all the binary solutions, it must also accept the
parent with no lift.

The preprint reports 17 and $2\,051$ compressed pairs, expanded
to 31 and $3\,038$ by \cite[(15)]{TKBG}. For comparison, at each
endpoint of each of our edges count distinct centered unit images
with the same literal overlaps. At width five the two counts are
$(1,1),(1,2),(2,2)$ on one, two and fourteen edges respectively.
At eleven they are $(1,2)$ on nine edges and $(2,2)$ on
$1\,512$. Expanding one endpoint per edge in this way gives
31 to 33 and $3\,033$ to $3\,042$, depending on the choice of
endpoint. Both expanded counts lie in these ranges. This does
not recover the starting count of $2\,051$ or specify which
images were used. Without the respective historical lists we
cannot identify particular omissions or assign a cause to any
of the differences.

\section{Gram sets in the census and at arbitrary lengths}\label{sec:gram}

The cross term in \eqref{eq:gram} records how the two rows sit
relative to each other after centering. There are two ways to use
it. One may be given a single ordered array at fixed lag labels.
Alternatively, a pair class $\mathcal C$ determines a set
\[
 \mathcal G(\mathcal C)=
 \{(AA^*,BB^*,AB^*):(A,B)\text{ is a centered representative of }\mathcal C\}.
\]
We call this its \emph{Gram set}. It is the union of the orbits
of two arrays under common units and exchange. Starting from one
ordered centered pair, take its Gram array and that of $(A,B^*)$.
The two cross terms are $AB^*$ and $AB$. Reversing both rows is
already a common unit, and exchange switches the two diagonal
entries and reverses the cross term. Equality of sets allows the
two matches to use different units.

\begin{lemma}\label{lem:orientations}
Let $(P,Q),(C,D)$ be the positive indicators of two centered
Legendre pairs with the same ordered Gram array. Their Gram sets agree if and only if
there is a unit $u$ such that
\[
 CD=S_u(PQ)
\]
and $S_u$ preserves or exchanges the two diagonal entries.
In this notation
\begin{equation}\label{eq:squares}
 C^2 QQ^*=S_u(PQ)\,PQ^*,\qquad
 D^2 PP^*=S_u(PQ)\,QP^* .
\end{equation}
These two identities use only equality of the first arrays and
the displayed cross-term match, even for arbitrary binary
indicators on a positive cycle.
\end{lemma}

\begin{proof}
The first orbits already agree. Orbits are equal or disjoint,
so the two remaining orbits must agree as well, even when
the first and second orbits coincide. If the second arrays
match by exchange and a unit $v$, the cross term becomes
$S_v((PQ)^*)=S_{-v}(PQ)$. Hence $u=-v$ in that case,
with the same effect on the diagonals. Conversely use $u$
in the preserving case, and exchange with $-u$ in the switching case.
For the identities simply multiply $CD$ by $CD^*=PQ^*$
or by $DC^*=QP^*$ and substitute the equal diagonals.
\end{proof}

\begin{theorem}[Census calculation]\label{thm:gram}
The 958\,107 listed classes through 81 give 203\,856\,619 ordered
centered pairs and 203\,856\,399 different Gram arrays. Of the 142 arrays
realized more than once, 91 meet one pair class and 51 meet two.
Nine unordered pairs of distinct classes have intersecting Gram
sets. All 958\,107 sets are distinct.
\end{theorem}

\begin{proof}
Over each ordered lag pair in the calculation of
Theorem~\ref{thm:counts}, partition its centered Cartesian product
by the cross term. For the negative supports we use
$J_n-A,J_n-B$. Since $2h=n+1$, each of the three overlap counts
then decreases by one at every lag. We compute cyclic products
of these indicators as integer products modulo $256^n-1$ by
substituting $X=256$. There is no carry since each coefficient
is at most $n$. Common units and exchange transport the partition
bijectively to every other ordered lag pair of the profile. Thus
its counts have the same multiplier $2|U_n|/(|H|+|T|)$ as before.
For each repeated array retain all realizations and their original
class indices. Of the 91 repeated arrays confined to
one class, 89 have two realizations and two have six. Of the 51
shared arrays, 24 have two realizations, 24 have four, two have
eight and one has twelve. These multiplicities account for the
difference of 220 between the numbers of pairs and arrays.

Only classes meeting over a repeated array need comparison.
For each such pair, generate all centered representatives, compute
the three arrays by direct differences, and form the two sets.
Writing the larger size first, the triples of sizes of the two
sets and their intersection are
\[
\begin{array}{cl}
 31,\ 43 & (7,3,1),\ (12,12,6)\quad\text{at each length},\\
 63 & (7,7,1),\ (12,12,6)\ \text{twice},\ (24,24,12)\ \text{twice}.
\end{array}
\]
The intersections account for $2(1+6)+1+2\cdot6+2\cdot12=51$
shared arrays. Each intersection is proper on both sides.
\end{proof}

\subsection{A collision at 31}

There is a direct reason for the first failure with a single
array. Gordon, Mills and Welch \cite[p.~625]{GMW} record two
known difference sets with parameters $(31,16,8)$.
In $C_{31}$ take the nonzero squares together with zero,
or take the exponents of the trace-one elements of $\F_{32}$
relative to a primitive element. Each set has size 16 and is
centered since it is invariant under doubling. Both have overlap
eight at every nonzero lag. For the trace set the two binary linear
forms at that lag are independent. For the squares, extend the
quadratic character $\chi$ by $\chi(0)=0$. At $s\ne0$ the bijection
$x\mapsto x/(x+s)$ from the complement of $-s$ to the complement
of one gives $\sum_x\chi(x)\chi(x+s)=-1$. Adding the point mass
at zero leaves the sum unchanged since $\chi(-1)=-1$.

Using two copies of either row now gives the same Gram array.
The square set is fixed by multiplication by $5=6^2\bmod31$.
If the trace set were so fixed, $\Tr(x^5)=\Tr(x)$ on all 31
nonzero elements. Reduce the exponents modulo 31. The two trace
polynomials have disjoint sets of monomials indexed by
$5\langle2\rangle$ and $\langle2\rangle$, contradicting the root
bound. Units preserve the multiplier group of a centered support,
so the classes differ.

\subsection{When a single array suffices}

Here is why the cross term separates all eight classes in the
largest fibre at 37. We allow zeros in either individual spectrum.

\begin{proposition}\label{prop:single-gram}
Suppose that for every prime $p\mid h$,
\[
   -1\in\langle p\rangle\quad\text{or}\quad
   \bigl(p\ne2\ \text{and}\ 2\in\langle p\rangle\bigr)
                     \qquad\text{in }U_n .
\]
Then the ordered Gram array \eqref{eq:gram} of a centered
Legendre pair determines both rows exactly. This applies whenever
$h$ is an odd prime power. The same uniqueness holds at 69 and 77.
\end{proposition}

At $37,73,81$ we have $h=19,37,41$ respectively. At 77 even the
autocorrelations distinguish the listed classes. The result for
the stronger measurement needs no orbit lists.

\begin{proof}
Suppose $(A,B)$ and $(C,D)$ give the same array. At each character
the two vectors have the same outer product with their conjugates
and are nonzero by \eqref{eq:norm}. They differ by a common phase.
Combining these phases gives
\[
 C=RA,\qquad D=RB,\qquad RR^*=1,\qquad R(1)=1,\qquad
 hR=CA^*+DB^*-hJ_n ,
\]
the last by \eqref{eq:norm}. Thus $R$ has denominator dividing $h$.
Since $(n,h)=1$ we can take the first moment
$\mu(F)=\sum_i i F_i\bmod n$ for coefficients in $\Z[1/h]$. We have
\[
 \mu(FG)=F(1)\mu(G)+G(1)\mu(F),\qquad
 \mu(S_u F)=u\mu(F).
\]
Hence $C=RA$ gives $h\mu(R)=0$, so $\mu(R)=0$. An integral
element with norm product one, mass one and moment zero must be
the identity. Its squares sum to one, so it is a single signed
point, and the mass and moment determine the sign and position.

\proofstep{Removing denominator primes}
For $u=p^j\bmod n$ with $p\mid h$, $j\ge0$, the denominator
of $U=(S_uR)R^*$ is prime to $p$. Indeed let $p^b$ be the
$p$-part of its least denominator and $t$ the order of $u$.
Telescoping gives
\[
        \prod_{i=0}^{t-1}S_{u^i}(p^b U)=p^{bt}.
\]
If $b>0$, reduce modulo $p$. The first factor is nonzero and
the product zero. But $S_u$ acts as the $j$th iterate of
Frobenius, so the product is a power of the first factor.
There are no nonzero nilpotents since Frobenius permutes the
group basis. If $u=-1$ the same argument applied to
$RR^*=1$ removes $p$ from the denominator of $R$ itself. Indeed
if $p^a$ were needed, $(p^aR)^{1+p^j}$ would vanish modulo $p$.

Under the prime condition $R$ has odd denominator and $(S_2R)R^*$
is integral, hence the identity by the same norm, mass and moment
conditions. Modulo two the unit $R$ satisfies $R=S_2R=R^2$,
so $R\equiv1$ and the binary rows agree. For $h=p^a$ odd we
have $2\equiv p^{-a}\pmod n$.

\proofstep{Length 69}
Since $5^{11}\equiv-1\pmod{69}$, $V=7R$ is integral and
$(S_7R)R^*$ is integral, so $S_7V=V$. The entries of $V$ sum
to seven and their squares to 49. Multiplication by seven fixes
the subgroup of order three and has orbits of length 22 elsewhere,
since $7^{11}\equiv-1\pmod{23}$ and $7\not\equiv-1\pmod{23}$.
At most two long orbits can carry nonzero entries, necessarily
constant at $1$ or $-1$ on each. Let $s$ be the sum of the three
fixed entries. One nonzero long orbit leaves $|s|\ge15$ and squared norm 27 on those entries.
Two leave $|s|\ge7$ and squared norm five. Both violate Cauchy's
inequality. Thus $R$ acts within each coset of the subgroup.
Some coset of the first row has weight one or two since $3\nmid35$.
Since $R$ has mass one, convolution respects complements within
a coset. After complementing if needed, a point maps to an
indicator. Thus $R$ is integral, as required.

\proofstep{Length 77}
Since $13^5\equiv-1\pmod{77}$, $V=3R$ is integral and again
$S_3V=V$. The orbit lengths on positions of orders $7,11,77$
are $6,5,30$. The entries sum to three and their squares to nine.
A nonzero entry on a six-cycle would leave a single square
equal to three. Thus unless $R=1$, $V$ equals $-2$ at zero and one on a five-cycle,
vanishing elsewhere. This cycle and its negative partition
the nonzero elements of the order-eleven subgroup. Hence
$V+V^*=J_{11}-5$ there.

On one coset take an input block $X$ of weight $m$ and its
output $Y=VX/3$. Then
\[
        6\langle X,Y\rangle=\langle X,(V+V^*)X\rangle=m(m-5)\ge0 .
\]
Apply this also to complements to get $m\in\{0,5,6,11\}$.
Over the fourteen input blocks the weights sum to 78 and their
squares to $39(1+11)=468$, by projecting \eqref{eq:norm} to
$C_7$ and taking the coefficient at zero. Thus
$\sum(m-5)(m-6)=30$, so exactly one block is constant. Its
row has weight at most 36 or at least 41, contradicting 39.
\end{proof}

\subsection{A bound for a whole profile}
A profile may contain many classes. How many of them can still
look alike when we know the whole Gram set? We now allow any
odd length $n\ge3$ and any realized profile. Recall that $H$
fixes the ordered lag arrays and $T$ exchanges them. Write
$\omega(d)$ for the number of distinct prime factors of $d$ and put
\[
                 r(n)=\sum_{p^a\parallel n}\omega(\varphi(p^a)),
\]
with one term for each maximal prime power dividing $n$.
A \emph{Gram fibre} consists of all classes with the same Gram set.

\begin{theorem}\label{thm:profile-mean}
Suppose both rows are nonzero at every character of $C_n$.
Choose a class uniformly from the entire profile and let $W$ count
all classes with its Gram set, including itself. Then
\[
          W\le |H\cup T|,\qquad
          \E W\le 8\cdot12^{r(n)}=n^{o(1)}
\]
uniformly in the profile as $n\to\infty$. The same bounds hold
if we sample a normalized ordered pair uniformly from this profile,
still counting classes. Within each Gram fibre the stabilizer of a
centered representative under simultaneous units is constant.
\end{theorem}

The hypothesis can be read off from the autocorrelations. It
includes characters of proper order. For instance, if both sign
autocorrelations are constant off zero, both equal $-1$ there,
and each positive indicator has squared magnitude $h/2$ at every
nonprincipal character. Here $H=T=U_n$.

If the $b$ classes of the profile give $g$ Gram sets of multiplicities
$w_i$, then under uniform class sampling $\E W=\sum_i w_i^2/b$,
so $g\ge b/\E W$ by Cauchy's inequality. Under either sampling rule,
$\Pr(W\ge n^\epsilon)\le n^{-\epsilon+o(1)}$ for every fixed
$\epsilon>0$. This leaves open how often $W=1$.

In Appendix~\ref{sec:profile-mean} we turn the two matches
of Lemma~\ref{lem:orientations} into linear equations. We test
the multiplier one coordinate at a time. At a step with $m$ choices,
at most two remain for a nonexceptional output. For uniform
$H$-orbits with the same joint support in these coordinates,
the conditional probability of an exception given earlier tests is at most $4/m$.

We next sample uniformly from a trace family inside one nonconstant
profile. For a single oriented array we count matches within the
family. For the whole Gram set we can count all competitors at
that length.

\section{Which trace choices give the same cross term?}\label{sec:products}

\subsection{One step of the construction}
Take $k,\ell\ge2$ and put
\[
   q=2^k,\qquad m=q-1,\qquad e=k\ell,\qquad N=q^\ell-1,\qquad M=N/m .
\]
Identify $C_N$ with $\F_{q^\ell}^\times$ by $i\mapsto\gamma^i$
for a primitive $\gamma$. Embed $C_m$ by $i\mapsto Mi$, so it
corresponds to $\F_q^\times$. Use $J_m$ also for the sum on this
subgroup. For a divisor $d$ of $N$ put $K(d)=U_d/\langle2\rangle$,
taking $K(1)$ trivial. Let
\[
 R=\{i:\Tr_{\F_{q^\ell}/\F_q}(\gamma^i)=1\},\qquad R_x=S_xR
          \quad(x\in K(N)).
\]
As usual we identify a set with its indicator. Squaring preserves
trace one, so $R_x$ is independent of the representative of $x$.

From a pair $A,B$ of positive indicators at $m$ form
\begin{equation}\label{eq:step}
                         R_x A,\quad R_y B .
\end{equation}
This specializes at $\ell=2$ to the trace construction of
\cite[Theorem~3.2, Proposition~4.3 and the example at 255]{Affine}.
For any $\ell$, the row $RA$ is the lift in
\cite[Lemma~B.3]{Gaussian}. In sign coordinates the empty cosets
carry negative signs.

On each line over $\F_q$ the relative trace is either zero
or a linear bijection to $\F_q$. The trace polynomial is nonzero
of degree $q^{\ell-1}<q^\ell$, so the trace is onto. Thus $R$
meets $q^{\ell-1}$ cosets of $C_m$, each once. The others are
empty. For $z\ne0$ the form $v\mapsto\Tr(zv)$ is nonzero by
surjectivity, so it and the trace are independent if $z\notin\F_q$.
They then take prescribed values simultaneously $q^{\ell-2}$
times. For $z\in\F_q^\times$ other than one they cannot both
take the value one. Hence
\begin{equation}\label{eq:kernel}
 R_xR_x^*=q^{\ell-2}(q+J_N-J_m)=:L,\qquad
 L(1+J_m)=q^{\ell-1}(1+J_N).
\end{equation}
The disjoint cosets give binary outputs of weight $q^\ell/2$.
Equations~\eqref{eq:norm} and~\eqref{eq:kernel} give the Legendre
identity. Each separate overlap array is multiplied by $L$
regardless of its label. All evaluations of $L$ are positive.
On the embedded subgroup the old overlaps are multiplied by
$q^{\ell-1}$, so variation there survives.

When the two labels coincide, the output cross term is just
$L\,AB^*$. For the common-generator case of geometric sequences
compare \cite[Theorem~2.1 and remarks]{KCG}, up to lag sign.
Our convention is $(UV^*)_s=\sum_i U_{i+s}V_i$.
At a subgroup lag $Mj$ this gives $q^{\ell-1}(AB^*)_j$ for the
output. The inverse question allows independent labels and even two
different input cross terms.

\begin{theorem}[Trace product test]\label{thm:product}
Suppose $A,B,A',B'$ are real words on $C_m$ and $AB^*$ is nonzero at
every character of $C_m$. At length $N$ the equality
\[
         R_x R_y^* AB^*=R_{x'} R_{y'}^* A'B'^*
\]
holds if and only if $AB^*=A'B'^*$ and one of the following holds
in $K(N)$.
\[
       x=y,\ x'=y',\qquad (x',y')=(x,y),\qquad
                  (x',y')=(-y,-x).
\]
Here $-x$ means multiplication by the label of $-1$.
\end{theorem}

The quotient of the kernel products is algebraic. At each
character it equals the inverse quotient of the input cross
terms. Its valuation therefore depends only on the restriction
of the character to $C_m$. We exploit this by averaging over
all characters with the same restriction.

\subsection{A test by binary digit sums}

For $N=2^e-1$, let $w(a)$ count the ones in the $e$-bit expansion
of the least nonnegative residue of $a$ modulo $N$. Doubling rotates
those bits. Let $T$ be the support of absolute trace one, defined
with a primitive element $\gamma$ of $\F_{2^e}$. Take the valuation
$v$ above two for which a primitive $N$th root $\zeta$ reduces
to $\gamma$, with $v(2)=1$. Such a place is obtained by reducing
$\Z[\zeta]$ via $\zeta\mapsto\gamma$.

\begin{lemma}\label{lem:valuation}
For $e\ge2$ the evaluations of $T$ are nonzero and
\[
 v(T(\zeta^{-a}))=
 \begin{cases}
    w(a)-1 & N\nmid a,\\
    e-1 & N\mid a .
 \end{cases}
\]
\end{lemma}

\begin{proof}
This is the binary case of Stickelberger's formula
\cite[Theorem~2.1]{GMM}. We give the argument to fix the sign of
the exponent. At a nonprincipal character
$\chi_a(\gamma^i)=\zeta^{-ai}$ put
\[
 G(a)=\sum_{z\ne0}\chi_a(z)(-1)^{\Tr(z)}=-2T(\zeta^{-a}).
\]
Squaring the summation variable gives $G(2a)=G(a)$, and
$G(a)G(-a)=2^e$. For the latter, group the two variables by their
ratio. The inner additive sum is $N$ at ratio one and $-1$
elsewhere.

For positive $a,b$ with disjoint one bits and $a+b<N$, group
the variables by their sum. The zero sum contributes zero and
division by the sum in the other terms gives
\[
 G(a)G(b)=G(a+b)
      \sum_{z\ne0,1}\chi_a(z)\chi_b(1-z).
\]
The last sum reduces to $\sum_z z^{N-a}(1-z)^{N-b}$.
The only surviving power is $z^N$, with coefficient
$\binom{N-b}{a}$ odd since the one bits of $a$ occur in $N-b$.
Thus $v(G(a))=w(a)v(G(1))$ by adding one bit at a time.
Since $w(a)+w(-a)=e$ for $N\nmid a$, the product identity gives
$v(G(1))=1$. Finally $T(1)=2^{e-1}$.
\end{proof}

\begin{lemma}\label{lem:weights}
Let $N=2^e-1$ with $e\ge2$. For real numbers $c_x$ indexed by $K(N)$ with $\sum_x c_x=0$,
put $f(a)=\sum_x c_x w(xa)$. If $f$ depends only on $a\bmod m$
for a proper divisor $m$ of $N$, then $f=0$ and $c_x=c_{-x}$
for every $x$.
\end{lemma}

\begin{proof}
Sum over the $l=N/m$ lifts of $a\bmod m$. For each rotation of
the binary digits, the leading bit is one on $(l-1)/2$ lifts plus
the leading bit at the rotated residue of $lxa$. Indeed the residues
before testing the leading bit are equally spaced by $m$,
starting at the least residue $u$ of the rotated $xa$ modulo $m$.
The middle lift $u+(l-1)m/2$ exceeds $N/2$ precisely if $u>m/2$,
the test for $lu$ to exceed $N/2$. Thus
\[
 \sum_{b\equiv a\bmod m} w(xb)=e(l-1)/2+w(lxa).
\]
The constant cancels on summing against $c_x$. By hypothesis
$lf(a)=f(la)$, so taking a maximum of $|f|$ gives $f=0$.

The symmetry of $c$ now follows also from Morrison and Stevens
\cite[Proposition~1.2]{MS}. Indeed for $a\ne0$,
\[
 w(xa)-e/2=\sum_{j=0}^{e-1}
       \left(\left\{\frac{2^jxa}N\right\}-\frac12\right),
\]
since the rotations use each bit in every place once.
The zero sum of $c$ cancels the constants. Thus the coefficients
on units obtained by assigning $c_x$ throughout its doubling
orbit annihilate the first periodic Bernoulli functions, with
value zero at integers. Their result gives symmetry under
negation. We give a direct character proof to make clear why
testing nonunit frequencies matters.

To detect the odd part of $c$, take an odd character of $K(N)$,
that is, one sending the label of $-1$ to $-1$. Write $\chi$ for
the primitive Dirichlet character inducing it and $d>1$ for its
conductor. Then $d\mid N$ and $\chi(2)=1$. At the frequencies of
order $d$ we obtain
\[
 0=\sum_{u\in U_d} f((N/d)u)\chi(u)
   = e\left(\sum_{\substack{u\in U_d\\ d/2<u<d}}\chi(u)\right)
                           \sum_x c_x\chi(x)^{-1}.
\]
In fact the leading bit of $(N/d)u$ tests the upper half of the
residues, and rotating does not change the character weight.
The half-sum is nonzero by Pomerance and Ulmer
\cite[Lemma~2.2]{PU}, whose lower half gives its negative.
Testing at the conductor avoids any imprimitive vanishing factor.
Thus every odd Fourier coefficient of $c$ is zero, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:product}]
Return to $e=k\ell$. Let $T_0$ be the base-field absolute trace-one
support with generator $\gamma^M$. Transitivity of trace gives
$T=RT_0$. Indeed an element of absolute trace one has nonzero
relative trace, and dividing by that trace puts it in $R$.

Take $c=[x]-[y]-[x']+[y']$ on the label group and form $f$ as
in Lemma~\ref{lem:weights}. The quotient of the two kernel products
at $\zeta^{-a}$ depends only on $a\bmod m$, since it equals the
quotient of the input cross terms in reverse order. The kernel
quotient lies in $\Q(\zeta)$ even for real inputs. We take the
valuation only of this algebraic number, obtaining
\[
  v(R_x)-v(R_y)-v(R_{x'})+v(R_{y'}),
\]
with all evaluations at that character. Here we used the common
norm \eqref{eq:kernel} to remove the stars. Replacing each $R_u$
by $S_uT$ changes this expression only by a function of $a\bmod m$,
since $S_uT_0$ is supported on $C_m$. Lemma~\ref{lem:valuation}
now gives $f(a)$, with the common valuation at zero cancelling too.
Thus Lemma~\ref{lem:weights} gives $c_u=c_{-u}$.

In the free abelian group on labels subject to $[-u]=-[u]$,
we get $[x]+[-y]=[x']+[-y']$.
Opposite labels are distinct since $-1$ is no power of two modulo
$2^e-1$ for $e\ge3$. A zero sum means two diagonal pairs.
Otherwise the two signed letters agree as multisets, giving the
other two alternatives. In all three cases the kernel products
agree by \eqref{eq:kernel} or commutativity. They have no zero
Fourier values, so cancellation gives equality of the input
cross terms. The same identities give sufficiency.
\end{proof}

\section{A trace family within one profile}\label{sec:tower}

Iterate \eqref{eq:step} starting from the positive supports
\begin{equation}\label{eq:seed}
 A_0=\{0,1,7,8,9,10,12,13\},\qquad
 B_0=\{2,3,4,7,8,10,12,14\}.
\end{equation}
Take relative degrees $\ell_i\ge2$ and put $e_0=4$,
$e_i=\ell_i e_{i-1}$ and $N_i=2^{e_i}-1$. Write
\[
 K_i=K(N_i),\qquad
 r_i=|K_i|=\varphi(N_i)/e_i,\qquad P_i=\prod_{a=1}^i r_a .
\]
Thus $P_0=1$, $r_0=2$ and $N_0=15$. At step $i\ge1$ take
$q=2^{e_{i-1}}$ and independent labels $p_i=(x_i,y_i)\in K_i^2$.
Fix a primitive element for each step. We call the resulting
ordered words \emph{outputs} and their ambient pair classes the
\emph{family} for that chain. The counts apply to every chain.
Unless specified otherwise, asymptotic statements take all
$\ell_i=\ell$ for a fixed integer $\ell\ge2$. We count the family for
this chain. We do not assume that it exhausts the profile.

The construction of many inequivalent rows by iterated field
extensions goes back to Gordon, Mills and Welch
\cite[Theorems~4 and~5 and \S10]{GMW} for difference sets.
In that setting the overlaps are constant away from zero.
Here the two rows admit independent choices. We track the action
on their labels to count matches of one array here and of the
whole Gram set in Section~\ref{sec:sets}.

\begin{proposition}\label{prop:family}
At level $s\ge1$ the $P_s^2$ ordered outputs are centered and
distinct. They represent $2r_sP_{s-1}^2$ classes with identical
labelled autocorrelations, both nonconstant off zero. For fixed
$\ell$ their number is $N_s^{1+2/(\ell-1)-o(1)}$.
Two outputs are equivalent precisely when a common unit equal to
one modulo 15 carries one to the other.
\end{proposition}

\begin{proof}
The seed positions sum to 60 on both sides. The two lists of
overlaps at lags 1 through 7 are $(5,4,5,3,3,4,4)$ and
$(3,4,3,5,5,4,4)$. This checks \eqref{eq:norm}.
Neither indicator vanishes at a character. At prime order $p$
vanishing would force equal residue counts and $p\mid8$.
Vanishing at order 15 would, by conjugacy, remove all mixed
frequencies on $C_3\times C_5$. The indicator would be a sum of
a row and a column function. A binary such sum is constant in one
direction, again impossible by its weight. Indeed two distinct
values in each direction would give at least three sums.
Nonvanishing persists by \eqref{eq:kernel}, and the same equation
propagates the common nonconstant overlaps.

We use the coset sums as in the proof of \cite[(B.2)]{Gaussian}.
The kernel positions sum to zero since doubling fixes the kernel.
A centered lower row therefore gives a centered output. Conversely,
in each occupied coset the sum of the new positions equals $q/2$
times its kernel position, since the sum of the lower positions
multiplied by $M=N_i/N_{i-1}$ vanishes modulo $N_i$.
This determines the position since $q/2$
is a unit modulo $N_i$. Subtracting the position recovers the lower
row. The kernels have distinct labels by Theorem~\ref{thm:product},
since $R_x=R_y$ gives $R_xR_y^*AB^*=R_yR_y^*AB^*$ for the
same lower pair. Recovery determines every label and commutes
with units.

An equivalence between outputs descends to the seed, where
centering removes translations and exchange is impossible since
only $A_0$ contains zero. A unit preserving $A_0$ must fix 10 and
preserve $\{9,12\}$, by the gcd with 15. Fixing 10 forces the
unit to be one modulo three. Preserving $9+12$ forces it to be
one modulo five. The second
multiplier can differ only by sign and $B_0^*\ne B_0$. Thus the
multipliers agree and reduce to one modulo 15. Conversely each
such common unit acts within the outputs.

On labels this action has image
\[
                  H_s=\ker(K_s\longrightarrow K_0).
\]
Indeed every unit modulo a divisor lifts. Impose residue one
modulo the primes absent from the divisor, by the Chinese
remainder theorem. A unit reducing to a power of two at 15 can
be adjusted by that power. Representatives equal to one modulo
15 differ by a power of 16, which fixes both seed and kernels.
Each $u\in H_s$ acts by its reduction on both labels at each
step. The action is free at the top, giving $P_s^2/(r_s/2)$ classes.

For fixed $\ell$ we have $\log_2 r_i=e_i-i\log_2\ell+O_\ell(1)$.
In fact $\varphi(N_i)/N_i$ stays bounded away from zero whenever
the degrees are drawn from a fixed finite set. If a prime divides
$N_i$, the order $b$ of two at that prime divides $e_i$.
There are at most $b$ primes of order $b$ since they divide
$2^b-1$, and each is one modulo $b$. Their reciprocals therefore
sum to $O((1+\log b)/b)$. Summing over $b$ supported on a fixed
finite set of primes converges by geometric series, and here
only the primes dividing two or a degree are needed. This gives
the assertion on $\varphi$. For fixed $\ell$, summing the
logarithms gives $\log_2 P_{s-1}=e_s/(\ell-1)+O_\ell(s^2)$,
as required.
\end{proof}

The exponent three for $\ell=2$ already occurs with constant
off-zero autocorrelations \cite[Theorem~5.4(1)]{Gaussian}.
We give the count in our notation. Start with a trace-one set of size
eight at 15. At each quadratic step distinct translation classes
of the lower sets give inequivalent upper sets by
\cite[Theorem~4]{GMW} with base field of size two. The unit images
of each upper set give $r_i$ classes modulo translation, since
the multipliers are precisely the powers of two \cite[Theorem~5]{GMW}. Thus at least $P_s$ classes of rows
modulo translation have the same constant off-zero sign
autocorrelation $-1$. Any two give a Legendre pair. On these
ordered choices common units act through $K_s$, and reversals
and exchange cost at most a further factor four since simultaneous
reversal is a common unit. This gives at least
$P_s^2/(4r_s)=N_s^{3-o(1)}$ classes. The family above lets
us ask the same recovery questions when both autocorrelations
vary with the lag.

\subsection{One oriented array}

Sample a family class uniformly, take one of its outputs and let
$Z_s$ count family classes realizing its Gram array by an output.
A different output of that class moves the array by $H_s$ and
preserves this number. The qualification about outputs fixes the
relative orientation of the seed. In fact, among all centered
representatives of family classes only outputs can realize this
array, as the seed calculation in \S\ref{sec:sets} shows.
We allow both seed orientations in
that section by comparing the whole Gram sets.

\begin{theorem}\label{thm:distribution}
For $s\ge1$ the unique median of $Z_s$ is $2^s$ and the maximum
is $2P_{s-1}$. For fixed $\ell$ this maximum is
$N_s^{1/(\ell-1)-o(1)}$. As $s\to\infty$, uniformly for real
$\alpha>0$,
\[
 \E Z_s^\alpha\sim 2^\alpha\prod_{i=1}^{s-1}
 \left(r_i^{\alpha-1}+2^\alpha(1-2/r_i)+1/r_i\right).
\]
In particular $\E Z_s\sim 2\cdot3^{s-1}\prod_{i\ge1}(1-1/r_i)$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:product} counts outputs with one given array,
one level at a time. The remaining issue is how many of these
outputs belong to the same class.

\proofstep{Count the common representatives}
Choose all labels independently and uniformly. This samples
classes uniformly by Proposition~\ref{prop:family}.
Write $j_i$ for the label of $-1$ and $\rho_i=y_i/x_i$.
The ratios are independent and uniform, and $j_i\ne1$ already at
level zero. By successive applications of the product test the
number of outputs with exactly the given array is
$C_s=\prod_{i=1}^s c_i$, where
\begin{equation}\label{eq:choices}
 c_i=\begin{cases}
       r_i & \rho_i=1,\\
       1 & \rho_i=j_i,\\
       2 & \text{otherwise}.
     \end{cases}
\end{equation}
In the last case the two choices are $(x_i,y_i)$ and
$(j_i y_i,j_i x_i)$. Let $T_s\le H_s$ stabilize the given array.
By freeness each class realizing this array has exactly $|T_s|$
outputs giving it. Consequently
\[
                       Z_s=C_s/|T_s|.
\]
A common multiplier at a nondiagonal layer can take one choice
to the other only if it equals both $j_i\rho_i$ and $j_i/\rho_i$.
In particular $T_s$ is trivial if $\rho_s$ has order greater than
two.

\proofstep{The maximum uses the last nondiagonal layer}
If $b$ is the highest layer with $\rho_b\ne1$, then $T_s$ contains
the kernel of reduction to $H_b$, of order $r_s/r_b$. Hence
\[
              Z_s\le 2P_{b-1}(P_s/P_b)(r_b/r_s)=2P_{s-1}.
\]
If every layer is diagonal, $C_s=P_s$ and $T_s=H_s$, giving
equality. At a diagonal top layer $T_s$ is the full inverse image
of $T_{s-1}$, so $Z_s=r_{s-1}Z_{s-1}$ with $Z_0=1$.

\proofstep{Most choices give two alternatives at each layer}
Put $D_i=|K_i[2]|$, counting elements of order dividing two.
If a square is a power of two, its exponent is even by reduction
modulo three. Dividing by a power of two therefore gives a square
root of one. There are two such representatives per label since
$\langle2\rangle$ has even order. Hence
$D_i=2^{\omega(N_i)-1}$ by the Chinese remainder theorem.
We claim
\[
  r_i/r_{i-1}\ge8,\qquad D_i/r_i\le1/4\qquad(i\ge1),
\]
with the first ratio tending to infinity and the second to zero.
Put $M=N_i/N_{i-1}$. Supermultiplicativity of $\varphi$ gives
$r_i/r_{i-1}\ge\varphi(M)/\ell_i\ge\sqrt M/\ell_i$, since
$M$ is odd. For $\ell_i\ge4$ use $\sqrt M>4^{\ell_i-1}\ge8\ell_i$.
For smaller degrees the same lower bound of eight follows from
$q\ge256$ after the first step, while initially
$\varphi(17)=16$ and $\varphi(273)=144$. Along any chain,
$\sqrt M/\ell_i>q^{(\ell_i-1)/2}/\ell_i\ge\sqrt q/2\to\infty$,
since this middle expression increases in $\ell_i$ for $q\ge16$.
Since $15\mid N_i$ and $(p-1)/2\ge\sqrt p$ at primes $p\ge7$,
\[
 \frac{\varphi(N_i)}{2^{\omega(N_i)}}\ge2\sqrt{N_i/15},\qquad
 \frac{D_i}{r_i}\le\frac{e_i}4\sqrt{15/N_i}.
\]
This suffices for $e_i\ge12$. At $e_i=8$ we have $D_i/r_i=4/16$.

The event that the top ratio has order
greater than two and all earlier $c_i$ equal two has probability
at least
\[
           \frac34\left(1-\sum_{i\ge1}\frac2{r_i}\right)
                         \ge\frac34\cdot\frac67>\frac12 .
\]
On this event $Z_s=2^s$.

\proofstep{The top layer controls the moment error}
Write $a_i=\E c_i^\alpha$, the factor in the statement, and
$L_s=\E Z_s^\alpha/(2^\alpha\prod_{1\le i<s}a_i)$.
A top ratio of order greater than two gives $Z_s=2C_{s-1}$.
Any nondiagonal top gives at most this value, and a diagonal top
occurs with probability $1/r_s$. Hence $L_1\le1$ and for $s\ge2$,
\[
 1-D_s/r_s\le L_s\le
 1+\frac{r_{s-1}^\alpha}{r_s a_{s-1}}L_{s-1}
 \le 1+\frac{r_{s-1}}{r_s}L_{s-1}.
\]
The last inequality uses just the diagonal term of $a_{s-1}$.
It follows that $L_s\le8/7$ and both bounds tend to one
independently of $\alpha$. Substitution of $\alpha=1$ gives
the mean, with a positive limiting product since $\sum 1/r_i$
converges.
\end{proof}

For a quadratic first step, at length 255, there are 256 outputs, 32 classes
and 129 arrays. There is one diagonal array, 16 with $\rho_1=j_1$
and $16\cdot14/2=112$ others. Of the latter, a nonidentity
stabilizer occurs when $j_1\rho_1$ is the unique involution of
$H_1$. This affects eight arrays, since $K_1[2]$ has four members
split equally by $j_1$ between the two cosets of $H_1$.
Thus 24 arrays meet one class and 105 meet two. A uniform array
meets two with probability $105/129$. A uniform class gives
$Z_1=2$ with probability $14/16$, since exactly two ratios give
one class. The~supplement forms all 256 pairs and checks both
the array counts and the count of 28 classes with $Z_1=2$.

\section{The whole Gram set can still leave many classes}\label{sec:sets}

Reversing one row can change the answer to the recovery question.
For example, when the two labels at every step agree, a single
array is shared by $2P_{s-1}$ classes. Reversing the second row
makes the two labels opposite at every step. The resulting array
determines the reversed output within that orientation, by
\eqref{eq:choices}. We now give the observer the entire Gram set,
so there is no choice of orientation in the question.

Write $W_s$ for the number of family classes with the same Gram
set as a uniformly sampled family class, including the sampled
class itself. Set $h_i=|H_i|=r_i/2$ and $b_i=\prod_{a=1}^i h_a$,
so $h_0=b_0=1$.

\begin{theorem}\label{thm:setlaw}
For $s\ge1$ the maximum of $W_s$ is $h_{s-1}$. For fixed relative
degree $\ell$, put $\kappa=\ell^2/(\ell-1)$. Then
\[
  \max W_s=N_s^{1/\ell-o(1)},\qquad
  \Pr(W_s>1)=N_s^{-1-1/\ell+o(1)} .
\]
For fixed $\alpha>0$ the moments satisfy
\[
 \E W_s^\alpha=
 \begin{cases}
  1+o(1) & \alpha<\kappa,\\
  \ell^{s^2/2+O_\ell(s)} & \alpha=\kappa,\\
  N_s^{\alpha/\ell-\ell/(\ell-1)+o(1)} & \alpha>\kappa .
 \end{cases}
\]
More precisely, for each fixed $\alpha\ge2$ there is a
constant $c_{\ell,\alpha}>0$ such that
\[
       \E\bigl(W_s^\alpha\one_{\{W_s>2\}}\bigr)
         \sim c_{\ell,\alpha} h_{s-1}^\alpha/(2b_s).
\]
\end{theorem}

The proof separates two issues. First, if each orientation can be
matched, how much freedom is there in matching the second after
we fix the first? Second, how often does this freedom survive
several successive trace steps? The latter question accounts for
the threshold, which is four at degree two and $9/2$ at degree three.

\begin{proof}
Write $g_+$ for the Gram array of an output and $g_-$ for that
of the same output with its second row reversed.

\proofstep{The seed distinguishes the two orbits}
Among centered orientations of the seed, an ordered Gram array
determines the orientation. Apply common units and exchange
to bring one of the two candidates to $(A_0,B_0)$ or
$(A_0,B_0^*)$. The overlaps at lag five differ between the rows,
and every unit fixes this lag up to sign. This excludes exchange.
Among unit lags the first overlap takes the value five only at
$\pm1$. We need only distinguish independent reversals. For
$(A_0,B_0)$, $(A_0,B_0^*)$, $(A_0^*,B_0)$ and $(A_0^*,B_0^*)$
the cross entries at zero and two are respectively
\[
                 (4,4),\qquad(5,5),\qquad(5,3),\qquad(4,5).
\]
Equality of two oriented Gram arrays descends to the seed.
Cancel $L$ on the diagonals in \eqref{eq:kernel} and use
Theorem~\ref{thm:product} on the cross entry at each level.
Every orientation of an output is still a trace product with
the corresponding seed orientation. Thus the two common-unit
and exchange orbits generated by $g_+$ and $g_-$ are disjoint.
Within them the arrays over the two specified seed orientations
form exactly the respective $H_s$-orbits. In particular a centered
representative of a family class realizing $g_+$ descends to
$(A_0,B_0)$. Both its
multipliers must reduce to one modulo~15. Since they differ at
most by sign, they agree, so this representative is itself an
output by Proposition~\ref{prop:family}.

\proofstep{Match the two orientations separately}
For a second family class with the same Gram set, choose an output with
the first array exactly $g_+$. The second must be $u g_-$ for some
$u\in H_s$. Conversely, the two matches generate the same set.
Write $u_i$ for reduction to $H_i$, suppressing the choice of
representative equal to one modulo 15.

At layer $i$ put $p=p_i=(x_i,y_i)$, $p^\tau=(y_i,x_i)$ and
$\rho=\rho_i$. The possible labels $p'$ for the second output
are the intersection of two lists from Theorem~\ref{thm:product}.
For $\rho=1$ the first list is all diagonal pairs, and the
second forces $p'=u_i p$. For $\rho=j_i$ the first forces
$p'=p$ and the second permits all pairs of ratio $j_i$.
Otherwise the intersection is
\begin{equation}\label{eq:intersection}
         \{p,j_i p^\tau\}\ \cap\ u_i\{p,p^\tau\}.
\end{equation}
In the second list the reversal on the second row has been
undone after the comparison. The match $j_i p^\tau=u_i p^\tau$
is impossible since $j_i\notin H_i$. Apart from $u_i=1$,
a match requires $\rho^2=1$ and either $u_i=\rho$ with $p'=p$
or $u_i=j_i\rho$ with $p'=u_i p$.

Write $\rho_i=j_i^{z_i}a_i$ with $a_i\in H_i$ and $z_i\in\{0,1\}$.
The $a_i$ are independent uniform elements and the $z_i$ are
independent fair bits independent of them. The rule just proved
has a useful summary. The allowed $u_i$ form a subgroup $L_i$
and $p'_i=u_i^{\eta_i}p_i$, where
\[
\begin{array}{c|cc}
 & L_i & \eta_i\\ \hline
 a_i=1 & H_i & 1-z_i\\
 \ord(a_i)=2 & \{1,a_i\} & z_i\\
 \ord(a_i)>2 & \{1\} & z_i .
\end{array}
\]
In the last line either bit works since $u_i=1$. In particular
the $\eta_i$ remain independent fair bits independent of the
subgroups.

\proofstep{Pass to classes}
Let $\pi_i$ denote reduction to $H_i$ from any higher level and set
\[
        M_0=H_0=\{1\},\qquad
        M_i=L_i\cap\pi_{i-1}^{-1}(M_{i-1}).
\]
The allowed multipliers are exactly $M_s$. Let $J$ be the highest
index below $s$ with $\eta_J\ne\eta_s$, or zero if none exists.
Then
\begin{equation}\label{eq:projection}
                         W_s=|\pi_J M_s| .
\end{equation}
Indeed multiply all the labels of the second output by
$u^{-\eta_s}$, using the appropriate reductions. This fixes
the top pair, so the normalized output represents its class
uniquely by freeness. All layers with the top bit now agree with
the first output. The rest have multipliers $u_i$ or $u_i^{-1}$
with the same exponent throughout. By nesting, these distinguish
exactly the reductions to $H_J$.

It follows that $W_s\le h_{s-1}$. Taking $\rho_s=j_s$ and every
earlier ratio one gives equality. For $s\ge2$ a nontrivial fibre
requires $u_{s-1}\ne1$ for some allowed multiplier, so the last
two ratios must both have order dividing two. Conversely, the
last two ratios $\rho_s=j_s$ and $\rho_{s-1}=1$ suffice, whatever
the earlier choices. A nonidentity element of the kernel of
$H_{s-1}\to H_{s-2}$ lifts to an allowed multiplier.
Consequently
\[
 \frac1{r_s r_{s-1}}\le\Pr(W_s>1)
                    \le\frac{D_sD_{s-1}}{r_s r_{s-1}} .
\]
Since $\omega(n)!\le n$ we have $\omega(n)=o(\log n)$.
For fixed degree use $N_s+1=(N_{s-1}+1)^\ell$ for both exponents.

\proofstep{Count the layers needed for a large fibre}
By the estimate for $\varphi$ in Proposition~\ref{prop:family},
for fixed $\ell$ we have
\begin{equation}\label{eq:orders}
 \begin{split}
  \log_2 h_i&=e_i-i\log_2\ell+O_\ell(1),\\
  \log_2 b_i&=\frac{\ell}{\ell-1}e_i
               -\tfrac12 i^2\log_2\ell+O_\ell(i).
 \end{split}
\end{equation}
In particular $\sum b_i/h_i^2$ converges even when $\ell=2$.

Fix $\alpha\ge2$ and put
$V_i=b_i\,\E|M_i|^\alpha/h_i^\alpha$, with $V_0=1$.
When $a_i=1$, the group $M_i$ is the full inverse image of
$M_{i-1}$, multiplying its order by $h_i/h_{i-1}$. The contribution
of this event to $V_i$ is exactly $V_{i-1}$. In all other cases
$|M_i|\le2$, so $0\le V_i-V_{i-1}\le2^\alpha b_i/h_i^\alpha$.
For fixed $\ell$, \eqref{eq:orders} thus gives a finite limit
$c_{\ell,\alpha}\ge1$ for $V_i$.

Given $J=j\ge1$, we have $W_s>2$ precisely when
$a_j=\cdots=a_s=1$. A restriction at any of those layers bounds
the projection in \eqref{eq:projection} by two. Without one,
$W_s=(h_j/h_{j-1})|M_{j-1}|\ge8$.
Since $\Pr(J=j)=2^{j-s}$ and $J$ is independent of the $L_i$,
conditioning gives the following identity. Like the monotonicity
of $V_i$, it holds for every chain of relative degrees.
\begin{equation}\label{eq:tail}
 \E\bigl(W_s^\alpha\one_{\{W_s>2\}}\bigr)
     = \frac1{b_s}\sum_{j=1}^{s-1}2^{j-s}h_j^\alpha V_{j-1}.
\end{equation}
The last summand dominates since $h_{s-1}/h_{s-2}\to\infty$,
$V_i$ is nondecreasing and the weights sum to less than one.
The contribution of sizes one and two tends to one. For fixed
$\ell$, \eqref{eq:orders} gives
\[
 \log_2\frac{h_{s-1}^\alpha}{b_s}
 =\left(\frac{\alpha}{\ell}-\frac{\ell}{\ell-1}\right)e_s
       +\tfrac12s^2\log_2\ell+O_{\ell,\alpha}(s).
\]
The quadratic term decides the boundary case. Comparison with
the second moment covers $0<\alpha<2$.
\end{proof}

\subsection{The first two quadratic steps}

At 255, $W_1=1$. At the next level $h_1=8$, $h_2=1\,024$.
The subgroups of elements of order dividing two in $H_1,H_2$
have orders two and four, respectively. Reduction between them
is onto by lifting square roots of one at the coprime new factor.
When $\eta_1\ne\eta_2$, $W_2>1$ precisely if $a_1$ is one of
those two elements and $a_2$ is either one or one of the two lifts
of the nonidentity element of $H_1[2]$ in $H_2[2]$.
Only $a_1=a_2=1$ with $\eta_1\ne\eta_2$ gives eight. Thus
\[
 \Pr(W_2>1)=\frac12\frac28\frac3{1\,024}=\frac3{8\,192},\qquad
 \Pr(W_2=8)=\frac12\frac18\frac1{1\,024}=\frac1{16\,384}.
\]
All other nonsingleton fibres have size two. Among the $1\,048\,576$
family classes, 320 lie in fibres of size two and 64 in fibres of
size eight. This gives $160+8=168$ shared Gram sets. To interpret
this example at length $65\,535$, we still have to exclude a class
from outside the family giving one of these sets, or even one of
the sets we counted just once.

\section{Why a matching pair must descend}\label{sec:ambient}

We have counted coincidences between two lists of trace labels.
An arbitrary pair with the same Gram set comes with no such
list. We recover one, working down one field extension at a
time. The key step applies to other seeds as well.

\begin{theorem}[Relative trace descent]\label{thm:descent}
In \eqref{eq:step} take $k,\ell\ge2$. Write $q=2^k$, $m=q-1$,
$N=q^\ell-1$ and $M=N/m$. Let $(A,B)$
be a centered Legendre pair on $C_m$ whose two positive
indicators are nonzero at every character. Put
\[
                   P=R_x A,\qquad Q=R_y B .
\]
Every pair class on $C_N$ with the same Gram set as $(P,Q)$
has a centered representative $(R_{x'} A',R_{y'} B')$ where
$(A',B')$ is a centered Legendre pair on $C_m$ with the same
Gram set as $(A,B)$.

The lifts of the fixed seed $(A,B)$, as $x,y$ vary, form a union
of whole Gram set fibres if and only if the Gram set of $(A,B)$
determines its class.
\end{theorem}

Even in this case different choices of labels can yield
inequivalent pairs with the same set.

\begin{theorem}\label{thm:ambient}
For every chain of relative degrees and every level $s\ge1$,
each pair class sharing a Gram set with a family class belongs
to the family. Thus
Theorem~\ref{thm:setlaw} gives the fibre sizes with all pair classes
at $N_s$ allowed as competitors. The sampled class is still uniform
in the family.
\end{theorem}

Theorem~\ref{thm:ambient} follows after the seed test
(Proposition~\ref{prop:seed-test}). Descent uses the next lemma,
proved in \S\ref{sec:four}. As in Lemma~\ref{lem:valuation},
$w$ counts the ones in the least nonnegative residue.

\begin{lemma}\label{lem:four}
Let $e=k\ell$ with $k,\ell\ge2$, $N=2^e-1$ and $m=2^k-1$.
For $d\mid N$ put $G_d=U_d/\langle-1,2\rangle$.
For $u,v\in G_N$ and $a\in C_N$ set
\begin{equation}\label{eq:four}
 H_{u,v}(a)=w(a)+w(ua)+w(va)+w(uva)\pmod2 .
\end{equation}
This depends only on $a\bmod m$ exactly when $u=1$, $v=1$,
or $u=v$ and $u^2=1$. In those cases it vanishes identically.
\end{lemma}

The last step of descent uses only the positions occupied by a kernel.

\begin{lemma}\label{lem:extraction}
Let $H$ be a subgroup of a cyclic group $G$ of odd order.
Let $C,T$ be indicators on $G$, with $T$ nonempty and meeting
each coset of $H$ at most once. If $C^2=T^2 Z$ with
$Z\in\Q[H]$, then $C=TA$ and $Z=A^2$ for an indicator $A$
on $H$. All products are convolutions.
\end{lemma}

\begin{proof}
In characteristic two squaring acts by doubling positions.
Thus multiplication by $T^2$ on words supported on $H$ is
injective modulo two. Indeed doubling permutes the cosets and
the product puts a disjoint copy of the word at each doubled
point of $T$. The map is also injective over $\Q$. Otherwise
we could clear denominators of a nonzero word in the kernel,
divide out all common factors of two and contradict injectivity
modulo two.

Choose the least positive $d$ with $W=dZ$ integral. If $d$
were even, $T^2 W=dC^2$ would make every entry of $W$ even,
contrary to minimality. Reduce this identity modulo two and
undo doubling. This gives $C=TA$ modulo two with $A$ the
indicator obtained from $W\bmod2$ by undoing doubling on $H$.
Both $C$ and $TA$ are binary by the coset hypothesis, so
equality holds over $\Z$. Now $T^2(Z-A^2)=0$ gives $Z=A^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
\proofstep{Use both orientations}
Choose a centered representative $(C,D)$ matching the first array,
so that
\[
                    CC^*=PP^*,\quad DD^*=QQ^*,\quad CD^*=PQ^*.
\]
By Lemma~\ref{lem:orientations}, $CD=S_u(PQ)$ for a unit
$u$ preserving or exchanging the diagonals. All four words
are invertible in $\Q[C_N]$ by the hypothesis,
\eqref{eq:kernel} and the diagonal match. In particular
$C/P=D/Q$ by the first cross match and $DD^*=QQ^*$.
Dividing \eqref{eq:squares} gives
\begin{equation}\label{eq:phase}
              \frac{S_u(PQ)}{PQ}=(C/P)^2=(D/Q)^2 .
\end{equation}

\proofstep{Recover the kernel labels}
At $\zeta^{-a}$ the valuation above two of the left side is even
since two is unramified at odd conductor. The lower words contribute
only through $a\bmod m$. As in the proof of Theorem~\ref{thm:product},
the same is true of the correction for replacing the relative
trace by the absolute trace. Thus Lemma~\ref{lem:valuation} shows
that
\[
          g(a)=w(uxa)+w(uya)-w(xa)-w(ya)\pmod2
\]
depends only on $a\bmod m$, since the constants cancel even at zero.
Writing $\rho=y/x$ gives $g(a)=H_{u,\rho}(xa)$.
As $x$ is a unit, Lemma~\ref{lem:four} applies.

Write $j$ for the image of $-1$ in $K(N)$, $u$ also for its
label, and $p=(x,y)$. The proof of the lemma shows that $j$ is
not a square in $K(N)$. Unless $\rho$ or $u$ belongs to $\{1,j\}$,
their images modulo $\langle j\rangle$ are the same involution.
Thus $\rho^2=1$ in $K(N)$ and $u=\rho$ or $j\rho$ in this case.
Use the first applicable line to
choose $p'=(x',y')$.
\[
\begin{array}{c|cc}
              &\text{condition}&p'\\ \hline
 \rho\in\{1,j\} & \rho=1 & up\\
                 & \rho=j & p\\
 u\in\{1,j\}     & u=1 & p\\
                 & u=j & (-y,-x)\\
 \text{otherwise}& u=\rho & p\\
                 & u=j\rho & up
\end{array}
\]

Put $T=R_{x'}$ and $V=R_{y'}$. Each line of the table gives
\[
          TT^*=VV^*=L,\qquad TV^*=R_x R_y^*,\qquad
          TV=S_u(R_x R_y).
\]
Indeed for equal labels the starred product is $L$, and for
opposite labels the plain product is $L$. Reversing and swapping
preserves the starred product and reverses the plain one. In
the last two lines multiplication by $\rho$ swaps the labels.

\proofstep{Recover the rows}
Here $u$ is again the original matching unit. The kernel identities
give $T/R_x=V/R_y$. Removing their common square from
\eqref{eq:phase} gives
\[
             C^2=T^2 Z,\qquad
             Z=A^2\frac{S_{u\bmod m}(AB)}{AB}\in\Q[C_m].
\]
The relative trace kernel $T$ meets each coset of $C_m$ at
most once. Lemma~\ref{lem:extraction} gives $C=T A'$ with $A'$
binary on $C_m$. Likewise $D=V B'$.

Both lower rows have weight $q/2$ since the kernels have size
$q^{\ell-1}$. Their position sums vanish in $C_m$ since the kernels
are fixed by doubling and $q^{\ell-1}$ is a unit modulo $m$.
Cancel $L$ in the two diagonal matches and $TV^*,TV$ in the two
cross matches. This gives the original diagonals below, hence
\eqref{eq:norm}, and matches $A'B'^*=AB^*$ and
$A'B'=S_{u\bmod m}(AB)$. The same unit preserves or exchanges
the lower diagonals. Lemma~\ref{lem:orientations} gives equality
of the lower sets.

\proofstep{When whole fibres occur}
Every lower equivalence lifts. Centering removes translations,
a common unit lifts as in Proposition~\ref{prop:family},
reversing one row negates its label and exchange swaps the labels.
Here $m$ and $M$ need not be coprime. Conversely,
each lift determines its lower class. As in Proposition~\ref{prop:family},
divide the position sum in an occupied coset by $q/2$ modulo $N$
to recover the kernel point. Subtract it to recover the lower row.
This commutes with units, reversals and exchange.

Thus uniqueness below suffices. For necessity, suppose a second
seed class gives the same set. Align $(A',B')$ to match $AB^*$
and let $u$ lift the unit of Lemma~\ref{lem:orientations}
giving $A'B'=S_{u\bmod m}(AB)$. Compare
\[
                 (R_xA,R_xB),\qquad (R_{ux}A',R_{ux}B').
\]
The first cross terms both equal $L\,AB^*$. The second are
$R_x^2 AB$ and its image under $S_u$. Since every unit fixes $L$,
the upper diagonals are preserved or exchanged as below. In the
latter case the actual exchange uses $-u$. Thus the two upper
sets agree, yet the second class cannot arise from the first
seed.
\end{proof}

The nonvanishing assumption in Theorem~\ref{thm:descent}
has a geometric interpretation. Kilpatrick and Bulutoglu
\cite[Conjecture~3.25]{KB} conjecture, in particular, that the
cyclic shifts of each row of a Legendre pair of length $m$
have affine dimension $m-1$. This is equivalent to nonvanishing. Indeed the shifts of a
row span a space of dimension equal to the number of its nonzero
Fourier coefficients. Their common nonzero sum lowers the affine
dimension by one. Passing from signs to positive indicators
preserves this dimension. Theorem~1.4 of the same preprint
includes 15, 31 and 63. We give an argument that also applies
to lengths with more prime factors.

\begin{proposition}\label{prop:cofactor}
Let $n=pc$ be odd with $p$ prime, $p\nmid c$ and $p^2>h=(n+1)/2$.
Suppose that $c$ is a prime power, or that some prime $r$
occurs to odd exponent in $h$ and $r^j\equiv-1\pmod c$
for some $j\ge1$. Both rows of every Legendre pair at $n$
then have nonzero Fourier coefficients at every character.
For each fixed odd $c>1$ this conclusion holds for a set of
primes $p$ of relative density one.
\end{proposition}

\begin{proof}
Suppose the positive indicator $A$ vanishes at a primitive
$d$th root $\zeta_d$. Since $A(1)=h$ is coprime to $n$,
$d$ is neither one nor a prime power. Indeed $\Phi_{l^b}(1)=l$
for a prime $l$, where $\Phi$ denotes the cyclotomic polynomial.

If $d\mid c$, the other indicator has
$B(\zeta_d)\overline{B(\zeta_d)}=h$ by \eqref{eq:norm}.
This contradicts Turyn's norm obstruction
\cite[Lemma~3]{Turyn65}. In fact $r$ is unramified at conductor
$d$ and conjugation is a power of Frobenius at $r$. Thus both
factors have the same valuation at a prime above $r$.

It remains to treat order $d=pb$ with $b>1$ dividing $c$.
Now $\Phi_{pb}$ divides $A$, and modulo $p$ we have
\[
 \Phi_{pb}(X)=\frac{\Phi_b(X^p)}{\Phi_b(X)}
              \equiv\Phi_b(X)^{p-1}.
\]
Hence $A(\zeta_b)/p$ is an algebraic integer. All its conjugates
have modulus at most $\sqrt h/p<1$ by \eqref{eq:norm}.
Its norm forces it to vanish, a case already excluded.

Finally fix $c$ and take a finite set of odd primes
$r\equiv-1\pmod c$. For each such $r$, exactly $r-1$ unit
classes of $p$ modulo $r^2$ give $r\mid pc+1$ but
$r^2\nmid pc+1$. By the Chinese remainder theorem and the prime
number theorem in fixed progressions, the relative upper density
of exceptions among primes $p$ is at most
$\prod_r(1-1/r)$. This tends to zero as the set increases,
since the reciprocals of the primes in this progression have
divergent sum. This argument does not assert existence of a pair
at any prescribed length.
\end{proof}

For a trace seed take $p=2^a-1$ prime, $a\ge2$, and $c=2^a+1$.
Then $p^2>h=2^{2a-1}$ and we can take $r=2$ and $j=a$.
Thus nonvanishing at $2^{2a}-1$ holds without a condition on
the factorization of $2^a+1$. For example, the assertion at
$1\,023=3\cdot11\cdot31$ applies to every pair, including
pairs with no prescribed trace representation.

\begin{proposition}[A seed test]\label{prop:seed-test}
Let $(A,B)$ be a centered Legendre pair at $m=2^k-1$, $k\ge2$,
with both indicators nonzero at every character. Suppose the overlaps
$P=AA^*$ and $Q=BB^*$ vary away from zero, and the only units
preserving $\{P,Q\}$ are $1,-1$. Then the Gram set determines
the pair class.
\end{proposition}

\begin{proof}
Align a centered competitor $(C,D)$ with $(A,B)$ by the
two matches leading to \eqref{eq:phase}. The first gives
$CB=AD$ and the second gives $CD=S_u(AB)$ for $u=\pm1$.
Suppose $u=-1$. Then the integral word $Z=CB=AD$ and the
mass $h=2^{k-1}$ satisfy
\[
                 Z^2=PQ,\qquad P+Q=h(1+J_m).
\]
Variation off zero rules out $m=3$, so $k\ge3$.
Whenever $4\mid h$, eliminating $Q$ gives
\[
                       Z^2\equiv-P^2\pmod4.
\]
Since squaring modulo two permutes the indices by doubling,
$Z\equiv P\bmod2$ and hence $Z^2\equiv\nobreak P^2\bmod4$.
Comparing the two congruences modulo four shows that $P^2$
vanishes modulo two, so $P,Q,Z$ are even. Halve all three words and $h$, preserving
the displayed identities. Repeating down to $h=2$ shows that
the original overlaps are divisible by half the original mass.
At a nonzero lag both are positive since two sets of the original
size must intersect. Since the two overlaps sum to the original
mass, each is half that mass at every nonzero lag, a contradiction.

Hence $u=1$ and $C^2=A^2$, $D^2=B^2$. Reduction modulo two
and inverse doubling recover the original binary rows.
\end{proof}

For example, at $15,31,63$ the test applies respectively to $5$ of
$8$, $193$ of $201$ and $80\,459$ of $80\,496$ listed classes.
For these counts take the nonconstant profiles with
$H=\{\pm1\}$ and $T$ empty in \S\ref{sec:fibres}, counting
each class once. Nonvanishing at 15 and 63 follows from
Proposition~\ref{prop:cofactor} with $a=2,3$ in the example
above, and at 31 from the prime power argument in its proof.
For each seed passing the test, uniqueness holds against all
competitors without a completeness assumption. By
Theorem~\ref{thm:descent} their lifts fill whole Gram set fibres.
For quadratic steps these are at $255$, $1\,023$ or $4\,095$.

\begin{proof}[Proof of Theorem~\ref{thm:ambient}]
At length 15 the two overlaps of \eqref{eq:seed} at lag five
differ, ruling out exchange since every unit preserves this lag
up to sign. Among unit lags the first overlap is five only at
$\pm1$. Proposition~\ref{prop:seed-test} therefore applies.
Since nonvanishing persists by \eqref{eq:kernel}, we can apply the
first assertion of Theorem~\ref{thm:descent} repeatedly.
Every competitor descends to the seed class. At each step back
up, lifting the lower equivalence as in the proof of that theorem
allows us to use the chosen output below and to absorb the
equivalence into the upper labels. This puts the competitor in
the family. Only at the seed do we need uniqueness.
\end{proof}

\subsection{Changing the order of two steps}

Even within the same profile, rarity and size of ambiguity
can move in opposite directions. We give two sampling rules
that differ only in the order of the last two extensions.

\begin{corollary}\label{cor:exchange-steps}
After $s$ quadratic steps let $k=4\cdot2^s$. Fix $a\ge3$ and
put $E=2ak$, $N=2^E-1$. Using compatible field generators,
append steps of degrees $a,2$ or $2,a$. The outputs of the two families have
identical ordered autocorrelations. Their intersection is exactly the
family with one final step of degree $2a$.

Discard this intersection from each family. Both remaining
families are unions of whole Gram set fibres at $N$. In each
column sample a class uniformly from the indicated family and
let $W$ count all classes sharing its Gram set, including itself.
As $s\to\infty$,
\[
\begin{array}{c|cc}
 \text{final degrees} & a,2 & 2,a\\ \hline
 \text{classes} & N^{2+2/a-o(1)} & N^{1+4/a-o(1)}\\
 \Pr(W>1) & N^{-3/2+o(1)} & N^{-1-1/a+o(1)}\\
 \E W^4 & N^{1/2-1/a+o(1)} & 1+o(1).
\end{array}
\]
In either remaining family, draw five classes independently and
uniformly with replacement. Condition on all five Gram sets agreeing.
In the $a,2$ family the five classes are then pairwise distinct with
probability tending to one. In the $2,a$ family they are all equal
with probability tending to one.
\end{corollary}

\begin{proof}
Choose a primitive element at degree $E$ and use the induced
generators below. By \eqref{eq:kernel} the product of all the
norm factors for either chain telescopes to
$2^{E-4}(1+J_N)/(1+J_{15})$. Thus both ordered autocorrelations
agree across the constructions.

\proofstep{Recognize a redundant step}
For $b\mid E$ let $B_b$ denote the subgroup of order $2^b-1$
and $T_b(x)$ the absolute trace-one support in it with label $x$.
Here and below restrict upper labels to the indicated modulus.
If $T_b(x)/T_b(y)$ lies in the rational group algebra of a proper
subgroup of $B_b$, the labels agree. Indeed its valuations at two
give $w(xu)-w(yu)$ with period the subgroup order.
Lemmas~\ref{lem:valuation} and~\ref{lem:weights} give zero.
Taking $u=x^{-1}$ shows that $y/x$ is a power of two.

In a shared class, align an output of the second construction
with one of the first. Centering rules out translations. Common
units, reversal and exchange leave the form of a trace product
unchanged, with transformed labels and possibly a different
lower row. By trace transitivity either row of the first output
has an equality of the form
\[
 T_E(x)\frac{T_{ak}(v)}{T_{ak}(x)}\,C
   = T_E(y)\frac{T_{2k}(z)}{T_{2k}(y)}\,D ,
 \qquad C,D\in\Q[B_k]^\times .
\]
All factors are invertible by nonvanishing. The ratio of the
top factors lies on the subgroup generated by $B_{ak},B_{2k}$,
of order at most $(2^{ak}-1)(2^{2k}-1)<N$. Thus $x=y$ as labels.
Cancel them. The ratio at $ak$ now lies on
$B_{ak}\cap B_{2k}$ by support, a proper subgroup of $B_{ak}$
even when $a$ is even. So $v$ is the restriction of $x$.
This holds for both rows. The first output therefore comes from
the single final step by transitivity. Conversely that step
factors through either intermediate field using the inherited
labels. Theorem~\ref{thm:ambient} applies to all three families,
so deleting the intersection preserves whole fibres.

\proofstep{Measure what was removed}
Write $F_d$ for the family before deletion with intermediate
exponent $dk$, $d=a$ or $2$, and $F_*$ for the intersection.
Set $H(v)=\varphi(2^v-1)/(2v)$ and $h=H(dk)$. For the common
prefix keep $P_s,b_s,V_s$ as above. Proposition~\ref{prop:family}
gives
\[
             |F_*|=4H(E)P_s^2,\qquad |F_d|=4h^2 |F_*|.
\]
Now $\log_2 H(v)=v+O_a(s)$ at these exponents, and
$\log_2 b_s,\log_2 P_s$ both equal $2k+O(s^2)$.
The last-two-ratio bounds in the proof of Theorem~\ref{thm:setlaw}
give ambiguity probability $N^{-1-d/(2a)+o(1)}$ on $F_d$
and $N^{-1-1/(2a)+o(1)}$ on $F_*$. Hence the fraction of
ambiguous classes removed from $F_d$ is $N^{-(d+1)/(2a)+o(1)}$.

For either family let $T$ denote the mean of $W^4\one_{\{W>2\}}$.
Splitting off the final summand in \eqref{eq:tail} gives exactly
\[
          2hT_d=h^4V_s/(b_sH(E))+T_* .
\]
The earlier summands have half their previous weights and the
extra factor $h$ in the denominator. By the same formula
$T_*=O(h_s^4/(b_sH(E)))$, whereas $V_s\to c_{2,4}\ge1$.
Thus $\log_2 T_d=(3d-\nobreak2-\nobreak2a)k+O_a(s^2)$.
The removed fraction of total tail mass is
$T_*/(4h^2 T_d)\le1/(2h)$. Renormalizing leaves the estimates
unchanged. Sizes one and two contribute $1+o(1)$.

For the last assertion, fix the first class. There are $W^4$ ways
to complete the five draws with the same Gram set. Exactly one
completion repeats that class throughout. Thus the conditional
probability that all five classes agree is $1/\E W^4$, which tends
to one in the $2,a$ family. A specified pair of draws agrees in
$W^3$ completions. In the $a,2$ family the conditional probability
of any repetition is therefore at most
\[
        10\,\frac{\E W^3}{\E W^4}
        \le 10(\E W^4)^{-1/4}\longrightarrow0 .
\]
\end{proof}

\subsection{Why the four parities cannot cancel}\label{sec:four}

The functions here come from the cyclic binary word of length
$2^e-1$ defined by weight parity, also studied as a defining set
for cyclic codes \cite[Section~III.A]{TangDing}. The connection
between trace sequences and binary weight also appears in
\cite[(6) and Lemma~5]{XZSZ}. For ordinary
multiples, Dartyge and Tenenbaum \cite[Theorem~2.3]{DT} give
parity witnesses on intervals whose required length depends on
the largest multiplier. In our problem we reduce each product
modulo the period before taking its weight. The multipliers may
grow with the period. For a fixed number of terms we get a positive
fraction of witnesses uniformly in the multipliers.

There is also a link with the parity equations of Altschüler,
Ruelle and Thiran \cite[(5.1)]{ART}. Write $[v]_d$ for the least
nonnegative residue. For $u=(N/d)a\ne0$ of additive order $d$,
rotation of the $e$ bits gives
\[
        \sum_{j=0}^{e-1}[2^j x a]_d=d\,w(xu).
\]
Indeed each one visits every bit position once before rescaling
by $d/N$. For $4\mid e$, split the $te$ terms from $t$ unit
multipliers into equal lists and negate the arguments of the
second. As no term vanishes, the difference of the new sums is
the old sum modulo $2d$. Thus an identically even sum of weights
would solve their parity equation for every divisor $d>1$, with
all multiplicities retained.

\begin{theorem}\label{thm:parity}
Let $r\ge4$ and $e\ge32r$ be integers, $N=2^e-1$ and $Q=2^{e-16r}$.
Take $1\le t\le r$ units $x_1,\ldots,x_t$ in distinct classes
modulo sign and doubling. For every $d\mid N$ with $1\le d\le Q$ and
every $P:C_N\to\F_2$ satisfying $P(u+d)=P(u)$, at least
$Q/(32r16^t)\ge2^{e-22r}$ nonzero residues $u$ satisfy
\[
                   \sum_{i=1}^t w(x_i u)\not\equiv P(u)\pmod2 .
\]
\end{theorem}

Taking $P$ constant gives the bound for each parity.
At odd $e$, negating a unit complements its parity function on
nonzero inputs. The assertion allows either representative.
For $e\ge128$ and $r=\lfloor e/32\rfloor$, representatives of any
$r$ distinct classes in $U_N/\langle-1,2\rangle$ thus give
linearly independent functions on the punctured group even modulo
restrictions of functions of any one fixed period $d$ as above.
The proof uses short arithmetic progressions left by taking
differences. To keep the recovery argument together we give it
in Appendix~\ref{sec:digits}.

\begin{proof}[Proof of Lemma~\ref{lem:four}]
Changing a representative by a sign complements two weights
away from zero, so $H_{u,v}$ is well defined even at odd $e$.
The image $j$ of $-1$ in $K(N)$ is not a square. Indeed,
if $4\mid e$, a congruence $z^2=-2^i$ modulo $N$ would force
$i$ odd on reduction modulo three and even on reduction modulo five. Otherwise the odd part $b$ of $e$ is at least
three. Some prime $P\equiv3\bmod4$ divides $2^b-1$, and
two has odd order there, so two is a square and $-1$ is not.
Thus a representative of an involution squares to a power
of two. This proves sufficiency by cancellation.

For $e\ge128$ use $r=4$ in Theorem~\ref{thm:parity}.
We have $m<2^{e-64}$. Cancel pairs of equal labels modulo sign
and doubling, absorbing a possible constant off zero into the
periodic function. No label can remain. Pairing $1$ with
$u,v$ or $uv$ gives the stated alternatives.

\proofstep{Find one prime that works for every subfield}
For each composite $4\le e<128$ put $E=\operatorname{lcm}(2,e)$.
The calculation below finds the largest prime $p\mid N$ with
$\ord_p(-2)=E$ and checks $p^2\nmid N$. If $\ell\ge3$,
then $p\nmid m$ since $\ord_p(2)\ge E/2>k$. Hence $m\mid N/p$.
If $\ell=2$ and $H=H_{u,v}$ has period $m$, summing the four
terms over each fibre modulo $m$, as in the proof of
Lemma~\ref{lem:weights}, gives $MH(a)=H(Ma)$ modulo two.
The right side vanishes because multiplying by $M=2^k+1$
repeats a block twice. As $M$ is odd, $H$ vanishes.
In either case $H$ must have period $N/p$.

For $p\mid d\mid N$ put $f_d(a)=w((N/d)[a]_d)\bmod2$.
Restricting to multiples of $N/d$ shows that
\begin{equation}\label{eq:project-parity}
          f_d(a)+f_d(ua)+f_d(va)+f_d(uva)
                   \quad\text{has period }d/p .
\end{equation}
The labels reduce to $G_d$. The arguments need not be units.

\proofstep{Reduce the orders}
For actual units put $U_x f(a)=f(xa)$ and $D_x=1+U_x$
over $\F_2$. The specified period of $D_uD_v w$ persists when
replacing $u,v$ independently by positive powers. Indeed
$D_{x^b}=D_x(1+U_x+\cdots+U_x^{b-1})$, and $U_x$ preserves
each space of periodic functions. Thus we may choose any
generator of each cyclic subgroup.

A counterexample now gives two elements of prime order,
distinct if both are involutions, or an element of order four
paired with its square. Indeed keep an odd prime factor of
either order if possible. For two powers of two keep distinct
involutions if available. If the involutions coincide, at least
one group contains an element of order four squaring to the
common involution. For distinct involutions we may also replace
$v$ by $uv$, since $D_uD_{uv}w=D_uD_v w$ by the square
observation above. Make this replacement in $G_N$ before
projecting.

\proofstep{Local coordinates}
Let $c=\gcd(N,3)$. At even $e$ choose the sign giving residue
one at three. The remaining rotations are powers of $-2$.
At odd $e$ we have $c=1$ and $(-2)^e=-1$, so the same
rotations suffice without fixing a sign. In either case
\[
        G_{cp}\simeq U_p/\langle-2\rangle
\]
is cyclic of order $(p-1)/E$.
Each element in the kernel of $G_N\to G_{cp}$ has a unique
representative one modulo $cp$, since $-2$ has order $E$
at $p$. The kernel is the product of cyclic groups $V_Q$
over the other maximal prime powers $Q$ dividing $N$.
Use $V_Q=U_Q$ except at $Q=3^b$, where we take the principal
units congruent to one modulo three. Omit trivial factors.
For $d=\operatorname{lcm}(cp,Q_1,\ldots,Q_j)$ the projection
retains the indicated kernel coordinates. Including three when
$e$ is even keeps the sign fixed in each projection.

Every involution in $G_N$ belongs to this kernel. Indeed its
representative $z$ has $z^2=(-2)^j$ modulo $N$, with $j$ even
by the nonsquare observation above. Dividing $z$ by
$(-2)^{j/2}$ gives a square root of one at $p$. Both roots lie
in $\langle-2\rangle$ there since $E$ is even. In particular an
element of order four has image of order at most two.

\proofstep{Cover all pairs}
If both images in $G_{cp}$ are nontrivial, both have odd prime
order. Test one generator for each such order, pairing all
distinct orders and each odd order with itself.

If both images are trivial, take the same cyclic tests on
each $V_Q$, now including pairs of order two and odd prime order.
An element of order four has order four on some coordinate.
Test a generator of order four against its square on that
coordinate, retaining also the full three-part of $N$.
There the coordinate is one since the principal units have
odd order.
Two prime orders, at least one odd, are detected this way
whenever both act on one coordinate. Otherwise use two
coordinates, one active for each element. For distinct kernel
involutions take a coordinate distinguishing them, then one
on which the element trivial there is active. After a possible
interchange and replacement by the product these are the two
coordinate involutions. Thus for each pair of factors we test
one prime-order generator on each axis in all combinations.

Suppose finally that just one image is nontrivial, of prime
order $s$. Choose a coordinate $V_Q$ on which the kernel
element acts nontrivially, with prime-order generator $v_Q$.
Fix the generator of the first image and a representative
$x\bmod p$ with $x^s=(-2)^j\bmod p$. For odd $s$ test
the coordinates $(x,z),(1,v_Q)$ at $(p,Q)$ for all
$z\in V_Q$ with
\[
                          z^s=(-2)^j\bmod Q.
\]
For $s=2$, the first element has order four and the second is
its square. Thus $v_Q=-1$ and we test all
$z^2=-(-2)^j\bmod Q$ when $V_Q$ has an involution.
In both cases $z^{Es}=1$ since $E$ is even. We need only traverse
the subgroup of order $\gcd(Es,|V_Q|)$.

\proofstep{Check the projected periods}
In each test the least $t\ge1$ giving different sums in
\eqref{eq:project-parity} at $a=t$ and $a=t+d/p$ is at most 22.
The program uses the least positive generator in each $V_Q$ and the image
of the least positive primitive root at $p$. For a cyclic group
of order $h$ with generator $g$ it takes $g^{h/s}$ for order $s$.
The program verifies each factorization by multiplication and
trial division, with order certificates for the large primes.
An element of order $P-1$ modulo $P$ proves primality since
a composite modulus has fewer than $P-1$ units. The factors
of $P-1$ are checked by trial division except for one large
factor at $e=121$, itself certified by the same test.
Table~\ref{tab:digits} accounts for all $86\,132$ tests.
This finite calculation is part of the proof.
\end{proof}

For example at $e=8$, $p=17$ and the only nontrivial kernel
factor is $U_5$. Lifting two modulo five and one modulo 51
gives 52. The powers $1,52,154,103$ have weights summing to 13
after multiplication by two modulo 255, but to 16 after
multiplication by $2+255/17=17$. This rules out the required
period in the only test at that degree.

\begin{table}[tbp]
\caption{Projected parity tests for the composite exponents below
128. The four counts refer to the quotient, a single kernel
factor, a mixed pair and two separate factors. The final column
is the largest first witness in each range.}\label{tab:digits}
\centering
\HouseTableSize
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$e$ & Degrees & Quotient & Single & Mixed & Separate & Max.\ $t$\\
\midrule
4--31 & 19 & 13 & 127 & 148 & 167 & 20 \\
32--63 & 25 & 75 & 492 & 5\,616 & 1\,302 & 22 \\
64--95 & 26 & 134 & 784 & 6\,205 & 2\,716 & 20 \\
96--127 & 25 & 157 & 1\,232 & 61\,518 & 5\,446 & 22 \\
\midrule
All & 95 & 379 & 2\,635 & 73\,487 & 9\,631 & 22 \\
\bottomrule
\end{tabular}

\end{table}

\section{Recovery from one list of triple counts}\label{sec:cubic}

Even two kinds of cross term left a large ambiguity. We return
to arbitrary odd lengths and change what is measured. Recall
$D(F)=F^2 S_{-2}F$ from \eqref{eq:cubic}. If $\xi$ is an
$n$th root of unity, then
\[
                     D(F)(\xi)=F(\xi)^2 F(\xi^{-2}).
\]
These are the diagonal entries of the bispectrum. Heikkilä
\cite[Sections~III.A and~IV, (18)--(19)]{Heikkila} takes an inverse transform
of this diagonal with padding. Here we keep the cyclic counts.
Casper and Orozco \cite[Theorem~3.1 and Remark~3.2]{CO} use a
product along a doubling orbit, with the power spectrum, to find
a power of a Fourier coefficient. Babanskyy
\cite[proof of Proposition~3.1]{Bab} uses the same triple of
frequencies to fix a sign at odd orders, starting from the fourth
deck of a binary set. We use just the diagonal for integer words.
There are two issues. The exponent obtained by iterating
around a character orbit can be large, and the translations
found at different orders may disagree.

\subsection{One character order at a time}

\begin{lemma}\label{lem:component-orbit}
Let $d>1$ be odd, $\xi$ a primitive $d$th root of unity and
$K=\Q(\xi)$. Let $\sigma$ be the $\Q$-automorphism of $K$ sending
$\xi$ to $\xi^{-2}$. Then for any $x,y\in K$,
\[
 x^2\sigma(x)=y^2\sigma(y)
 \quad\Longleftrightarrow\quad
 y=\xi^j x\quad\text{for some integer }j\ge0.
\]
\end{lemma}

\begin{proof}
When the two products agree and vanish, $x=y=0$. If their common
value is nonzero, the ratio $v=y/x$ satisfies $\sigma(v)=v^{-2}$. With $f$ the order
of $\sigma$, iteration gives $v^{(-2)^f-1}=1$. An odd root of
unity in $K$ has order dividing $d$. Indeed adjoining a root of
odd order $a$ gives the cyclotomic field of order
$\operatorname{lcm}(d,a)$, of larger degree unless $a\mid d$.
Conversely multiplication by any power of $\xi$ preserves
the product.
\end{proof}

\begin{lemma}\label{lem:component}
With $d,\xi,\sigma$ as above, put $\mathcal O=\Z[\xi]$.
Given $d$ in unary and $D\in\mathcal O$ in the power basis,
one can list all $x\in\mathcal O$ with
\[
                          \mathcal D(x):=x^2\sigma(x)=D
\]
in deterministic polynomial bit time. For $D\ne0$ a nonempty
list consists of one solution and its multiples by powers of $\xi$.
\end{lemma}

\begin{proof}
Return just zero if $D=0$. Otherwise Lemma~\ref{lem:component-orbit}
gives the form of the list. It remains to compute it.

\proofstep{Replace the large exponent by a difference of primes}
Choose two primes $p>q$ in the same residue class modulo $d$,
neither dividing
\[
                2d\,(2^f-(-1)^f)\,\operatorname{Norm}_{K/\Q}(D).
\]
This nonzero integer has polynomial bit length, so it has at most
polynomially many distinct prime factors. Search by trial division
for $d+1$ permissible primes. These have polynomial magnitude,
since $2^u\le\binom{2u}u\le(2u)^{\pi(2u)}$. The last bound follows
from the factorial valuation formula, each prime contributing at
most $2u$.

For $\ell=p,q$ let $S_\ell$ also denote the automorphism
$\xi\mapsto\xi^\ell$. The first of the next two quantities depends
on the unknown $x$, the second only on the input.
\[
 Y_\ell=x^\ell S_\ell(x\sigma(x)),\qquad
 T_\ell=D^\ell S_\ell(D\sigma(D)).
\]

The two quantities satisfy
\[
        \mathcal D(Y_\ell)=T_\ell,\qquad
        Y_\ell\equiv S_\ell(D)\pmod\ell
\]
by commutation and $x^\ell\equiv S_\ell(x)\pmod\ell$.
The initial value is a unit modulo $\ell$ by the norm condition.
It solves the equation modulo $\ell$ even for arbitrary $D$.
From an approximate solution $b$ modulo $\ell^j$ lift to
$b(1+\ell^j y)$ modulo $\ell^{j+1}$ by solving
\[
              (2I+\sigma)y=
         \frac{T_\ell-\mathcal D(b)}{\ell^j}\,T_\ell^{-1}
                      \pmod\ell .
\]
The kernel of $2I+\sigma$ is killed by $2^f-(-1)^f$, so this
linear system over the prime field has a unique solution.
The same correction modulo $\ell^j$ doubles the precision.

\proofstep{Recover exact coefficients}
Put $s=\varphi(d)$ and let $H$ be the sum of the absolute
power-basis coefficients of $D$. If $x$ exists, let $M,m$ be the
largest and smallest absolute values of its conjugates. Each
conjugate of $D$ has magnitude between $H^{1-s}$ and $H$, by
its integral norm. Hence
\[
             M^2m\le H,\qquad m^2 M\ge H^{1-s},
                   \qquad M^3\le H^{s+1}.
\]
All conjugates of $Y_\ell$ then have magnitude at most
$H^{(s+1)(\ell+2)}$. Passing back to the power basis costs at
most a factor $s!$ in the maximum norm. The evaluation matrix has
determinant of magnitude at least one by its nonzero integral
discriminant and cofactors bounded by $(s-1)!$. Lift beyond twice
the resulting bound and center the coefficients. This recovers
$Y_\ell$ exactly if a solution exists.

Reject zero recovered values. Since $S_p=S_q$, we have
$x^{p-q}=Y_p/Y_q$. Factor this binomial over $K$, keep the roots
in $\mathcal O$ and check the original equation. We use Lenstra's
deterministic algorithm \cite[Theorem~4.5]{Lenstra}. The field is
given by the monic irreducible polynomial $\Phi_d$. Both degrees
and all bit lengths are polynomial in the input size. Indeed
$\|\Phi_d\|_1\le2^s$ by its unit roots. Reducing exponents modulo
$d$ before monic division bounds the cost of substitutions.
Norms and division use determinants of multiplication matrices
in this basis. The primes and the required number of lifting bits
are polynomially bounded, including for inputs that fail the
last checks.
\end{proof}

For a nonnegative word of mass $W$ one may use a sharper bound.
The auxiliary $Y_\ell$ then has a cyclic representative of mass
$W^{\ell+2}$, so a bound for its coefficients is
\[
              W^{\ell+2}\max_{0\le j<d}\|X^j\bmod\Phi_d\|_1 .
\]
The pair decoder in the supplement uses this bound. Its integer
word decoder uses the general bound above.

\subsection{Why translations at different orders matter}

For a general integer word there can be many ways to combine
the lists from Lemma~\ref{lem:component}. Start with $n[0]$ on
$C_n$ and independently multiply its value at order $d$ by any
$d$th root of unity, using conjugate values at conjugate characters.
Fourier inversion gives integers. The trace sums are integral and
the factor $n$ cancels the normalization. All $\prod_{d\mid n} d$
words give the same list of triple counts.

At length nine take $F=212201331$ and $G=113102232$.
Their difference $G-F$ is $(-1,0,1)$ repeated three times.
It vanishes at all characters except those of order three.
There the folds $(7,4,4)$ and $(4,4,7)$ differ by translation.
Thus $D(F)=D(G)$. The two words are not translates, as a
comparison starting at their unique zeros shows. Their low and
high binary digits each have mass five. Only the first word
gives a Legendre pair.
We next show how to position the two rows before counting so as
to exclude all such integer competitors.

\section{A strict majority of shifts allow recovery}\label{sec:shifts}

For a normalized pair with positive indicators $A,B$, set
$F=A+2X^rB$. At each divisor $1<d<n$ put $\xi=\zeta_d$,
$m=n/d$, $F_d=F(\xi)$ and $H_t=1+X+\cdots+X^{t-1}$.
Reject the shift $r$ at $d$ if
\begin{equation}\label{eq:reject}
       F_d\ne0,\qquad H_t(\xi)F_d\in m\Z[\xi]
                           \quad\text{for some }1\le t<d.
\end{equation}
Call a shift \emph{admissible} if no divisor rejects it.
Testing $t=d/q$ for primes $q\mid d$ suffices. The nontrivial
group generated by $\xi^t$ contains such an element of prime
order, and geometric summation makes $H_{d/q}(\xi)$ a multiple
of $H_t(\xi)$ in $\Z[\xi]$. The first word in the length-nine
example has fold $(7,4,4)$ modulo three, so $F_3=3$ and the test
rejects it.

\begin{lemma}[Integral lifts]\label{lem:projection}
Let $d\mid n$ with $n,d>0$, put $m=n/d$ and take $\xi$ primitive
of order $d$. Say that two polynomials agree \emph{above $d$} if
their values agree at every $n$th root whose order is a strict
multiple of $d$. If $U\in\Z[X]$ vanishes above $d$, then
$U(\xi)\in m\Z[\xi]$.

Now take $d>1$ and fix $F\in\Z[X]$. Among the $G\in\Z[X]$ agreeing
with $F$ above $d$ and at $1$, the possible differences
$G(\xi)-F(\xi)$ form exactly $m(\xi-1)\Z[\xi]$. This remains true
if we also require agreement at every $n$th root whose order
is incomparable with $d$ under divisibility.

In particular, if $G$ agrees with $F$ above $d$ and at $1$ but
$G(\xi)=\xi^t F(\xi)\ne F(\xi)$ for $1\le t<d$, then $F(\xi)\ne0$
and $H_t(\xi)F(\xi)\in m\Z[\xi]$.
\end{lemma}

\begin{proof}
For $p\mid m$ prime, let $P$ and $D$ be the $p$-parts of $n$ and
$d$. Sum
\[
                  \sum_{z^P=1} H_D(z) U(\xi z).
\]
Only $z=1$ can contribute. For other $D$th roots the geometric sum
vanishes. When $z^D\ne1$, the order of $\xi z$ has larger $p$-part
than $d$ and the same other prime parts, so $U(\xi z)=0$. Thus
the sum equals $D U(\xi)$. Expanding instead in powers of $z$,
each power sums to zero or $P$. Hence $U(\xi)\in(P/D)\Z[\xi]$.
The integers $P/D$ for the different primes are coprime in pairs
and multiply to $m$.

Apply this result to $U=(G-F)/(X-1)$, integral by agreement at $1$.
For the converse, put $J_m(Y)=1+Y+\cdots+Y^{m-1}$ and add
\[
                 (X-1)J_m(X^d)W(X)
\]
to $F$, with $W\in\Z[X]$ arbitrary. It changes the value at $\xi$
by $m(\xi-1)W(\xi)$ and vanishes at $1$ and every $n$th root
whose order does not divide $d$. Finally divide
$(\xi^t-1)F(\xi)$ by $\xi-1$ for the last assertion.
\end{proof}

For an arbitrary integer word $F$ call the word itself
\emph{admissible} when no proper order $1<d<n$ satisfies
\eqref{eq:reject}. This does not depend on the choice of primitive
root, by conjugacy over $\Q$.

\begin{proposition}[Recovery of an integer word]\label{prop:admissible}
Let $n\ge3$ be odd and $F$ an admissible integer word on $C_n$.
If an integer word $G$ on $C_n$ satisfies $D(G)=D(F)$, then
$X^jG=F$ modulo $X^n-1$ for some $j\ge0$.
\end{proposition}

\begin{proof}
The sums of the words agree since $D(F)(1)=F(1)^3$.
At each order greater than one the two evaluations vanish together
or differ by a power of the primitive root by
Lemma~\ref{lem:component-orbit}. Translate $G$ to agree at order
$n$. If both top values vanish any translation works. If a difference
remains, take an order $d$ maximal under divisibility where they
differ. Then $1<d<n$. Agreement at one primitive root gives agreement
at all its conjugates. Thus the translate and $F$ agree above $d$,
and Lemma~\ref{lem:projection} gives \eqref{eq:reject}, a contradiction.
Agreement at every $n$th root gives equality modulo $X^n-1$.
\end{proof}

\begin{theorem}\label{thm:majority}
For every binary cyclic Legendre pair of odd length $n$, more than
$n/2$ relative shifts are admissible. For each of them $D(F)$
determines $F$ up to translation among all integer words.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:admissible} it suffices to count rejections.

\proofstep{Bound the possible divisors}
For a rejection, $(\xi^t-1)F_d/m$ is a nonzero algebraic integer.
The mean squared magnitude of its conjugates is at least one by
its norm. By \eqref{eq:norm} and Cauchy--Schwarz, $|F_d|^2\le5h$ at
each conjugate, where $h=(n+1)/2$. If $\xi^t$ has order $b>1$,
the mean of $|1-\xi^t|^2$ is $2-2\mu(b)/\varphi(b)\le3$, by
summing the primitive $b$th roots and using that $b$ is odd.
At $d=3$ use $H_t(\xi)F_d/m$ instead, since $|H_t(\xi)|=1$
at both embeddings. Thus
\begin{equation}\label{eq:height}
                m^2\le15h,\qquad m^2\le5h\quad(d=3).
\end{equation}

\proofstep{Count rejections at a given divisor}
Fix $p\mid m$, writing $d=p^u c$, $p\nmid c$.
At every primitive $c$th root in characteristic $p$ the polynomial
$F$ has multiplicity at least
\begin{equation}\label{eq:multiplicity}
  \begin{cases}
      1 & u=0,\\
      \varphi(p^u)-p^{u-1}+\one_{\{c=1\}} & u>0 .
  \end{cases}
\end{equation}
Indeed $\Phi_d$ divides $H_t F$ modulo $p$. In this characteristic
$\Phi_d=\Phi_c^{\varphi(p^u)}$, by factoring $X^{cp^u}-1$
as $(X^c-1)^{p^u}$ and separating orders. For $u=0$ the
geometric sum does not vanish at a primitive $d$th root.
For $u>0$, $X^t-1$ can vanish at the given roots only if $c\mid t$,
when its multiplicity is $p^{v_p(t)}\le p^{u-1}$. Division by
$X-1$ saves one at $c=1$.

At these roots \eqref{eq:norm} gives $AA^*+BB^*=h$ since
$\Phi_d\mid J_n$. This includes the root one when $c=1$.
Substitute $A=-2X^rB$ there and at the inverse root to obtain
$h=5BB^*$. Since $h$ is prime to $n$, we have $5\nmid m$
and $B$ is nonzero at every such root. If shifts $r,r'$ are
both rejected there, $X^r-X^{r'}$ has at least the multiplicity
\eqref{eq:multiplicity}. For distinct shifts this forces $c\mid r-r'$.
It forces $p^u\mid r-r'$ as well if $p\ge7$ or $c=1$. Otherwise
the only loss is at $p=3$, $u>0$, $c>1$, when
$d/3\mid r-r'$. Use a prime $p\ge7$ dividing $m$ whenever possible.
Each eligible $m$ therefore costs at most $m$ shifts, except
that it can cost $3m$ if $m$ is a power of three, $3\mid d$ and
$d$ is not a power of three.

\proofstep{Sum over divisors}
Write $n=3^a5^b C$ with $\gcd(C,15)=1$ and $s=\omega(C)$.
We sum $m/n=1/d$ over the eligible divisors, adding an extra
fraction $E$ for the two additional copies in the exceptional
case. This is zero unless $a\ge2$ and $5^bC>1$, when
\[
                 E\le 2(3+\cdots+3^{a-1})/n
                         =(1-3^{1-a})/(5^b C).
\]
We give the estimates since the prime three matters to the strict
inequality.

When $s\ge3$, pair each divisor $m$ with $n/m$. By
\eqref{eq:height} an eligible $x=m/\sqrt n$ is less than three.
If both are eligible $x+x^{-1}\le10/3$, and if only one is eligible
its contribution is smaller. A central divisor counts as half a
pair. With $\tau$ the divisor count, we obtain
\[
       \frac{5\tau(n)}{3\sqrt n}+E
          \le\frac{5}{3}\frac{16}{\sqrt{3003}}+\frac1{1001}
          <\frac12 .
\]
Indeed $(j+1)/p^{j/2}$ decreases for $j\ge1$ at odd primes.
The factor for three costs at most $2/\sqrt3$, that for five
at most one. Use $7,11,13$ for the next three primes.

For $s\le2$ and $b\ge1$ we have $m\mid3^a C$. If $C>1$, summing
geometric series bounds the fraction by
$(3/2)(7/6)(11/10)/5+1/35<1/2$. If $C=1$ the ordinary part is at
most $3/10$ and $E<1/5$.

It remains to consider $b=0$, $s\le2$. If $C=1$ a finite sum
of $3^{-j}$, $j\ge1$, suffices. Otherwise sum $1/d$ over products
of powers of three and the primes dividing $C$. Omit $1$.
For $n>21$ omit $3$ by the sharper bound in \eqref{eq:height},
since the next odd multiple of three is 27.
For $s=2$ also omit $9$, since $9\mid n$ would imply $n\ge693$,
too large for $d=9$. The resulting bound is
$77/40-1-1/3-1/9+1/77<1/2$.

Finally let $C=p^j$ with $p\ge7$. Up to 21 the only composite
case here is 21, costing at most $10/21$. Above 21 the ordinary
part is at most $(3/2)p/(p-1)-4/3$. For $p\ge11$ add at most
$1/11$, and for $p=7$, $j\ge2$ add at most $1/49$ to $5/12$.
Both give less than half. For $C=7$ and $a\ge4$, $n\ge567$
rules out $d=7$, saving $1/7$ and covering $E$. For $C=7$ and
$a=2,3$ finite series give at most
\[
            (40/27)(8/7)-4/3+24/189=92/189<1/2 .
\]
The union of the rejections therefore misses a strict majority.
\end{proof}

\begin{theorem}\label{thm:decoder}
For odd $n\ge3$, given $n$ integers in lag order, one can decide
in deterministic polynomial bit time whether they equal $D(F)$
for an admissible integer word $F$, and if so recover $F$ up to
translation.

Within the same bound one can recognize admissible encodings of
Legendre pairs and recover the shifted pair up to common translation.
No shift is needed as input. The lexicographically least admissible
list over all representatives of a pair class is a complete invariant,
computable and verifiable within this bound.
\end{theorem}

\begin{proof}
Check that the total is an integer cube $c^3$, allowing either
sign and zero. Check also that the first moment vanishes modulo
$n$ since the three terms from $i+j-2k$ cancel on summation.
Visit the divisors $d>1$ of $n$ in decreasing order. At each
one list the distinct possible residues modulo $\Phi_d$ by
Lemma~\ref{lem:component}. Reject any empty list.

Maintain an integral polynomial $L$ of degree below $n$ realizing
the retained values, initially $L=c$. At order $d$ put $m=n/d$
and $\xi=\zeta_d$. For a proposed value $Y$ write $Y-L(\xi)=R(\xi)$
with $\deg R<\varphi(d)$. Require integral coefficients divisible
by $m$ in $R$. Put $V=R/m$ and require that
$a=V(1)/\Phi_d(1)$ be integral. For a retained value update
\[
             L\ \longleftarrow\ L+J_m(X^d)(V-a\Phi_d).
\]
The degree stays below $n$. The added term is zero at $1$ and at
all previously treated orders, and has value $R(\xi)$ at $\xi$.
Conversely, Lemma~\ref{lem:projection} requires
$R(\xi)\in m(\xi-1)\Z[\xi]$ for any integral lift. The power basis
first gives $m\mid R$. Then $V(\xi)\in(\xi-1)\Z[\xi]$ implies
$\Phi_d(1)\mid V(1)$ by setting $X=1$ modulo $\Phi_d$.
Thus the tests are exact.

At order $n$ test just one value. Multiplication by $\xi$
leaves its residue modulo $\xi-1$ unchanged, so all pass or all
fail. On valid input a translate realizes this value, even if zero.
At each proper divisor keep the unique passing value. Reject if
a required choice fails. The aligned true word always passes.
A second passing value would differ from it by a power of $\xi$
by Lemma~\ref{lem:component-orbit}, forcing \eqref{eq:reject} by
Lemma~\ref{lem:projection}. Admissibility is invariant under
translation. Finally check admissibility and compare $D(L)$
with the input, excluding all false positives.

To bound the cost,
the sum of the absolute coefficients of $\Phi_d$ is at most
$2^{\varphi(d)}$ by its roots. A monic reduction uses at most $n$
steps, each increasing this norm by a factor at most $1+2^n$.
The correction to $L$ has norm at most $m(1+2^n)$ times that
of $V$. Hence each of at most $n$ stages adds polynomially many
bits to the larger of the current and candidate bit lengths.
Lemma~\ref{lem:component} bounds the latter and the cost of listing
the candidates, using the original input reduced modulo $\Phi_d$
at each order. The final tests require only polynomially many
operations on integers of polynomial bit length.

For pairs also require nonnegativity of the list, $c=3h$ and
digits of $L$ in $\{0,1,2,3\}$. Take the remainder and quotient
on division by two at each position and check the two masses
and \eqref{eq:norm}. For each row order, relative
orientation and offset retain the list only if the word is
admissible. Include all common-unit permutations of its lags and
take the lexicographically least list in lag order. A unit
preserves admissibility by conjugacy and permutes the counts.
Theorem~\ref{thm:majority} ensures a choice. Common translation
leaves the counts unchanged and simultaneous reversal is a common
unit. Thus $4n\varphi(n)$ trials cover the class. Equal minima give
the same digits up to translation, hence the same class. To test a
proposed minimum, decode it as an admissible pair, recompute the
minimum and require equality to the input.
\end{proof}

\subsection{Is a choice of shift necessary?}

For the profile that gave us large Gram fibres there is no need
to choose a shift. This holds even for pairs outside the family,
if there are any.

\begin{corollary}\label{cor:trace-shifts}
For every chain of relative degrees and every level $s\ge0$,
every relative shift of every pair in the profile of
Section~\ref{sec:tower} is admissible. Thus at any
placement $D(F)$ determines $F$ up to translation among all integer
words, and Theorem~\ref{thm:decoder} recovers it.
\end{corollary}

\begin{proof}
Suppose a divisor $d$ rejects a shift. Put $m=N_s/d$, take a
prime $p\mid m$ and write $d=p^u c$ with $p\nmid c$. The proof
of Theorem~\ref{thm:majority} gives $5\nmid m$ and
$BB^*=h/5$, $AA^*=4h/5$ at every primitive $c$th root in
characteristic $p$.

Since $5\nmid m$, we have $p\ne5$ and the full power of five
dividing $N_s$ divides $c$.
Restrict the characters of order $c$ to the subgroup of order 15.
Their order there is $b=c/\gcd(c,N_s/15)$, either 5 or 15,
and we get every character of that order since $U_c\to U_b$ is onto.
At step $i$ the value of \eqref{eq:kernel} is
$2^{e_{i-1}(\ell_i-1)}$, a unit in characteristic $p$, since
the restriction is still nontrivial. Undoing the steps on the two
autocorrelations, with any common change of unit and exchange,
therefore makes both seed powers constant at the primitive $b$th
roots.

But the overlaps in Proposition~\ref{prop:family} give, at those roots,
\[
  A_0A_0^*-4=\sum_{j\in\{1,3\}}(X^j+X^{-j})
                   -\sum_{j\in\{4,5\}}(X^j+X^{-j}).
\]
Replacing $X^{-j}$ by $X^{15-j}$ and reducing modulo $\Phi_5$
and $\Phi_{15}$ gives remainders of degrees three and seven with
leading coefficients $1$ and $-2$, respectively. Subtracting
any constant leaves a nonzero polynomial of degree below
$\varphi(b)$ in odd characteristic. It cannot vanish at all
$\varphi(b)$ primitive roots, which are distinct since $p\nmid b$.
\end{proof}

Admissibility guarantees uniqueness up to translation among all
integer words. A rejected position can still determine the input
if we know it comes from a Legendre pair.

\begin{theorem}[Census calculation]\label{thm:unshifted}
For every class in the forty supplied lists and every relative
position, $D(A+2B)$ determines the ordered pair up to common
translation among all normalized ordered Legendre pairs of the
same length.
\end{theorem}

\begin{proof}
For each input class test the $4n$ placements
\[
        F_i=cA_i+(3-c)B_{\epsilon(i-r)},\qquad
        c\in\{1,2\},\quad\epsilon\in\{1,-1\},\quad r\in C_n .
\]
These suffice by translation invariance and equivariance under
common units, including $-1$. Counts retain repeated trials.

For each proper order $d>1$ put $K_d=(X^d-1)/\Phi_d$.
Modulo $m=n/d$, monic cancellation shows that the divisibility
in \eqref{eq:reject} is equivalent to $X^d-1$ dividing
$K_d H_{d/q}F$ for some prime $q\mid d$.
One can compute the two row contributions separately and shift
the second. Omit zero components. By \eqref{eq:height} and the
proof of Theorem~\ref{thm:majority}, omit a divisor if $5\mid m$ or $m^2>15h$.

For a rejected placement, form the integral arrays
\[
  c_d(t)=d\one_{\{d\mid t\}}-\sum_{e\mid d,\,e<d}c_e(t),
  \qquad V_d(j)=\sum_i F_i c_d(j-i).
\]
Here $c_d(t)$ sums the $t$th powers of the primitive $d$th
roots. Let $d_{\max}$ be the numerically largest divisor rejecting
this placement. Align a competitor at order $n$. If it still differed
at an order greater than $d_{\max}$, take the greatest such order
$e$. Agreement at every strict multiple of $e$ would force a rejection
at $e$ by Lemmas~\ref{lem:component-orbit} and~\ref{lem:projection}.
For each divisor $1<d\le d_{\max}$ with $V_d$ nonzero, try all
rotations $r_d\in C_d$. By Lemma~\ref{lem:component-orbit} and
Fourier inversion the candidates are exactly
\[
          G_j=F_j+\frac1n\sum_d\bigl(V_d(j-r_d)-V_d(j)\bigr).
\]
Discard nonintegral words and translates. For a fixed placement
distinct choices give distinct words, as seen at a primitive
character of any order where they differ.

\begin{table}[tbp]
\caption{Lengths with a rejected placement. The first three
counts give classes with a rejection, rejected placements and
placements with an integral nontranslate. The last three count
such words by the first failed test.}\label{tab:placements}
\centering\HouseTableSize
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & Classes & Rejected & With word & Digits & Masses & Lags \\
\midrule
9 & 1 & 6 & 6 & 8 & 0 & 4 \\
15 & 1 & 12 & 12 & 48 & 0 & 0 \\
27 & 53 & 636 & 417 & 572 & 31 & 12 \\
39 & 4 & 24 & 24 & 288 & 0 & 0 \\
45 & 509 & 18\,324 & 639 & 699 & 11 & 1 \\
63 & 1\,034 & 21\,261 & 820 & 6\,074 & 2 & 1 \\
81 & 160 & 1\,044 & 255 & 474 & 29 & 4 \\
\midrule
$\Sigma$ & 1\,762 & 41\,307 & 2\,173 & 8\,163 & 73 & 22 \\
\bottomrule
\end{tabular}

\end{table}

Of $272\,087\,700$ placements, $41\,307$ meet a rejection.
Table~\ref{tab:placements} accounts for all $8\,258$ integral
nontranslates. Only 22 have digits from zero to three and two
rows of the required masses. Each fails \eqref{eq:norm} at a
nonzero lag.
\end{proof}

This last enumeration of rotations has no polynomial bound here.
The decoder in Theorem~\ref{thm:decoder} avoids it.

\section{Questions beyond the census}\label{sec:questions}

At 75 every observed change of row type admits a periodic
difference after alignment. Proposition~\ref{prop:prime} excludes
such changes at 77. Can conditions on the two prime factors of
a length $pq$ rule out changes of type altogether?

Theorems~\ref{thm:setlaw} and~\ref{thm:ambient} together count
all classes sharing a Gram set with a given family member.
For a uniform family class and fixed $\ell$ the mean tends to
one by Theorem~\ref{thm:setlaw} with $\alpha=1$. Nonvanishing
persists by \eqref{eq:kernel}, so Theorem~\ref{thm:profile-mean}
applies to a uniform class from the \emph{whole} profile as well.
We have no count of that profile. Does the mean number of classes
sharing a Gram set still tend to one under this second sampling rule
as the number of steps grows?

Write $M(n)$ for the largest number of classes in a profile at
a length admitting a pair. For the quadratic chain,
Proposition~\ref{prop:family} gives
$M(N_s)\ge N_s^{3-o(1)}$. In the other direction, fix a labelled
ordered pair of autocorrelations in a profile. Every class in the
fibre has at least one representative above that pair of arrays.
Each sign row has mean square one, so multiplying the two bounds
for individual rows in \cite[Theorem~1.2]{Fibres} gives
\[
                \log M(n)=O(n\log\log n/\log n).
\]
Counting all pairs of binary rows gives only $O(n)$ for the
logarithm. The lower bound along $N_s$ is $(3-o(1))\log N_s$.
Can one improve the upper bound by using the fact that the two
autocorrelations add to $-2$ away from zero?

Can two normalized ordered Legendre
pairs give the same $D(A+2B)$ without being common translates?
The example at nine shows why one must impose the pair equation
on both candidates. By Theorem~\ref{thm:unshifted} neither member
of a counterexample can occur in the supplied lists. Completeness
of the census thus puts any example beyond 81. By
Corollary~\ref{cor:trace-shifts} neither pair can have the trace
profile at any level. A negative answer at every length would remove
the need to choose a position for uniqueness. One would still need an
efficient way to recover the two rows among the separate choices at the character orders.

\appendix
\section{Parity of cyclic binary digit sums}\label{sec:digits}

We prove Theorem~\ref{thm:parity}. A pair of differences of the
digit sum is supported on two short arithmetic progressions.
The obstacle to using this observation is that the progression
for one multiplier can overlap almost completely with another.
We put multipliers with short relations into one group and
make the differences work for the whole group at once. Different
powers of four let us prescribe which terms survive. We then
choose differences for the other multipliers one by one.

Throughout the appendix $r\ge4$, $e\ge32r$. Put
\[
 R=2^r,\quad m=16r,\quad M=2^m=R^{16},\quad Q=2^{e-m}\ge M,
 \qquad N=MQ-1 .
\]
We use $R\ge4r$ and $32r\le R^2$. The inverse multipliers, or
\emph{slopes}, are $a_i=x_i^{-1}$. Write
\[
 F_a(u)=w(u/a)\bmod2,\qquad T_zF(u)=F(u+z),\qquad
 \|u\|=\min_{j\in\Z}|u-jN|.
\]
We may rotate any slope, that is, multiply it by a signed power
of two. This rotates the bits and may complement them away from
zero. Thus on nonzero inputs the sum of the $F_{a_i}$ changes
by at most a constant. All differences are taken over $\F_2$.

\subsection{Two progressions}

Write $\nu$ for the exponent of two in a nonzero integer.
For powers of two $p,p'\ge16$ with $pp'=MQ$, put
\[
              D_{A,p}=(1+T_A)(1+T_{pA}).
\]
We call the two parts below horizontal and vertical according
to their steps $a$ and $pa$.

\begin{lemma}\label{lem:progressions}
For a unit $a$ and a positive integer $k$ with
$k(p+1),k(p'+1)<N$, the function $D_{ka,p}F_a$ is the sum
of two parts supported respectively on
\[
 an,\quad -k(p+1)\le n<0,\qquad
 pa n,\quad -k(p'+1)\le n<0 .
\]
For $-kp\le n<0$ with $1\le(n\bmod p)\le p-k-1$ the
horizontal coefficient at $an$ is
$\nu(n)+\nu(n+k)$ modulo two.
More generally, for positive integers $k,\ell$ the product of
$1+T_{ka}$ and $1+T_{\ell pa}$ gives the respective support
lengths at most $p\ell+k$ and $p'k+\ell$ whenever both
bounds are less than $N$.
\end{lemma}

\begin{proof}
At slope one the first difference at $u$ is $1+\nu(u+1)$,
with an extra $e\bmod2$ at $u=N-1$. Comparing at $u$ and $u+p$
gives two lists for $D_{1,p}F_1$,
\[
 \begin{array}{ll}
 j-p    & 1\le j\le p-2,\\
 p(j-p')& 1\le j\le p'-2,
 \end{array}
 \qquad\text{each with coefficient }\nu(j)+\nu(j+1).
\]
Indeed before a wrap the ordinary valuations differ only if
$u+1=pj$. After a wrap at $u=N-p+j$ we compare
$p(p'-1)+j$ with $j+1$. Thus include $j=0,p-1$ horizontally
with coefficient $\nu(p)$. For odd $e$ toggle $-p-1$ and $-1$.

Rescale by $a$ and expand
$1+T_{kd}=(1+T_d)\sum_{i=0}^{k-1}T_{id}$ in each direction.
For the second progression, multiplication by $p'$ converts an
ordinary shift into one in the parameter since $pp'=1$ modulo $N$.
This gives the stated lengths. To compute a horizontal coefficient
when $\ell=k$, put $j_0=n\bmod p$ and write a contribution as
$n=j-i-p(l+1)$ with $0\le i,l<k$.
Even including the toggled endpoint, $-k\le j-i\le p-1$.
Neither $j_0-p$ nor $j_0+p$ can occur, so $j=j_0+i$ and
$l=(j_0-n)/p-1$.
Since $1\le j\le p-2$, no endpoint term enters and the sum
telescopes to
$\nu(j_0)+\nu(j_0+k)=\nu(n)+\nu(n+k)$.
\end{proof}

We will count intersections as follows. In a rectangle of
parameter lengths $U,V<N$, coincidences between two translated
progressions of unit steps lie in a lattice coset of determinant
$N$. Unless collinear, $l$ such points give at least $l-2$
triangles in a triangulation, each of area at least $N/2$.
Hence $l\le2UV/N+2$. If collinear with $l\ge2$, two points
have coordinate differences at most $U/(l-1)$ and $V/(l-1)$
in magnitude. Take consecutive points with the shortest gap
along their line, which minimizes both coordinate gaps. Neither
coordinate difference vanishes by the unit and length conditions.

\subsection{Choosing two rotations}

A positive pair $(b,c)$ satisfying $by=c$ modulo $N$ will be
called minimal on its line if it generates the subgroup of
integer solutions on that rational line. Any positive odd pair
can be replaced by this generator. Both entries remain odd
and neither increases. This convention avoids cancelling
nonunits in congruences.

Set $E=R^6$ and $C=8r$.
\begin{lemma}\label{lem:rotate}
Let $D$ be an integer with $1\le D\le R^3/16$. Put $X=(D+1)E$. Suppose no rotation $y_0$
of a unit $y$ has
\begin{equation}\label{eq:short}
 by_0=c\pmod N,\qquad 1\le b\le D,\quad 1\le c\le E,\quad b,c
 \text{ odd}.
\end{equation}
There is a rotation $y'$ and an integer $m\le\delta\le e-m$
such that for both $z=y'$ and $z=2^\delta y'$,
\begin{align}
 \|dz\|&>CdQ &&(1\le d\le D),\label{eq:far}\\
 uz&\ne v\pmod N &&(1\le u\le X,\quad 1\le |v|\le E).
 \label{eq:noratio}
\end{align}
\end{lemma}

\begin{proof}
Call position $i$ on the circle modulo $e$ bad if $2^iy$
fails \eqref{eq:far}. Two bad endpoints at separation
$j\le m/2+1$ force every intermediate position bad. Indeed
write $Y=2^iy$, $dY=bN+w$, $d'2^jY=b'N+w'$ with
$|w|\le CdQ$, $|w'|\le Cd'Q$. Then $2^jd'w=dw'$ in $\Z$ since
\[
             CD^2 Q(2^j+1)\le3CD^2Q\sqrt M<N .
\]
Thus $2^j|w|/d=|w'|/d'\le CQ$.

Suppose no two good positions have clockwise distance in
$[m,e-m]$. Some position is bad, since $e\ge2m$. There is at
most one run of good positions.
In fact each run has more than $m/2$ sites by the preceding
argument. The distances from one run to a second would form
an interval, all less than $m$ after interchanging the runs
if necessary. Both would fit in $m$ sites. The sole run, if
present, has length at most $m$. Along the resulting $e-m$
consecutive bad positions the adjacent equalities give an
initial error $0<|w|\le CdQ/2^{e-m-1}=2Cd$. It cannot vanish
since $Y$ is a unit. Removing signs and powers of two yields
\eqref{eq:short} since $2CD\le E$. This proves existence of
the two positions for \eqref{eq:far}.

If \eqref{eq:noratio} fails there, removing signs and powers of
two gives a rotation $y_0$ with $by_0=c$, $b\le X$, $c\le E$
odd and minimal on its line. By \eqref{eq:short} we have $b>D$.
Choose the smallest power of two $H$ exceeding $X/b$, so
$X<Hb\le2X$. Since $b\ge D+1$, we have $H\le2E$, so $H\mid M$
and $M/H>E$. Take $y'=y_0/H$ and
$\delta=m$. For $1\le u\le X$ and
$|v|\le CDQ$, a congruence $uy'=v$ gives $uc=Hbv$ in $\Z$
since $XE+2XCDQ<N$. Thus $v>0$ since $u,b,c$ are positive,
and $(u,Hv)$ is a positive integer multiple of
$(b,c)$. Oddness of $c$ forces $H$ to divide that multiple,
giving $u\ge Hb>X$. Likewise $uMy'=v$ gives $u(M/H)c=bv$
in $\Z$ by $XME+XCDQ<N$. Again $v>0$ and $(uM/H,v)$ is a multiple of
$(b,c)$. Since $b$ is odd this gives $b\mid u$ and $(M/H)\mid v$,
so $u>D$ and $|v|>E$. These exclude both violations. The size
bounds use $X\le R^9/8$, $C\le2R$, $M=R^{16}$ and $Q\ge M$.
\end{proof}

\subsection{Which slopes to treat together}

Fix one slope $a$ as an anchor. Admit it with $b=c=1$. Each
admitted slope has a chosen rotation $a_i$ and a minimal positive
odd pair $b_i a_i=c_i a$, with $c_i\le E$. Write $B=\sum b_i$
over the admitted slopes. With $h$ slopes outside, form $h$ nested
sets. The $j$th consists of the outside slopes for which some
rotation of $a_i/a$ satisfies \eqref{eq:short} with
$D=D_j=B4^j$. If this set has at least $j$ members for some $j$,
admit any $j$ of them, choosing the rotations and minimal pairs,
and repeat.

The new sum is at most $(1+j4^j)B\le8^j B$. Thus with $s$ admitted
slopes $B\le8^{s-1}\le R^3/8$, and each trial has
$D_j\le8^{s-1}4^j\le R^3/16$ since $s+j\le r$ and $j\ge1$.
At termination order the $h=t-s$ outside slopes by first inclusion
in the nested sets, placing those never included last. Fewer
than $j$ belong to the $j$th set. The $j$th outside slope thus
satisfies the hypothesis of Lemma~\ref{lem:rotate} for $D_j$.
Denote its two resulting steps by $z_j,2^{\delta_j}z_j$, so
both divided by $a$ satisfy \eqref{eq:far} and \eqref{eq:noratio}.

\subsection{Isolating one term by powers of four}

Number the admitted slopes from 1 to $s$ and use the rotations
\[
 \alpha_i=4^{i-1}a_i,\qquad A_i=4^{i-1}c_i,\qquad
 b_i\alpha_i=A_i a .
\]
The pair $(b_i,A_i)$ is still minimal on its line. Any common
factor removable in this congruence is odd and hence removable
before the rotation. Let $w_i$ be the smallest power of two
strictly larger than $A_i$. Use the difference pair $D_{A_i a,p_i}$
with $p_i=Q/w_i$, $p'_i=Mw_i$. Then
\[
 Q/2\le A_i p_i<Q,\qquad A_i(p_i+1)<Q,\qquad
 b_i(p'_i+1)\le3b_i A_iM.
\]
Indeed $A_i\le R^8/4$, $w_i\le2A_i$ and $p_i>A_i$.
Lemma~\ref{lem:progressions} applies with $k=b_i$.
Apply the product of these $s$ pairs to the sum of all $t$
rotated functions, including those outside. To evaluate the term for $i$, apply its own pair
first, then translate by all subset sums of the other steps.

Take $b$ largest among the $b_i$ with $c_i=1$. It is a unit
modulo $N$ since $ba_i=a$ there. The pair $(b,1)$ occurs just
once by distinctness of the labels. Look at the positions
\[
                 a/b+na,\qquad n\in I=[-Q/4,-Q/8)\cap\Z .
\]

A horizontal contribution from $i$ requires
\[
 \alpha_i u=a/b+n'a,\qquad
 n'=n+\sum_{j\ne i}(\epsilon_j A_j+\eta_j p_j A_j),
 \qquad \epsilon_j,\eta_j\in\{0,1\}.
\]
Since $|n'|\le2rQ$ and $|A_i u|<b_iQ$, we have
\begin{equation}\label{eq:line}
                     bA_i u=b_i(1+bn')
\end{equation}
in $\Z$, both sides having magnitude less than $N/2$.
The pair $(bu,1+bn')$ therefore lies on the line of $(b_i,A_i)$
and satisfies its congruence. Minimality makes it an integer
multiple. As $b$ is coprime to $1+bn'$,
\[
 b\mid b_i,\qquad A_i\mid1+bn',\qquad
 u=(b_i/b)(1+bn')/A_i .
\]
Conversely, if both hold, this $u$ solves the congruence since $b$ is a unit modulo~$N$.

If any $\eta_j=1$, the contribution $p_j A_j\ge Q/2$ makes
$n'$ positive, contradicting $u<0$. With only the smaller steps
we have $-Q/4\le n'\le-Q/16$, since $\sum A_j\le rR^8/4$.
The formula for $u$ then gives
$0<-u<b_iQ/(4A_i)\le b_i p_i/2$ whenever the divisibilities hold.
Away from the endpoints excluded by Lemma~\ref{lem:progressions}
the coefficient is
\begin{equation}\label{eq:two-adic}
             \nu(1+bn')+\nu(1+b(n'+A_i))\pmod2 ,
\end{equation}
since $b_i/b$ is odd and $\nu(A_i)$ is subtracted twice.
For fixed shifts $u$ is injective in $n$ and lies in $b_i$
blocks of length $p_i$. Each has at most $b_i+1$ excluded
values. Over all terms the cost is at most $2^s B^2\le R^7/64$.

Choose
\[
                       1+bn\equiv 2^{2s-1}\pmod {4^s}.
\]
For every nonempty subset $S$ of the admitted indices,
\[
         \nu\biggl(1+b\Bigl(n+\sum_{j\in S}A_j\Bigr)\biggr)
                       =2\min_{j\in S}(j-1).
\]
The summands have distinct even valuations smaller than $2s-1$.
Thus in \eqref{eq:two-adic} only $n'=n$ contributes. Among the
indices with $b\mid b_i$ and $c_i=1$ there is just one, and its
$A_i$ divides $1+bn$. For each remaining index with $b\mid b_i$,
exclude divisibility of $1+bn$ by one chosen prime of $c_i$.

These at most $s-1$ odd primes leave at least a fraction $1/s$
of the chosen residue class in a full period. Ignore repetitions
and primes dividing $b$, then use that the $i$th distinct prime
in increasing order is at least $i+1$. Each intersection in
inclusion-exclusion is one residue class by the Chinese remainder
theorem. For modulus $l$ its count in $I$ differs from
$Q/(8l)$ by less than one, even if $l>|I|$. There are at most
$2^{s-1}$ intersections including the empty one. Thus the
admitted horizontal sum equals one at least
\begin{equation}\label{eq:sites}
                     Q/(8s4^s)-2^{s-1}-R^7/64
\end{equation}
times on the sample interval.

\subsection{The remaining differences}

For each outside slope $j$ use two first differences, with
steps positive multiples of $z_j,2^{\delta_j}z_j$ respectively.
Choose the multipliers successively from $1,\ldots,D_j$, in
order of $j$. We can ensure that no nonempty subset sum $S$
of these outside steps gives an admitted horizontal hit on $I$,
even allowing all internal shifts. Such a hit would require
\[
 \alpha_i u=a/b+n'a+S,\qquad
                 \|b_i(1/b+S/a)\|\le(2r+1)b_iQ
\]
by the bounds used in \eqref{eq:line}. For fixed $i$ and a fixed
subset of previous steps, two offending multipliers of the
current step $z$ at distance $v>0$ give
$\|b_i v z/a\|\le2(2r+1)b_iQ$. By \eqref{eq:far}, $b_iv>D_j$.
The offending choices in $[1,D_j]$ are therefore spaced more
than $D_j/b_i$ apart, so at most $b_i$ are lost. Summing over $i$
and the at most
$2^{2j-1}$ previous subsets rules out at most $B4^j/2<D_j$
choices. This proves the assertion inductively.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:parity}]
It remains to subtract hits from the vertical progressions
and from the outside slopes. Each progression contributes at
most $4^{t-1}$ translated copies.

\proofstep{Each vertical translate has few hits}
Any translated copy for $i$ meets the sample at most $8b_i A_i$
times. The noncollinear bound is
$2Qb_i(p'_i+1)/N+2<8b_i A_i$, using $p'_i\le2MA_i$.
More hits would give a nearest difference $ua=p_i v\alpha_i$
with
\[
 0<|u|<Q/(7b_i A_i),\qquad 0<|v|<(p'_i+1)/(7A_i).
\]
Then $b_i u=p_i A_i v$ in $\Z$, since $|b_i u|<p_i$ and
$|p_i A_i v|<(MQ+p_i)/7$. The nonzero integer $b_i u$ cannot
be such a multiple of $p_i$. The total loss
is at most
\[
 8\cdot4^{t-1} B\max A_i\le R^{13}/16\le Q/(64r4^t).
\]

\proofstep{Separation bounds the hits from outside slopes}
Both $2^{\delta_j}$ and $2^{e-\delta_j}$ are at most $Q$.
Lemma~\ref{lem:progressions} gives two progressions of length
at most $Q(D_j+1)$. Each translated copy meets the sample at
most $1+Q/E$ times. Otherwise $2Q^2(D_j+1)/N+2<1+Q/E$
forces collinearity and a nearest difference contradicts
\eqref{eq:noratio}, with $X=(D_j+1)E$. The total cost is
at most $h4^t Q/E\le Q/(64r4^s)$, since
$64rh4^{t+s}\le16rR^4\le E$ by $h/4^h\le1/4$.

\proofstep{A short period cannot account for the hits}
The rounding and endpoint losses satisfy
$2^{s-1}+R^7/64<Q/(64r4^t)$. In units of $Q/(64r4^s)$ the
positive term of \eqref{eq:sites} is $8r/s\ge8$. The three
losses together are at most $1+2\cdot4^{s-t}\le3$.
Thus the sum $F$ of the rotated functions after differencing
has at least $5U$ ones on the sample, where $U=Q/(64r4^t)$.

To bound the total support apply each term's own pair of
differences first. By the bounds on $p_i,p'_i$, the admitted
horizontal lengths sum to at most $BQ$ and the vertical lengths
to at most $3B(\max_i A_i)M$. Each outside length is at most
$R^3Q/8$ since $D_j+1\le R^3/8$. Therefore
\[
 \begin{split}
 |\operatorname{supp}F|+Q
 &\le 4^{t-1}\bigl(4B\max_i A_i+hR^3/4\bigr)Q+Q\\
 &<R^{13}Q/16<N/(15R^3)
 \end{split}
\]
using $M\le Q$, $B\le R^3/8$, $\max_i A_i\le R^8/4$ and $4r\le R$.

If the theorem failed, the rotated sum would differ from $P$
plus a constant at fewer than $Q/(32r16^t)+1$ sites, allowing
for zero. Differencing gives a $d$-periodic function $P'$ with
fewer than $2U+4^t<3U$ disagreements with $F$, since $64r16^t<Q$.
As $3U<Q$, its support has size less than $N/(15R^3)$. Each
active class modulo $d$ contributes $N/d$ sites. The sample has
unit step, so it meets each class at most $Q/(8d)+1$ times.
Thus $P'$ has fewer than
\[
              (Q/8+d)/(15R^3)\le 3Q/(40R^3)<2U
\]
ones on the sample. Even with the fewer than $3U$ disagreements
allowed, this contradicts the $5U$ ones of $F$.
The simpler bound follows from $32r\le R^2$ and $16^t\le R^4$.
\end{proof}

\section{Mean multiplicity of a Gram set}\label{sec:profile-mean}

\begin{proof}[Proof of Theorem~\ref{thm:profile-mean}]
Use the centered row sets $\mathcal X,\mathcal Y$ from
Section~\ref{sec:fibres}, replacing each sign row by its positive
indicator. Every class of the profile meets their Cartesian product
in one to four simultaneous $H$-orbits. Indeed centering removes
translations, simultaneous reversal belongs to $H$, and for fixed
exchange status the possible multipliers form at most one coset
of $H$. This leaves two choices of relative reversal and two of
exchange. Thus on any union of classes the probability of a class
property under uniform class sampling is at most four times its
probability under uniform sampling of these orbits.

\proofstep{How the multiplier acts}
Fix an input $(A,B)\in\mathcal X\times\mathcal Y$. In each class
with its Gram set choose an output $(C,D)$ giving exactly the
input's first array. By Lemma~\ref{lem:orientations}, for some
$u$ in the stabilizer $H'=H\cup T$ of the unordered lag pair we have
\[
                 CD^*=AB^*,\qquad CD=S_u(AB).
\]
Nonvanishing makes all four rows invertible in $\Q[C_n]$.
As in the proof of Proposition~\ref{prop:single-gram}, equality
of the first arrays gives a common factor $R=C/A=D/B$ with
$RR^*=1$ and $R(1)=1$. Use $CD=S_u(AB)$ to compute the
square of $R$, and \eqref{eq:norm} with $RJ_n=J_n$ to bound
its denominator. This gives
\begin{equation}\label{eq:phase-sum}
       R^2=S_u(AB)/(AB),\qquad hR=CA^*+DB^*-hJ_n .
\end{equation}

Take the multiplicative subgroup $\Gamma$ of $\Q[C_n]^\times$
generated by all $S_vA$ and $S_vB$ for $v\in U_n$ and all inputs.
It is finitely generated abelian and contains $R$. Take a cyclotomic
field $F$ containing the $|U_n|$th roots of unity. The map to
$\Gamma\otimes_{\Z}F$ turns multiplication into addition and kills
precisely the torsion. Equivalently, discard torsion, take
exponent vectors in a basis of the free abelian group and
extend scalars to $F$.

For fixed input the vector of $R$ determines the actual output.
Indeed two phases with the same vector have quotient
$\Theta=R_1R_2^*$ of finite order. Its character values are roots
of unity. By Fourier inversion every coefficient of $n\Theta$ is
a rational algebraic integer. By \eqref{eq:phase-sum}, $h^2\Theta$
is integral too, so $(h,n)=1$ makes $\Theta$ integral. Its
coefficients sum to one and their squares sum to one by
$\Theta\Theta^*=1$. It therefore translates one centered output to
another, forcing the identity. This argument needs no injectivity
on individual rows.

Diagonalize the linear action of $U_n$ over $F$. Each coordinate
transforms by a character $\chi$ of the \emph{multiplier group}
$U_n$. Write $a,b$ for the input entries in this coordinate and
$a',b'$ for the output entries. By $C/A=D/B$ and \eqref{eq:phase-sum},
\begin{equation}\label{eq:two-coordinates}
         a'-b'=a-b,\qquad a'+b'=\chi(u)(a+b).
\end{equation}
Thus $u$ determines the output vectors. Subtracting the input
vector from the output vector in either row gives the vector of
$R$. Phase uniqueness gives $W\le|H'|$.

A simultaneous multiplier fixing the input lies in $H$. Applied to
the output it preserves both matching equations with the same $u$,
since units commute. Uniqueness therefore forces it to fix the output.
Reversing the matches with $u^{-1}$ gives the converse. The centered class
actions commute with simultaneous units, proving the assertion
on stabilizers.

Call the set of coordinates where $(a,b)\ne(0,0)$ the joint
support $I$. The transformation in \eqref{eq:two-coordinates}
is invertible on each coordinate pair, so it preserves $I$. A unit on either row also preserves $I$, as does exchange. Thus it is constant throughout a Gram fibre.

\proofstep{Two tests at the prime two}
Fix a valuation $v$ of $F$ above two, with $v(2)=1$ and
$v(0)=\infty$. For a root of unity $z\in F$,
\[
  v(1-z)\ge\tfrac12\ \Longleftrightarrow\ z^4=1,\qquad
  v(1-z)>\tfrac12\ \Longleftrightarrow\ z^2=1 .
\]
If the order of $z$ has an odd factor greater than one, a power
of $z$ has odd order $b>1$. Its geometric sum vanishes, so it
cannot reduce to one since $b$ is odd. Thus $v(1-z)=0$.
For a primitive $2^j$th root, $j\ge1$, the valuation is
$2^{1-j}$ since the conjugate factors in $\Phi_{2^j}(1)=2$
are associates.

Call a coordinate in $I$ exceptional for the pair if
\[
                v(a+b)\ge\min(v(a),v(b))+\tfrac12 .
\]
This is a class property. Units acting on both entries multiply
them by the same root, and exchange preserves the test.
Reversal on one row can change an entry's sign, but $a+b$
and $a-b$ differ by $2b$.

For fixed $(a,b)\ne(0,0)$ at most four roots of unity $z$ make $(a,zb)$
exceptional. Indeed this requires $v(a)=v(b)<\infty$.
Subtracting two successful sums shows that the quotient of the
two roots has order dividing four.

Now align all classes of one Gram fibre to the same input.
At this coordinate the \emph{nonexceptional} outputs give at most
two values of $\chi(u)$. Put $s=a+b$ and $\delta=a-b$.
In a nonexceptional output we have $s\ne0$ and
$v(s)=v(a'+b')<\min(v(a'),v(b'))+1/2$. Thus
\[
    v(\chi(u)s-\delta)=v(2b')>v(s)+\tfrac12 .
\]
Subtracting for two such outputs shows that their character values
have quotient $1$ or $-1$. The strict inequality matters here.
A primitive fourth root would pass the weak test.

\proofstep{Choosing the coordinates}
Fix a joint support $I$ that occurs. In the dual of $H$ let $L$
be generated by the restrictions of its coordinate characters.
Choose a sublist of these coordinates minimal under deletion
while still generating $L$. Write $k$ for its length.
For every prime $\ell$ dividing $|L|$ take a basis of $L/\ell L$
from the images of the chosen sublist, in additive notation.
The union of these choices generates $L$, since otherwise the remaining quotient
would have a quotient of prime order. Thus by minimality
\[
    k\le\sum_\ell\dim_{\F_\ell} L/\ell L\le r(n).
\]
Indeed each dimension is the rank of the subgroup killed by
$\ell$ and cannot increase on taking subgroups or duals.
The unit group at each odd prime power $p^a$ is cyclic of order
$\varphi(p^a)$. For any fixed $C>1$, primes $\ell\le C$ contribute
at most $C\omega(n)$ to $r(n)$, the others at most
$\log n/\log C$. As $\omega(n)!\le n$, we have
$\omega(n)=o(\log n)$. Letting $C$ grow gives $r(n)=o(\log n)$.

\proofstep{Counting patterns}
Order the list and let $m_j$ be the factor by which its $j$th
character enlarges the subgroup generated by its predecessors.
By finite abelian duality this is the order of its image on the
common kernel of the preceding restrictions. For a uniform class
of support $I$ let $p_S$ be the probability that exactly the
positions in $S\subseteq\{1,\ldots,k\}$ are exceptional in this list.
We claim that
\[
                  p_S\le4\prod_{j\in S}\min(1,4/m_j).
\]
First sample simultaneous $H$-orbits uniformly at this support.
Acting on just the second row by an element of $H$ permutes the
orbits. Indeed the entire Cartesian product is available, the
support is preserved and $H$ is abelian. A uniform element of the
preceding common kernel preserves all earlier tests and rotates
the current second entry by a uniform $m_j$th root. Averaging
over this action on any nonempty earlier event bounds the
conditional probability of an exception by $\min(1,4/m_j)$ via
the four-root test. Iterate, using one at the other steps. Passing to uniform classes costs at most four.

For each Gram fibre $f$ of support $I$ let $w_{f,S}$ count its
classes of pattern $S$. We have
\[
               w_{f,S}\le 2\cdot 2^{k-|S|}\prod_{j\in S}m_j .
\]
Indeed choose one witness $u$ per class, aligned to a fixed input.
First specify its coset in $H'/H$, at most two choices.
With all previous character values fixed, the next value has
at most $m_j$ choices, and at most two at a nonexceptional step.
The complete list determines every supported character value
on $u$ within the given coset. By \eqref{eq:two-coordinates}
it determines the output vectors, hence the actual output.

If $b_I$ classes have this support, then $\sum_f w_{f,S}=b_Ip_S$.
Cauchy's inequality over the $2^k$ patterns gives
\[
  \E(W\mid I)=\frac1{b_I}\sum_f\Big(\sum_S w_{f,S}\Big)^2
  \le 2^k\sum_S p_S\max_f w_{f,S}
  \le 8\cdot 2^k(2+4)^k .
\]
This includes the empty list. Average over the supports to get
the claimed bound for classes.

\proofstep{Uniform ordered pairs}
We can fix the ordered lag arrays and take a uniform centered
input. Between any two ordered lag pairs of the profile, fixing
a unit and exchange choice that take one to the other gives
a class-preserving bijection of the corresponding inputs.
Each centered input has $n^2$ distinct translates since translating
either row by $t$ adds $ht$ to its position sum and $(h,n)=1$.
Within a fixed support the second-row action permutes the
inputs themselves. Thus the probability of pattern $S$ is now
at most $\prod_{j\in S}\min(1,4/m_j)$, without the factor four.
Within a fibre $f$ all simultaneous $H$-orbits have the
same size by the stabilizer assertion. This size cancels in the
conditional probability. Each of the $W_f$ classes contributes
one to four orbits, so $\Pr(S\mid f)\ge w_{f,S}/(4W_f)$. Hence
\[
      W_f\le 2^k\sum_S w_{f,S}^2/W_f
          \le 4\cdot 2^k\sum_S\Pr(S\mid f)w_{f,S}.
\]
Average over the fibres with their ordered-pair probabilities
at support $I$. Replacing $w_{f,S}$ by $\max_f w_{f,S}$ on the
right leaves the new pattern probability as its weight.
The factor four here replaces the one in the pattern bound,
giving the same estimate $8\cdot12^k$. Again average over the
supports.
\end{proof}

\section*{Formal verification}
On 2027-01-01, the deposited package built and replayed with Lean
4.37.1, the independent checker nanoda accepted its roots, and the
proofs used only Classical.choice, Quot.sound and propext.
The package is the Lean project in the supplement ZIP.

Lean replay covered every proof module in the project.
The independent check covered the exported roots and their
dependencies. The selection consists of 25 statements for 17
entries in the claim map. It covers the normalized action, the
overlap identity, centering, row types and the fibre formula
(Theorem~\ref{thm:fibre}), including exchange and ordered mass.
For periodic changes it covers the folded test, the column bound,
Proposition~\ref{prop:prime} and the exclusion at 77 of distinct
normalized homometric replacements with a difference of proper
period. It covers single deletion (Theorem~\ref{thm:deletion}),
the two possibly coincident Gram orbits,
the matching and square identities (Lemma~\ref{lem:orientations}),
subgroup extraction (Lemma~\ref{lem:extraction}), the seed test
(Proposition~\ref{prop:seed-test}), the single-order orbit lemma
(Lemma~\ref{lem:component-orbit}), integral lifts
(Lemma~\ref{lem:projection}) and uniqueness up to translation
for admissible integer words (Proposition~\ref{prop:admissible}).

The proofs follow the same reductions with several local changes.
Lean counts offsets in cosets of the stabilizer product. For
repeated types it counts the overlap of a coset with its inverse.
It clears positive denominators. It sums correlation differences down a
column and treats period one at 77 as a period dividing seven.
For sharpness in the deletion theorem it checks periods at the
maxima and uses reflection on each axis. For extraction it halves
an even denominator and numerator together. It identifies phases
by the roots of unity in a cyclotomic field and propagates agreement
by descending induction on orders.

All other results lie outside this check. They include the census,
finite certificates, digit bounds, general descent, distribution
laws, the mean bound for a whole profile, the majority bound, the
decoder and its running time.
The supplement gives a guide to the statements and instructions
for replaying the proofs.

\section*{Availability}
Version \ReleaseVersion\ (\PaperDate, DOI
\href{https://doi.org/\PaperDOI}{\PaperDOI}) includes this article,
two archives and two tables. The supplement ZIP contains the forty
lists, analysis code, article sources and Lean project.
The autocorrelation-sequences authors supply the census in
\nolinkurl{binary-legendre-fibres-data.tar.zst} with the search
code, coverage records, reduction proofs and offline verifier.
The archive manifest gives the source revision and file digests.
The tables list counts by length and representatives,
sizes and profile indices by class. The file \texttt{SHA256SUMS}
covers both archives, both tables and this article.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}